\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{booktabs,tabularx}
\usepackage[hyphens]{url}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Spectral Transfer and Rigidity of Higher-Rank Lattices},pdfauthor={Xuyang Peng}}
\providecommand{\mathscr}{\mathcal}
\allowdisplaybreaks[1]
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Ind}{Ind}

\title{\bfseries Spectral Transfer and Rigidity\\of Higher-Rank Lattices}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\Gamma$ be a center-free lattice in a semisimple group $G$ over
local fields. Assume that $G$ has total rank at least two and no compact factors. In a product
assume dense projections to the individual simple factors. We prove that
every unitary representation of $\Gamma$ with almost invariant unit
vectors has a nonzero subrepresentation extending to the ambient group.
This answers Shalom's spectral gap conjecture. When every simple factor
acts mixingly and with a gap on the mean-zero scalar quotient, inductions
of representations without an extending part have a common gap on every
pair of factors. We construct irreducible counterexamples for a single
factor, for both uniform and nonuniform lattices.

A fourth Schatten norm estimate for centered fiber inner products
gives the extension, a central decomposition and an isomorphism of
ideals of the full group $C^*$-algebras. We obtain character rigidity
for single arithmetic blocks and a common gap for permutation
representations off the invariant vectors. For lattices with dense complementary projections in connected
semisimple real Lie groups of real rank at least two with finite
center and no compact factors, one extending summand accounts for
all ordinary unitary cohomology below the real rank.
\end{abstract}

\setlength{\parskip}{0pt}
\tableofcontents

\section{Introduction}

Let $G$ be a product of at least two noncompact simple groups and $\Gamma<G$ a lattice with dense complementary projections. Suppose that a unitary representation $\pi$ of
$\Gamma$ has almost invariant unit vectors. Which part of $\pi$ can
account for them? If $G$ has Kazhdan's property~(T), the fixed vectors
suffice. In a product such as $\mathrm{PSL}_2(\R)^2$ there is a different
source of examples. Form a direct sum of exterior products of two
nontrivial complementary series tending to the trivial representation
in both coordinates and restrict it to $\Gamma$. This gives almost
invariant unit vectors in a mixing representation. One would like to recover an ambient action from
almost invariance alone, without assuming that the representation
was obtained by restriction.

\subsection{Extension and its limits}

We say that $\pi$ has an \emph{extending part} if there is a nonzero
closed $\Gamma$-invariant subspace on which the given representation
extends to a continuous unitary representation of $G$. The first
result of this paper is the following answer to Shalom's question
in the formulation of Bader and Sauer~\cite[Conjecture 105]{Survey}.

\begin{quote}
\textbf{Spectral gap theorem (Theorem~\ref{thm:shalom}).}
Let $\Gamma$ be a center-free lattice in a semisimple group $G$
over finitely many local fields, without compact factors and of
total rank at least two. In a product assume dense individual
projections, with the relaxation of Section~\ref{sec:conventions}.
There are a finite $Q\subset\Gamma$ and
$\kappa>0$ such that for every unitary representation $\pi$ without
extending part,
\[
             \max_{\gamma\in Q}\|\pi(\gamma)v-v\|\ge\kappa\|v\|.
\]
\end{quote}

For groups of local points it matters whether the ambient action
extends to the entire group or only to the subgroup generated by the
unipotent radicals. We prove extension to the given ambient group.
Section~\ref{sec:shalom} explains the role of the compact abelian
quotient in this assertion. Individual density allows several
arithmetic blocks. For example, in a product of two lattices with
dense projections in $\mathrm{PSL}_2(\R)^2$, functions of the first
block are fixed by both factors of the second. This affects the
single-factor estimates in Section~\ref{sec:planes} as well as the
character classification in Section~\ref{sec:characters}.
Section~\ref{sec:conventions} lists the projection hypotheses by result.

To see the strength of the result, let $G=\prod_i G_i$ and write
$K_0$ for the mean-zero scalar representation on $G/\Gamma$. Suppose
that each factor has a spectral gap on $K_0$ and acts mixingly there.
For any two distinct factors and any $\pi$ without extending part,
\[
 \left.\Ind_\Gamma^G\pi\right|_{G_i\times G_j}
 \quad\text{has a gap uniform in }\pi .
\]
For a factor representation $\pi$ without extending part we obtain a stronger conclusion. One can
choose a \emph{single} index, depending on $\pi$, outside which all
the individual factors have a gap on the whole induced representation.
This follows from a central decomposition on $H_\pi$,
Theorem~\ref{thm:central}. The same argument identifies open
neighborhoods of the trivial representations in the unitary duals
of $G$ and $\Gamma$ by an isomorphism of ideals of the full group
$C^*$-algebras (Theorem~\ref{thm:ideals}).

The exceptional index is necessary. The strong spectral gap conjecture
of \cite[Conjecture 106]{Survey} asks for a gap on each factor.
In Theorem~\ref{thm:sharp} we construct counterexamples both in
$\mathrm{SL}_2(\R)\times\mathrm{SL}_2(\Q_5)$ and in
$\mathrm{SL}_2(\Q_{13})\times\mathrm{SL}_2(\Q_5)$. The representation
can be taken to be an irreducible permutation representation. Its
induction has almost invariant vectors on one factor and restricts to
a multiple of the regular representation on the other. A compact open
subgroup is used to produce this asymmetry. For real Lie groups the
question with dense complementary projections remains open here.
With individual density alone, a second arithmetic block can already
supply fixed vectors (Remark~\ref{rem:realblocks}).

\subsection{Why two factors suffice}

Write $X=G/\Gamma$ with its invariant probability. Realize the induced
representation $V$ on $\mathcal V=L^2(X;H_\pi)$. A subrepresentation
of $V$ on which
\begin{equation}\label{eq:intro}
 \langle f(x),h(x)\rangle=\langle f,h\rangle_{\mathcal V}
 \quad\text{for almost every }x
\end{equation}
admits isometric evaluation. Equivariance then puts its restriction
to $\Gamma$ inside $\pi$. In this argument an approximate version
of \eqref{eq:intro} would leave a serious problem. Evaluation at a
point is unbounded on $L^2$, and the vectors approximating the identity
need not have any convergent subsequence.

Here is the mechanism giving exact equality. Take averages over two
commuting factors $A,B$ and let $E$ be the spectral subspace of the
$B$-average close to one. The scalar gap on $B$ controls, with a
constant independent of the length of the list, the $L^2$ norm of the
pointwise Gram matrix of a list of sections in $E$ by the Hilbert--Schmidt
norm of its mean. For a fixed $h\in L^4$, the map
\[
 E\longrightarrow L^2_0(X),\qquad
 f\longmapsto\langle f(\cdot),h(\cdot)\rangle
                      -\langle f,h\rangle_{\mathcal V}
\]
therefore belongs to the fourth Schatten class. The $A$-action
translates this operator on both sides. A tensor gap for the scalar
action on $A$ makes the average of these translates strictly
contractive in that class. On a second spectral subspace close to
one we can invert the average repeatedly at a smaller exponential
cost. The centered operator must vanish. With a separate estimate
for the inverse iterates one can even put $f$ and $h$ in spectral
subspaces coming from different factors. This last variation gives
the central decomposition.

The common estimate behind the argument has a simple form. Given
$T:H\to K$, unitary $V$ on $K$, and a square-integrable family $x_g$,
\[
 \left\|\int V(g)Tx_g\,d\nu(g)\right\|^4
 \le
 \left(\int\|x_g\|^2\,d\nu(g)\right)^2
 \int\|T^*V(g)T\|^2\,d(\check\nu*\nu)(g).
\]
The last integral records returns between two copies of the same
operator. Section~\ref{sec:transfer} gives the positive operator
form, a variant for families and a version with a fixed input. Which
of these one uses depends on the information available about the
returns.

\subsection{Traces and covering spaces}

For finite-dimensional fibers one can compare two-variable matrix
coefficients to scalar coefficients by mixing in a complementary
factor. The resulting loss in operator norm is a square root,
independently of the dimension. Theorem~\ref{thm:fd} gives property
$(T;\mathrm{FD})$ and hence property $\tau$ for all finite quotients.
Our arithmetic input is a scalar automorphic gap
\cite{EMMV,MT}. The argument in Section~\ref{sec:arithmetic} treats
the small characteristics excluded in the latter reference by
restricting to a split subgroup and translating its automorphic
measure in another place.

For traces the centrality of the extending space is particularly
useful. The extension acts inside the finite von Neumann algebra.
On the standard arithmetic product its trace must be trivial.
Using charmenability~\cite{BBHP,BBH}, we obtain the classification
of extreme traces as finite-dimensional characters and central
characters extended by zero (Theorems~\ref{thm:char}
and~\ref{thm:arithchar}). The case of nonuniform lattices in
characteristic different from two was established in \cite{DGGHL}.
For each fixed noncentral element the normalized projective
characters tend to zero uniformly over irreducible representations
of sufficiently large dimension, independently of the multiplier
(Theorem~\ref{thm:limits}). For a fixed multiplier we also obtain
a divisibility criterion for correcting hyperfinite projective
approximations.

For infinite covers the test operator is multiplication by the
indicator of an injective patch followed by a long average. We
compare the four visits of a rectangle formed by commuting walks.
The resulting disjunction in Theorem~\ref{thm:four} gives a common
gap over all infinite orbits. It implies the finite-index assertion
for coamenable subgroups and gives properties FM and FW for
real product lattices with dense complementary projections as in
\cite[Conjectures 1.9--1.10]{Cornulier}. On products of hyperbolic
planes we obtain explicit estimates for finite-dimensional twists
and for infinite covers. For example, in curvature $-1$ normalization,
every connected infinite cover of a compact quotient with dense
individual projections has bottom of spectrum at least $1/4$.
For finite-dimensional twists $128/25$ bounds the integrability exponent on each nontrivial block. To bound the maximum over all coordinates of
every nontrivial constituent one needs a single block.

\subsection{Ordinary cohomology and the role of the second factor}

A gap on pairs excludes two simultaneous trivial entries in the
support of the induced representation. That is precisely the
information needed one degree below a possible failure of closed
range in cohomology. Using the comparison theorems of
\cite{BS} we obtain a single extending summand accounting for
ordinary unitary cohomology below the real rank, and in all degrees
for rational points over number fields (Theorems~\ref{thm:below}
and~\ref{thm:adelic}). For \cite[Conjecture 1.5]{BS} this proves
existence of the extending summand and both comparison isomorphisms
under the rank hypothesis. The identification of that summand with
the sum of the $G/G_i$-continuous spaces in \cite[Theorem D and
Definition 5.11]{BS} fails under the same hypothesis. In the
complementary series example from the opening paragraph this sum is
zero although ordinary $H^1$ is nonzero. See
Example~\ref{ex:continuous}.

This is where the distinction between the two gap conjectures
matters. On the orthogonal complement of a maximal extending sum,
invariant vectors for individual factors are absent. A trivial
factor may still appear in the support of the induced representation.
Theorem~\ref{thm:sharp} shows that this possibility is real. The
pair estimate limits the loss to one rank-one coordinate. The
closed-range argument in Lemma~\ref{lem:van} uses exactly this
allowance.

\paragraph{Organization.}
Sections~\ref{sec:transfer}--\ref{sec:central} prove the abstract
transfer results. For the spectral gap conjecture one can pass
directly from Theorem~\ref{thm:pair} to
Sections~\ref{sec:arithmetic}--\ref{sec:sharp}. The central
decomposition in Section~\ref{sec:central} supplies the tracial
criterion in Sections~\ref{sec:characters}--\ref{sec:limits}.
Sections~\ref{sec:returns}--\ref{sec:planes} study individual
factors by testing returns, weak containment and spherical averages.
Section~\ref{sec:below} returns to the pair criterion to prove the
cohomological comparison.

For two real factors the scalar hypothesis of the pair criterion
also follows from the study of dense projections in \cite{Separation}.
The proofs here use the automorphic scalar input and apply over
arbitrary local fields. The geometric applications in \cite{Expansion}
use two of the estimates proved here, the uniform bound for finite
covers and the alternative for walks on infinite covers.
\clearpage
\part{Spectral transfer and extension}
\section{A return estimate for translated operators}\label{sec:transfer}

We use the same estimate for two kinds of returns. On a homogeneous
bundle we average a centered inner product of sections, with control
in the fourth Schatten class. On an infinite cover we apply the
estimate to a single vector supported on a set projecting injectively
to the base. In each case the estimate distinguishes a contribution
from the scalar quotient.

All groups acting on Hilbert spaces in this paper are locally compact and second countable. Unitary representations are strongly continuous, and inner products are linear in the first variable. Write $V(\mu)=\int V(g)\,d\mu(g)$ and let $\check\mu$ denote the image of a probability under inversion. If $V$ has no almost invariant unit vectors, we say that it has a gap. For an action on a probability space we test this on the orthogonal complement of the constants. For a family of representations a common gap means a gap for their direct sum.

\subsection*{Which projections are dense?}\label{sec:conventions}
For a product $G=\prod_{i\in I}G_i$ write $p_J$ for the projection
onto the coordinates in $J\subset I$, and $p_i=p_{\{i\}}$. We use
three hypotheses on a lattice. All simple factors in these conventions
are noncompact. In a one-factor group no projection condition is imposed.
\begin{description}[leftmargin=0pt,labelwidth=0pt,labelsep=0pt,style=nextline]
\item[Individual projections.]
For $|I|>1$ each $p_i(\Gamma)$ is dense in $G_i$. This is the
convention in \cite[footnote 5]{Survey}. For local points we also
use the following relaxation. Pass to adjoint coordinates
$\widehat G_i$ and put $L_i=\widehat G_i^+$, the subgroup generated by
the unipotent radicals of the rational parabolic subgroups.
We allow $\overline{p_i(\Gamma)}\supset L_i$ in these coordinates.
\item[Complementary projections.]
For every $i$, the image of $\Gamma$ in $G/G_i$ is dense.
Equivalently in a direct product, each projection to a proper
subproduct is dense. For an almost direct product of connected simple
Lie groups we use the quotient formulation. This is the hypothesis
of \cite{BS} for the cohomology comparison.
\item[One arithmetic block.]
For the application of Margulis arithmeticity~\cite[Chapter IX]{Mar}
we use irreducibility in the semisimple algebraic group sense.
In adjoint local coordinates the test used below is that for every
nonempty proper $J\subset I$,
\[
        \overline{p_J(\Gamma)}\ \supset\ \prod_{i\in J} L_i .
\]
In particular no such projection is discrete. Conversely, under the
individual plus-group hypothesis the absence of a discrete proper
projection gives this test by Lemma~\ref{lem:block}. Finite central
kernels are removed in making this test. This allows a compact quotient
of the groups of local points outside the plus groups.
\end{description}
For connected adjoint real groups the last two conditions coincide.
For two factors complementary and individual density also coincide.
With more factors the difference matters even over $\R$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.38\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Results & Hypothesis used for lattices \\
\midrule
Theorems~\ref{thm:pair}, \ref{thm:central}, \ref{thm:ideals},
\ref{thm:one} & The displayed spectral hypotheses in the respective theorems.\\
\addlinespace[3pt]
Theorem~\ref{thm:shalom} & Individual projections, allowing the plus-group relaxation.\\
\addlinespace[3pt]
Theorems~\ref{thm:fd}, \ref{thm:perm} & One block first, then individual projections by \S\ref{sub:blocksagain}.\\
\addlinespace[3pt]
Theorems~\ref{thm:char}--\ref{thm:arithchar} and~\ref{thm:limits} & One arithmetic block, or the stated arithmetic group.\\
\addlinespace[3pt]
\S\ref{sub:one2}, \S\ref{sec:planes} & Complementary projections for individual factor estimates. The whole-group bound in \S\ref{sub:one2} and the block versions in \S\ref{sub:planes-blocks} allow individual projections.\\
\addlinespace[3pt]
Theorem~\ref{thm:below} & Complementary projections.\\
\bottomrule
\end{tabularx}
\end{center}
Irreducibility of a representation always refers to invariant subspaces.
\subsection*{Averaging conventions}
We will frequently use positive averages. For a second countable locally compact group $D$ take a symmetric probability $\nu$ with strictly positive continuous Haar density and put $\mu=(\delta_e+\nu)/2$. In every continuous unitary representation $W$, the operator $W(\mu)$ is a positive contraction with fixed space $W^D$. On a representation with spectral gap and no fixed vectors its norm is strictly below one. Indeed, a sequence of unit vectors with expectations tending to one has displacement squared tending to zero in $L^1(\nu)$, hence in Haar integral on each compact set. For $g$ in a compact $Q$, bound the displacement by the sum of the displacements at $gy$ and $y$ and average over $y$ in a compact neighborhood of the identity. This gives uniform convergence on $Q$.

Let $U,V$ be unitary representations of a second countable locally compact group $D$ on $H,K$, and $T:H\to K$ bounded. All averages use probability measures. Put
\[
T_\nu=\int V(g)T U(g)^*\,d\nu(g),\qquad
D_\nu(T)=\int V(g)TT^* V(g)^*\,d\nu(g).
\]
Use weak operator integrals. For $\omega=\check\nu*\nu$ set
\[
b_\omega(T)=\int\|T^*V(g)T\|^2\,d\omega(g).
\]
The norms in $b$ are \emph{operator} norms. We may work on separable spaces, or use lower semicontinuity of the norms for measurability.

\begin{theorem}[Operator returns]\label{thm:transfer}
Suppose $z=\int V(g)T x_g\,d\nu(g)$ for a square integrable choice of input vectors. Then
\begin{equation}
\begin{aligned}
zz^*&\le \left(\int\|x_g\|^2\,d\nu(g)\right)D_\nu(T),\\
\|D_\nu(T)\|^2&\le b_\omega(T),\\
\|T_\nu x\|^2&\le\langle D_\nu^{U}(T^*)x,x\rangle
=\int\|T U(g)^*x\|^2\,d\nu(g).
\end{aligned}
\label{eq:tr1}
\end{equation}
The superscript specifies the output representation. $D_\nu(T)$ is the least positive operator working in the first inequality for all input fields. In particular
\begin{equation}
\|T_\nu\|^4\le \left(\int\|T^*V(g)T\|\,d\omega(g)\right)^2\le b_\omega(T)
\le\|(V\otimes\overline V)(\omega)\|\,\|T\|_{S_4}^4
\quad\text{if }T\in S_4.
\label{eq:tr2}
\end{equation}
\end{theorem}

Here is the spectral consequence, in a form allowing a sequence $T=T_n$. Let $\mu$ be symmetric and $\nu=\mu^{*n}$. If
\[
z_n=\int V(g)T_n x_{n,g}\,d\mu^{*n}(g),\qquad
\left(\int\|x_{n,g}\|^2\,d\mu^{*n}\right)^{1/2}\le C_n ,
\]
then
\begin{equation}
\boxed{\quad \limsup_n\|z_n\|^{1/n}
\le \limsup_n \left(C_n^4 b_{\mu^{*2n}}(T_n)\right)^{1/(4n)} .\quad}
\label{eq:tr3}
\end{equation}
A strict bound below one kills any fixed output admitting such representations at every large time. For $z_n=V(\mu)^n T_n x_n$ the spectral theorem also bounds
$\|\mathbf{1}_{\{|V(\mu)|\ge s\}} T_n x_n\|$ by $s^{-n}\|z_n\|$ for every $s>0$. The right action by $U$ is arbitrary and costs no factor.

\begin{proof} Let $L:L^2(\nu;H)\to K$ be the synthesis map $x_\bullet\mapsto z$. Its adjoint takes $y$ to $g\mapsto T^*V(g)^*y$, so $LL^*=D_\nu(T)$. This proves the first inequality and optimality by testing on $y$ and taking the supremum over unit inputs. The kernel of $L^*L$ is
\[
(g,h)\longmapsto T^*V(g^{-1}h)T.
\]
Taking pointwise vector norms bounds its operator norm by the norm of the scalar integral operator with the norms of these entries as kernel, hence by the scalar Hilbert--Schmidt norm $b_\omega(T)^{1/2}$. This proves the second inequality. Apply the first one to the adjoint average with input $V(g)^*y$ for all unit $y$ to get the third. For \eqref{eq:tr2} take $x_g=U(g)^*x$ with $\|x\|=1$. In the quadratic form of $L^*L$ each input then has norm one, giving the first-moment bound. Cauchy--Schwarz gives the second moment. Majorize the integrand of $b$ by the squared Hilbert--Schmidt norm. Its integral is
\[
\int\operatorname{Tr}\big(TT^*V(g)TT^*V(g)^*\big)\,d\omega(g)
=\left\langle (V\otimes\overline V)(\omega)TT^*,TT^*\right\rangle_{\rm HS}.
\]
This proves \eqref{eq:tr2} and \eqref{eq:tr3}. \end{proof}

\subsection{Families of operators} An important form uses a measurable family $T_w:H\to K$ on a probability space $(Z,\lambda)$ with $\int\|T_w\|^2\,d\lambda(w)<\infty$. Use $Tx=\int T_w x(w)\,d\lambda(w)$ on $L^2(Z;H)$. The kernel in the proof, now indexed by $(g,w)$, gives for $\int\|x(g,w)\|^2\,d\nu(g)d\lambda(w)\le1$
\begin{equation}
\boxed{\quad
\left\|\iint V(g)T_w x(g,w)\,d\nu(g)d\lambda(w)\right\|^4
\le
\iiint\|T_v^* V(s)T_w\|^2\,d\omega(s)d\lambda(v)d\lambda(w).
\quad}
\label{eq:tr3a}
\end{equation}
For pointwise unit inputs one may replace the fourth power by the second power on the left and use the first moment on the right. The input can depend on the entire pair of random variables. Estimates on the right are stable under replacing $T_w$ by $T_w\otimes 1$ and $V$ by $V\otimes W$ for any auxiliary representation $W$.

\subsection{Tensor products} For $T:L\to K_0\otimes L$ given by $Tu=\xi\otimes u$ and $V=V_0\otimes W$, the return integrand is $|\langle V_0(g)\xi,\xi\rangle|^2$ even for infinite-dimensional $L$ and arbitrary $W$. The same return computation in the two singular bases gives the following bound for every probability $\nu$
\begin{equation}
\|(V_0\otimes W)(\nu)\|^2\le \|(V_0\otimes\overline{V_0})(\check\nu*\nu)\|^{1/2}.
\label{eq:tr4}
\end{equation}
For \eqref{eq:tr4} write a unit tensor-space vector as a Hilbert--Schmidt operator $S:\overline L\to K_0$. With $\omega=\check\nu*\nu$, the squared norm of its average is
\[
\int\operatorname{Tr}\big(S^* V_0(g)S\overline{W(g)}^*\big)\,d\omega(g).
\]
Use the singular expansion $S=\sum b_i x_i y_i^*$. Apply Cauchy--Schwarz over $i,j,g$ with weights $b_i b_j$ to the coefficients of $V_0$ and $\overline W$ separately. Their squared integrals are the return integrals in the proof of \eqref{eq:tr2} for the positive operators with eigenvalues $\sqrt{b_i}$ in the two singular bases. The respective bounds are $\|(V_0\otimes\overline{V_0})(\omega)\|$ and $1$ since $\sum b_i^2=1$. Approximate by finite rank to conclude.
\section{Two factors and the fiber inner product}\label{sec:pair}

Let $G=A\times B\times D$, let $\Gamma<G$ be a lattice, and let $X=G/\Gamma$ with invariant probability $dx$. Write $K$ for the scalar representation on $L^2(X)$ and $K_0$ for its mean-zero summand. An \emph{extending part} of a representation $\pi$ of $\Gamma$ is a nonzero closed invariant subspace on which the given action is the restriction of a unitary representation of $G$. The unused factor $D$ may be trivial.

\begin{theorem}[The pair criterion]\label{thm:pair}
Suppose that $K_0|_B$ and $(K_0\otimes\overline{K_0})|_A$ have gaps. For all $\pi$ without extending part the restrictions of $V=\Ind_\Gamma^G\pi$ to $A\times B$ have a common gap. In particular these $\pi$ have a common gap on $\Gamma$.
For symmetric probabilities $\mu_A,\mu_B$ on the two factors put
\begin{equation}\label{eq:sh2}
 r=\|K_0(\mu_B)\|,\qquad t=\|(K_0\otimes\overline{K_0})(\mu_A)\|.
\end{equation}
If $r,t<1$, the joint spectral projection of $(V(\mu_A),V(\mu_B))$ on
$(\sqrt t,1]\times(\sqrt r,1]$ is zero for these $\pi$.
\end{theorem}

The two coordinates have different roles. The $B$-cut gives integrability of sections and a bound on their pointwise Gram matrices. This makes it possible to use the $A$-cut to obtain an identity for fiber inner products. We give the Gram bound with its dependence on the spectral parameter, since we will later use separate cuts on different factors.

\subsection{Pointwise Gram matrices}\label{sub:sh1}

We may work in separable representations. Any countable family of sections has essential ranges in a separable $\Gamma$-invariant subspace of $H_\pi$ after taking closed linear spans of translates. This applies to almost invariant sequences as well as individual vectors in the spectral cuts below.

Realize $V=\operatorname{Ind}_\Gamma^G\pi$ on $\mathcal V=L^2(X;H_\pi)$ by a measurable section $s$,
\[
(V(g)f)(x)=\pi(s(x)^{-1}g s(g^{-1}x))f(g^{-1}x).
\]

Fix the measures of \eqref{eq:sh2} with $r,t<1$, and write
$P=V(\mu_B)$, $Q=V(\mu_A)$, $S=K(\mu_B)$. These measures exist by the averaging argument of Section~\ref{sec:transfer}. For $\sqrt r<c<1$ put $E=\mathbf1_{[c,1]}(P)\mathcal V$.

\begin{lemma}\label{lem:gram}
For any finite list $f_1,\ldots,f_k\in E$ let $M(x)$ denote its pointwise Gram matrix and $\bar M$ the Gram matrix in $\mathcal V$. Then
\begin{equation}\label{eq:sh3}
 \|M\|_{L^2(\mathrm{HS})}\le C(c,r)\|\bar M\|_{\mathrm{HS}},\qquad
 C(c,r)=\left(\frac{1-r^2}{c^4-r^2}\right)^{1/2}.
\end{equation}
In particular $\|f\|_4\le C(c,r)^{1/2}\|f\|_2$ on $E$.
\end{lemma}

\begin{proof} First let $f\in E$ have norm one and $f_n=(P|_E)^{-n}f$. Then $\|f_n\|_2\le c^{-n}$ and $|f|\le S^n |f_n|$, using bars for the pointwise Hilbert norm. The scalar right side has mean at most $c^{-n}$ and mean-zero part of $L^2$ norm at most $(r/c)^n$. Thus
\[
\Pr\{|f|>2c^{-n}\}\le r^{2n}.
\]
Splitting the fourth moment at these thresholds gives an upper bound $16+16c^{-4}\sum_{n\ge0}(r^2/c^4)^n$. This proves the embedding even on noncompact quotients.

Now let $M_n$ denote the Gram field for the list $(P|_E)^{-n} f_i$. By applying Jensen to every linear combination,
\[
0\le M_n(x)\le (S M_{n+1})(x),\qquad
0\le\bar M_n\le c^{-2n}\bar M.
\]

The order comparison is pointwise in the cone of positive matrices. The Hilbert--Schmidt norm increases in this order by trace positivity. Put $L_n=\|M_n\|_{L^2(\mathrm{HS})}$. Orthogonality of constants and mean-zero entries gives
\[
 L_n^2\le r^2 L_{n+1}^2+(1-r^2)\|\bar M_{n+1}\|_{\rm HS}^2
 \le r^2 L_{n+1}^2+(1-r^2)c^{-4n-4}\|\bar M\|_{\rm HS}^2.
\]
The preliminary $L^4$ bound gives $L_n\le C_c c^{-2n}\sum_i\|f_i\|_2^2$ by the trace bound on positive matrices. Thus $r^n L_n\to0$ for this list. Summing the geometric series proves \eqref{eq:sh3}, independently of the number of sections.
\end{proof}

\subsection{A contracting space of operators}\label{sub:sh2}

Take inner products linear in the first entry. For $h\in L^4(X;H_\pi)$ put
\[
T_h:E\longrightarrow L^2_0(X),\qquad
T_h f=\langle f(\cdot),h(\cdot)\rangle-\langle f,h\rangle_{\mathcal V}.
\]

\begin{lemma}\label{lem:fourth}
With $C=C(c,r)$,
\begin{equation}
\|T_h\|_{S_4}^2\le C\|h\|_4^2 .
\label{eq:sh4}
\end{equation}
\end{lemma}

\begin{proof} For any finite orthonormal family $e_i$ in $E$ and nonnegative weights $w_i$, subtracting the mean decreases the squared norm, so
\[
\begin{aligned}
\sum_i w_i\|T_h e_i\|_2^2
&\le \int_X\sum_i w_i|\langle e_i(x),h(x)\rangle|^2\,dx\\
&\le \|h\|_4^2\left\|\sum_i w_i |e_i(\cdot)\rangle\langle e_i(\cdot)|\right\|_{L^2({\rm HS})}\\
&\le C\|h\|_4^2\left(\sum_i w_i^2\right)^{1/2}.
\end{aligned}
\]
The last line uses \eqref{eq:sh3} on $\sqrt{w_i}e_i$. The pointwise operator in the second line and the pointwise Gram matrix have identical nonzero eigenvalues. Diagonalize any finite-dimensional compression of $T_h^*T_h$ and use its eigenvalues as weights. The resulting uniform Hilbert--Schmidt bound on all compressions proves \eqref{eq:sh4} by exhausting a basis. \end{proof}

Since $A$ commutes with $B$, $E$ reduces $V|_A$. On $S_4(E,L^2_0(X))$ consider the isometries
\[
\Theta(a)T=K_0(a)T(V(a)|_E)^*.
\]
The two fiber unitaries cancel in the inner product, giving
\begin{equation}
T_{V(a)h}=\Theta(a)T_h .
\label{eq:sh5}
\end{equation}
There is a strict contraction
\begin{equation}
\|\Theta(\mu_A)\|_{S_4\to S_4}\le\sqrt t .
\label{eq:sh6}
\end{equation}
Indeed, for $R=\Theta(\mu_A)T$, operator Jensen gives
\[
0\le RR^*\le\int_A K_0(a)TT^*K_0(a)^*\,d\mu_A(a).
\]
The positive-operator comparison remains valid for the Hilbert--Schmidt norm by finite-dimensional compression. Conjugation on Hilbert--Schmidt operators is $K_0\otimes\overline{K_0}$, so
$\|R\|_{S_4}^2=\|RR^*\|_{\rm HS}\le t\|TT^*\|_{\rm HS}=t\|T\|_{S_4}^2$.
The maps in \eqref{eq:sh5} are norm continuous in the group variable by finite-rank approximation in $S_4$ and strong continuity. On the section side strong continuity in $L^4$ follows first on bounded sections by $L^2$ continuity and preservation of the essential supremum, then by approximation. Hence \eqref{eq:sh5} can be averaged and iterated.

\subsection{Exact vanishing and extension}\label{sub:sh3}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Choose $\sqrt t<d<1$. The projections defining
\[
F=E\cap\mathbf{1}_{[d,1]}(Q)\mathcal V
\]
commute. If $V|_{A\times B}$ has almost invariant unit vectors, then $F\ne0$, by applying both projections to such vectors. Indeed the squared distance of a unit vector $\xi$ from $E$ is at most $(1-\langle P\xi,\xi\rangle)/(1-c)$, and similarly for $Q$. Almost invariant vectors for $\pi$ give almost invariant constant fields for $V$. Dominated convergence gives pointwise convergence of the displacements to zero. It is uniform on compact sets since for every constant unit field the squared displacement at $g$ is at most $4|\Omega\setminus g\Omega|$, tending to zero at the identity by translation continuity for the finite-measure fundamental domain $\Omega=s(X)$.

Take $u\in F$ and $u_n=(Q|_F)^{-n}u$. For \emph{any fixed} $b\in B\times D$ we have
\[
V(b)u=Q^n V(b)u_n,\qquad
\|V(b)u_n\|_4=\|u_n\|_4\le C'_c d^{-n}\|u\|_2
\]
by Lemma~\ref{lem:gram}. In particular no invariance of $E$ under $B$ is needed. By \eqref{eq:sh4}--\eqref{eq:sh6},
\[
\|T_{V(b)u}\|_{S_4}
\le \sqrt C\, C'_c\,(\sqrt t/d)^n\|u\|_2 .
\]
It follows that $T_{V(b)u}=0$, and then $T_{V(g)u}=0$ for every $g\in G$ by \eqref{eq:sh5}. Pair with any $v\in F\subset E$. Translating both sections and using the cocycle rule, we obtain constant pointwise inner products on the whole closed $G$-span $W$ of $F$.
\begin{equation}
\langle f(x),h(x)\rangle=\langle f,h\rangle_{\mathcal V}\quad\text{a.e.},\qquad f,h\in W.
\label{eq:sh7}
\end{equation}
The passage to the closure uses continuity into $L^1$.

We now justify evaluation on this subspace. Restrict to a nonzero separable cyclic $G$-subspace $W_0$ of $W$, with action $U$. On a countable orthonormal basis \eqref{eq:sh7} gives a measurable field of isometries $L_x:W_0\to H_\pi$ realizing the sections by evaluation. Lift by $L(s(x)\gamma)=\pi(\gamma)^{-1}L_x$. The action law gives $L(gt)U(g)=L(t)$ for each $g$ and a.e. $t$. Consequently $L(gt)U(gt)=L(t)U(t)$ for each $g$ and a.e. $t$. Testing on a countable dense set and changing $(g,t)$ to $(gt,t)$ in the product Haar class, Fubini gives $L(t)U(t)=J$ a.e. for a single isometry $J$. Right equivariance yields $J U(\gamma)=\pi(\gamma)J$. Thus $JW_0$ carries the desired extension. In particular, in the absence of an extending part, $F=0$ for every allowed pair of cuts. For positive averages the joint spectral theorem gives the explicit bound
\[
\boxed{\ \|V(\mu_A*\mu_B)\|\le\max\{\sqrt r,\sqrt t\}.\ }
\]
Indeed the joint open rectangle $(\sqrt t,1]\times(\sqrt r,1]$ for $(Q,P)$ is a countable union of zero cuts. To see uniformity, take direct sums. The spectral projections commute with the sum, so they vanish jointly even on a direct sum of arbitrary multiplicity. Almost invariant vectors for such a sum would give a nonzero joint projection by the argument at the beginning of the proof. \end{proof}

\begin{remark}\label{rem:tensor}If $B$ has a mixing sequence on $X$, the scalar tensor norm in \eqref{eq:sh2} is bounded by $\|K_0(\mu_A)\|$. For bounded mean-zero $f,h$ use the mean-zero part of $(K(b)f)\bar h$. As $b$ runs along the mixing sequence the inner products of such functions tend to the tensor inner products by mixing of $f\bar f'$ with $h\bar h'$. The maps on finite sums of these tensors intertwine $A$ exactly. Integrate coefficients against $\mu_A$ and use density, as in Section~\ref{sec:one}.

\end{remark}
\section{Central summands and ideals of the full group algebras}\label{sec:central}

We now separate the two cuts, testing a vector in one against a vector in the other. This will locate the exceptional factor on the original representation space of the lattice. In the terminology of the unitary dual, it gives open sets on which restriction is an equivalence. See Bekka--Valette~\cite{BV} on the multiplier map and Bekka~\cite[Theorem B]{Bekka} on restrictions of irreducible representations of simple groups. For noncompact connected semisimple real Lie groups with finite center, and for the simply connected isotropic products in characteristic zero treated in \cite{Gor}, Gorfine separates nontrivial irreducible finite-dimensional lattice representations from the weak closure of the ambient restrictions. The local result below specifies a part of the spectrum on which restriction is invertible. For real Lie groups, Bader--Sauer~\cite[Theorems 112--113]{Survey} attribute to Bader, Sauer and Shalom intertwining and uniqueness theorems for the rigid part. Here the subsets of the dual will be specified by inequalities for averaging operators, and the proof takes place in the induced bundle.

Consider a second countable locally compact product $G=G_1\times\cdots\times G_m$ and a lattice $\Gamma<G$. Extra unused factors are allowed. Write $K_0$ for the mean-zero scalar representation on $X=G/\Gamma$. On the factors being tested choose symmetric probabilities $\mu_i$ with
\begin{equation}
r_i=\|K_0(\mu_i)\|,\qquad
t_i=\|(K_0\otimes\overline{K_0})(\mu_i)\|,\qquad
\theta_i=\max(\sqrt{r_i},\sqrt{t_i})<1 .
\label{eq:ce1}
\end{equation}
A mixing sequence in a complementary factor gives $t_i\le r_i$ by Remark~\ref{rem:tensor}. Lazy full-support averages with a positive continuous density component are convenient. For a representation $\pi$ of $\Gamma$ put $V=\operatorname{Ind}_\Gamma^G\pi$. Denote by $W_i$ the closed $G$-span in $V$ of the spectral subspace of $V(\mu_i)$ for $(\theta_i,1]$.

\begin{theorem}[Central decomposition]\label{thm:central}
For $i\ne j$, all sections $f\in W_i,\ h\in W_j$ have constant pointwise inner product,
\begin{equation}
\langle f(x),h(x)\rangle=\langle f,h\rangle\quad\text{for a.e. }x .
\label{eq:ce2}
\end{equation}
Let $H_i\subset H_\pi$ be the smallest closed subspace containing the essential values of all sections of $W_i$. The orthogonal projections onto $H_i$ are central in $\pi(\Gamma)''$. The intersection $H_i\cap H_j$ carries a canonical extension unitarily equivalent to $W_i\cap W_j$. Each extended group operator, extended by zero on the complement, belongs to $\pi(\Gamma)''$.

Suppose now that $\pi$ has no extending part. Then the $H_i$ are mutually orthogonal. On $H_i$ the induction has gap on every tested factor except possibly $i$, and on $(\sum H_i)^\perp$ it has gap on all tested factors. The upper spectral bound on each good factor is $\theta_j$. For a factor representation $\pi$ without extending part (in particular for an irreducible such $\pi$), at most \emph{one} factor can be exceptional in the entire induction.
\end{theorem}

Equivalently, in the general case the central summand seen by at least two tests extends to $G$, and the remaining central summands are each seen by at most one test. Theorem~\ref{thm:sharp} realizes the exceptional factor even for an irreducible permutation representation. This is a decomposition of the lattice coefficient space, stronger than a restriction on simultaneous spectral parameters of individual ambient constituents.

\subsection{Inner products between distinct spectral subspaces}\label{sub:ce1}
\begin{proof}[Proof of Theorem~\ref{thm:central}]
Write $P_i=V(\mu_i)$, fix $c>\theta_i$ with $c<1$ and take $E=\mathbf1_{[c,1]}(P_i)\mathcal V$. Use the centered pairing $T_h$ of Lemma~\ref{lem:fourth}. With $C_i(c)=C(c,r_i)$, it satisfies
\begin{equation}\label{eq:ce3}
\|T_h\|_{S_4}^2\le C_i(c)\|h\|_4^2 .
\end{equation}

Take $h\in\mathbf{1}_{[b,1]}(P_j)\mathcal V$ with $b>\theta_j$. For \emph{any} $g\in G$ let $h_n=V(g)P_j^{-n}h$ and let $\nu$ be the conjugate by $g$ of $\mu_j^{*n}$. This is supported on $G_j$, so acts on $E$. The two fiber unitaries cancel and the averages are real, whence
\[
T_{V(g)h}=\int K_0(a)T_{h_n}(V(a)|_E)^*\,d\nu(a).
\]
The formula follows on bounded tests by integration, or by continuity on $L^4$ and \eqref{eq:ce3}. By the Gram estimate underlying \eqref{eq:ce3} on a single section for the $j$-cut, $\|h_n\|_4\le C_j(b)^{1/2}b^{-n}\|h\|_2$. The tensor norm on $\check\nu*\nu$ is $t_j^{2n}$ by conjugation. Thus Theorem~\ref{thm:transfer} gives
\begin{equation}
\|T_{V(g)h}\|\le \sqrt{C_i(c)C_j(b)}
 \left(\frac{\sqrt{t_j}}{b}\right)^n\|h\|_2 .
\label{eq:ce4}
\end{equation}
Let $n\to\infty$. Translating both arguments, varying the cuts and closing in $L^2$ gives \eqref{eq:ce2} by continuity of the inner product into $L^1$. The first section was only in the $i$-cut and the second only in the $j$-cut. This is the step that separates the exceptional factors.

\subsection{Evaluation and central support}\label{sub:ce2}

Use equivariant lifts to $G$ with $f(t\gamma)=\pi(\gamma)^{-1}f(t)$. We may define $H_i$ using essential values on all of $G$. Indeed the span obtained on a fundamental domain is the same. If a vector is orthogonal to the values there, it is orthogonal to the values on every left translate of that domain by $G$-invariance of $W_i$. Integrating the translates and using Fubini gives the assertion on $G$. Thus $H_i$ reduces $\pi$. Each unitary in $\pi(\Gamma)'$ acts pointwise on sections preserving the cuts and their spans, so $H_i$ also reduces this commutant. Its projection is central.

Write $W_{ij}=W_i\cap W_j$. The projection onto $W_i$ is the join of the conjugates by $V(G)$ of the $i$-cut projection. It belongs to $V(G_i)''$ and commutes with $V(G)$, since $G_i$ is a direct factor. In particular the two span projections commute. On $W_{ij}$, \eqref{eq:ce2} gives evaluation isometries $L(t):W_{ij}\to H_\pi$ with $L(gt)V(g)=L(t)$ on this subspace. As in Section~\ref{sec:pair},
\begin{equation}
J=L(t)V(t)|_{W_{ij}}\quad\text{a.e.},\qquad
J V(\gamma)|_{W_{ij}}=\pi(\gamma)J .
\label{eq:ce5}
\end{equation}
This isometry has range in $H_i\cap H_j$. It commutes in the intertwining sense with every unitary in $\pi(\Gamma)'$ acting pointwise on $W_{ij}$, directly by evaluating the two fields for each fixed unitary. In particular $JJ^*$ is central and $JV(g)|_{W_{ij}}J^*\in\pi(\Gamma)''$.

For the reverse inclusion pass to $(JW_{ij})^\perp$ in the lattice representation. Induction, the spectral cuts and all span projections respect this orthogonal splitting. The new $W_{ij}$ is zero by \eqref{eq:ce5}, since evaluation of any section in it lands in both summands. The new $W_i,W_j$ are therefore orthogonal by commutation of their projections. By \eqref{eq:ce2}, $\langle f(t),h(t)\rangle=0$ a.e. for each $f,h$ from the respective spaces. Applying this to all left translates of $h$ and then Fubini gives $\langle f(t),h(s)\rangle=0$ for a.e. pair $(t,s)$. Their essential value spans are orthogonal. This proves $H_i\cap H_j=JW_{ij}$.

All evaluation arguments can first be made on separable subrepresentations. Equivalently, \eqref{eq:ce5} on each separable cyclic span is uniquely determined by the a.e. formula, so the isometries agree on overlaps by working in the closed sum of two spans. This defines $J$ also in arbitrary multiplicity. For the extension on the union of the pair summands split the commuting central projections into disjoint pieces and use one pair on each piece, since each extension commutes with the other central projections. On $H_i^\perp$ the $i$-cut is zero by definition. This proves Theorem~\ref{thm:central}. \end{proof}

\textbf{Cocycle form.} On a standard probability space with a measurable separable Hilbert bundle, suppose the cocycle acts by $V(g)f(x)=u(g,x)f(g^{-1}x)$. Form the measurable subbundles spanned pointwise by countable dense sets of sections in $W_i$. The subbundles are invariant for each fixed $g$ up to null sets. Their intersection for $i\ne j$ is isometrically identified with the constant bundle of fiber $W_{ij}$, carrying the constant cocycle $V|_{W_{ij}}$. Indeed take a countable orthonormal basis of $W_{ij}$. By \eqref{eq:ce2} it evaluates to an orthonormal system a.e., giving isometries $L_x$ satisfying $u(g,x)L_{g^{-1}x}=L_x V(g)|_{W_{ij}}$. The sections in $W_i\ominus W_{ij}$ are pointwise orthogonal to $W_j$ by \eqref{eq:ce2} and commutation of the span projections. Countable dense sets and subsequence convergence a.e. give the assertion for the closed pointwise spans. This establishes the common subbundle assertion without a homogeneous base.

\subsection{Ideals of the full group algebras}\label{sub:ce3}

Let $\iota:C^*(\Gamma)\to M(C^*(G))$ be the canonical homomorphism. On $[-1,1]$ set $p_i(t)=(t-\theta_i)_+$. Write $a_i=p_i(\mu_i)$ by functional calculus in $M(C^*(G))$, and let $J_i$ be the closed ideal generated by $C^*(G)a_i C^*(G)$.

Fix a measurable section $s$ with fundamental domain $\Omega$ of measure one. For scalar $u\in L^2(X)$ write $C_u\xi=u\otimes\xi$. Let $I_i$ be the closed ideal of $C^*(\Gamma)$ generated by the elements $b_i(u,v)$ characterized for all $\pi$ by
\begin{equation}
\pi(b_i(u,v))=C_u^*p_i(V(\mu_i))C_v .
\label{eq:ce6}
\end{equation}
They exist by uniform polynomial approximation. For each power of $V(\mu_i)$, integrate the scalar weight $\overline{u(x)}v(g^{-1}x)$ on each level set of the lattice cocycle against $dx$ and the corresponding convolution power. The resulting $\ell^1$ norm is at most $\|u\|_2\|v\|_2$. The constant power uses $\delta_e$. The polynomial limits are Cauchy in full norm by \eqref{eq:ce6}.

\begin{theorem}[The pair ideals]\label{thm:ideals}
With \eqref{eq:ce1},
\begin{equation}
\iota(I_i)=J_i\subset C^*(G),\qquad
\iota:I_i\cap I_j\xrightarrow{\;\cong\;} J_i\cap J_j\quad(i\ne j).
\label{eq:ce7}
\end{equation}
The same isomorphism holds for the closed sums of all pair intersections. In particular $\ker\iota\cap I_i$ annihilates $I_j$ for $j\ne i$. When there are at least two tested factors the isomorphic ideals contain the trivial representations in their open spectra.
\end{theorem}

\begin{proof} The essential subspace of $\pi(I_i)$ is exactly $H_i$. Indeed compressions in \eqref{eq:ce6} recover the essential value span of the range of $p_i(V(\mu_i))$ by testing $u$ and using density of simple tensors. Taking the ideal generates its $\Gamma$-span. A section with values there has all its $G$-translates with values there by the cocycle formula, proving the assertion. This characterization also gives independence of the section and the choice of continuous function positive precisely on the cut, since representations distinguish closed ideals.

For any ambient representation $\sigma$, the induction of its restriction identifies with $K\otimes\sigma$ by multiplying each section by $\sigma(s(x))$. The $K_0\otimes\sigma$ summand has $\mu_i$ norm at most $\sqrt{t_i}$ by \eqref{eq:tr4}. On the constants the compression to the scalar constant coordinate after this change of variables sends $C_v$ to $\sigma(F_v)$ with
\[
F_v(t)=1_\Omega(t)v(t\Gamma)\in L^1(G).
\]
Consequently, testing on every $\sigma$ gives
\begin{equation}
\iota(b_i(u,v))=F_u^* a_i F_v .
\label{eq:ce8}
\end{equation}
This lies in $J_i$. The image of $I_i$ contains all left and right translates of \eqref{eq:ce8} by lattice unitaries. Equivalently it contains $F^*a_i F'$ for finite sums $F,F'$ of \emph{right} translates of the $F_u$. Such sums are dense in $L^1(G)$ by the partition into $\Omega\gamma$, using density of $L^2$ in $L^1$ on a set of finite measure. A $C^*$-homomorphism has closed range. This gives equality onto $J_i$ even for a nonuniform lattice.

For two ideals the closed span of products equals the intersection. Thus the image of $I_i\cap I_j$ is $J_i\cap J_j$. In any $\pi$ its essential subspace is $H_i\cap H_j$ by the central support description. By Theorem~\ref{thm:central} this subspace carries a representation of $G$ extending the action. Hence
\[
\|\pi(x)\|\le\|\iota(x)\|\qquad(x\in I_i\cap I_j).
\]
Taking all $\pi$ proves isometry. On the sum of intersections use the central partition of \S\ref{sub:ce2}. Finally $a_i$ has value $1-\theta_i>0$ at the trivial representation, proving the claim about the open spectra. \end{proof}

Thus restriction identifies open neighborhoods of the trivial representations in the two unitary duals, including their Fell topologies. Indeed nondegenerate representations of an ideal extend uniquely to the containing algebra on the same space, with unchanged intertwiners. Put $I=\overline{\sum_{i<j}I_i\cap I_j}$ and $J=\overline{\sum_{i<j}J_i\cap J_j}$, where the sums run over the tested factors. If $\sigma$ is a representation of $G$ nondegenerate on $J$, then $\sigma|_\Gamma$ is nondegenerate on $I$ by \eqref{eq:ce7}. Conversely transport the action of $I$ to $J$ by the isomorphism and extend to $C^*(G)$. Its restriction agrees with the original action since the products $\iota(\gamma)\iota(x)=\iota(\gamma x)$ for $x\in I$ determine this restriction on a dense subspace. The resulting maps of open spectra are inverse homeomorphisms by the ideal description of the Fell topology. For the extension in \eqref{eq:ce5}, the representation of $G$ on $W_{ij}$ is nondegenerate on $J_i\cap J_j$. Indeed its $i$- and $j$-cuts each generate it by the commuting span projections. Thus it is exactly the extension furnished by \eqref{eq:ce7}. On a triple overlap the same conclusion holds for the triple product of ideals by \eqref{eq:ce8} and nondegeneracy on all three lattice ideals, proving agreement of the extensions. For a factor representation with no extending part, nonzero restriction to two $I_i$ would force the whole representation to extend.

\subsection{A tracial spectral gap}\label{sub:ce4}

\begin{corollary}\label{cor:tracial} Suppose \eqref{eq:ce1} holds on two factors $i,j$ and every continuous normalized trace of $G$ is trivial. Then every $\pi$ generating a finite von Neumann algebra with a faithful normal tracial state has the same gap on the complement of its invariants. For positive averages and $\pi^\Gamma=0$,
\begin{equation}
\left\|\operatorname{Ind}_\Gamma^G(\pi)(\mu_i*\mu_j)\right\|
 \le \max(\theta_i,\theta_j).
\label{eq:ce9}
\end{equation}

\end{corollary}
\begin{proof}Put $z$ equal to the central projection of $H_i\cap H_j$. If $z\ne0$, \eqref{eq:ce5} realizes the extension \emph{inside} the corner $z\pi(\Gamma)''$. Composing with its faithful normalized trace gives a continuous trace on $G$ (strong continuity on bounded sets implies ultraweak continuity). It is one everywhere. Faithfulness applied to $(U(g)-z)^*(U(g)-z)$ then gives $U(g)=z$. Thus $H_i\cap H_j$ is precisely the invariant space, since invariant vectors also produce constant sections in both cuts. The two upper spectral projections in the induction therefore have zero product when there are no invariants. Joint spectral calculus gives \eqref{eq:ce9}. Compression to constant fields and truncation give a common finite test on $\Gamma$ as in Section~\ref{sec:finite}.\end{proof}
\clearpage
\part{Lattices over local fields}
\section{Scalar gaps and the arithmetic model}\label{sec:arithmetic}

We use the projection conventions of Section~\ref{sec:conventions}.
The local groups are groups of points of connected semisimple algebraic
groups over nondiscrete local fields. We separate the almost simple
adjoint factors, including those obtained by restriction of scalars.
There are no compact factors unless explicitly retained in a global
construction. Rank is the sum of the local split ranks. The standard
arithmetic lattice of \S\ref{sub:ch3} supplies a single block. In
Section~\ref{sec:shalom} we recover such blocks from the weaker
individual projection hypothesis.

The scalar estimate needed in this part involves a single automorphic quotient at a time. There is no uniformity requirement in the field, the global form or the place. We explain how to get the estimate in small characteristic before passing to arbitrary finite covers.

\subsection{The adelic estimate}\label{sub:ch2}

Let $F$ be a global field, $\mathbf G$ connected, simply connected and absolutely almost simple over $F$, $G_v=\mathbf G(F_v)$, and
\[
Y=\mathbf G(\mathbb A_F)/\mathbf G(F)
\]
with invariant probability $m$. Fix two distinct isotropic places $v,w$. We use
\begin{equation}
G_v\curvearrowright L^2_0(Y,m)\quad\text{has spectral gap}.
\label{eq:ch5}
\end{equation}
Strong approximation~\cite[II.6.8]{Mar} away from each isotropic place gives ergodicity of its group on $Y$ (invariant functions descend to the other coordinates and are invariant under a dense group). Thus each acts mixingly by Howe--Moore~\cite{Ciob}, using $\mathbf G(F_v)^+=G_v$ by local Kneser--Tits.

Over number fields use the property $\tau$ theorem of Einsiedler, Margulis, Mohammadi and Venkatesh~\cite[Theorem 4.1]{EMMV}. Over function fields the estimate follows from Mohammadi and Tamam~\cite[Theorem 1.2]{MT} for groups admitting no nonstandard isogenies. We give the restriction argument for the outstanding types, keeping the two places fixed.

\subsection{Restriction from a split subgroup in small characteristic}\label{sub:ch2.1}

We use a form of the Burger--Sarnak restriction principle
\cite[Theorem 1.1(a)]{BurgerSarnak}. For the transfer of property
$\tau$ over number fields see \cite[\S4.2(3)]{EMMV}. Here we prove
the fixed-place estimate over a function field, using a second
isotropic place to move the measure carried by the split subgroup.

The exclusion in \cite[Theorem 1.2]{MT} concerns types $B_n,C_n$
($n\ge2$) and $F_4$ in characteristic two, and $G_2$ in
characteristic three. All of these are isotropic over a global
function field by Harder's theorem in the form recorded in
\cite[p.~914]{Prasad}. Indeed the anisotropic absolutely almost
simple groups there have absolute type $A$. We use this only to
produce a split subgroup.

\begin{proposition}[Transfer from a split subgroup]\label{prop:split}
In the notation of \S\ref{sub:ch2}, suppose $F$ is a global function
field and $i\colon\mathrm{SL}_2\to\mathbf G$ is an $F$-homomorphism
with finite kernel. Let $H=\mathrm{SL}_2(F_v)$. For a symmetric lazy
probability $\mu$ on $H$ with a strictly positive continuous density
component, write $P_0$ for its average on
\[
        Y_0=\mathrm{SL}_2(\mathbb A_F)/\mathrm{SL}_2(F)
\]
and $P$ for the average on $Y$ through $i$. For distinct isotropic
places $v,w$ as above,
\[
             \|P|_{L^2_0(Y,m)}\|\le
             \|P_0|_{L^2_0(Y_0)}\|<1 .
\]
In particular \eqref{eq:ch5} holds in all the excluded types.
\end{proposition}

\begin{proof}
The morphism exists for an $F$-isotropic group by
\cite[I.1.6.3]{Mar}, as used in \cite[\S7.2]{DGGHL}. Its local
image is unbounded since the diagonal split torus has finite kernel.
The map of adelic quotients need not be injective for the argument.
Write $\eta$ for the pushforward of the invariant probability on $Y_0$.

\emph{A quadratic form on translates.}
Set $r=\|P_0|_{L^2_0(Y_0)}\|$. We use \cite[Theorem 1.2]{MT}
only for the split group of type $A_1$. This gives $r<1$ by the
averaging argument of Section~\ref{sec:transfer}. Laziness gives
$\operatorname{spec}(P_0)\subset[0,r]\cup\{1\}$. For
$q(t)=(1-t)(r-t)$ we therefore have $q(P_0)\ge0$.
Every $b\in\mathbf G(\mathbb A_F^v)$, the group of adeles away
from $v$, commutes with $i(H)$. Pulling a test $\phi\in C_c(Y)$
back by the map $Y_0\to Y$ followed by translation by $b$ intertwines
each power of the two averaging operators. Consequently
\begin{equation}\label{eq:ch6}
  \int_Y \overline{\phi}\, q(P)\phi\, d(b_*\eta)\ge0 .
\end{equation}
Here $P\phi(y)=\int_H\phi(i(h)^{-1}y)\,d\mu(h)$ is defined
pointwise. The factor $1-t$ removes constants separately for
each translated measure, even when its mean of $\phi$ is nonzero.

\emph{Smoothing and convergence.}
Choose a compact open subgroup $U^v$ of $\mathbf G(\mathbb A_F^v)$,
denote its Haar probability by $m_{U^v}$, and put
$\eta'=m_{U^v}*\eta$. Take any sequence $b_j\to\infty$ in $G_w$.
We claim that $(b_j)_*\eta'$ converges to $m$ on $C_c(Y)$.
First fix a locally constant compactly supported function $u$.
There is a compact open subgroup $U_v<G_v$ leaving $u$ invariant.
Indeed the nonzero level sets are finitely many compact open sets,
and their stabilizers are open by continuity and compactness.
Since $U_v$ commutes with $b_j$,
\[
 \int u(b_j y)\,d\eta'(y)=\int u(b_j y)\,d\zeta(y),
 \qquad
 \zeta=m_{U_v}*\eta'=m_{U_v\times U^v}*\eta .
\]
The last convolution is absolutely continuous with respect to $m$.
For an $m$-null set $E$ and each $y$ the inverse image of $E$
under $g\mapsto gy$ is Haar-null by the quotient integral formula.
The averaging subgroup is open in the full adelic group, so its
Haar probability also gives this inverse image mass zero. Integrate
in $y$ to conclude.

Write $h=d\zeta/dm$. Choose $h_l\in L^2(m)$ with
$\|h_l-h\|_1\to0$. For each fixed $l$, mixing of $G_w$ gives
\[
 \lim_j\int u(b_j y)h_l(y)\,dm(y)
      =\left(\int u\,dm\right)\left(\int h_l\,dm\right).
\]
The error in replacing $h_l$ by $h$ on either side is at most
$\|u\|_\infty\|h_l-h\|_1$, uniformly in $j$. Since $\int h\,dm=1$
this proves the claim for $u$. Uniform approximation by locally
constant compactly supported functions proves it for all $C_c(Y)$.
The auxiliary $U_v$ was chosen after the test. The sequence of
measures in the claim is independent of that choice.

\emph{Passage to the spectrum.}
The measures $(b_j)_*\eta'$ are averages of the translates in
\eqref{eq:ch6}. Their quadratic forms remain nonnegative.
The function $\overline\phi\,q(P)\phi$ is continuous by dominated
convergence applied to the convolution powers, and is supported in
$\supp\phi$. Passing to the limit gives
$\langle q(P)\phi,\phi\rangle_{L^2(m)}\ge0$. Since $P$ is a
self-adjoint contraction on $L^2(m)$, $q(P)$ is bounded. Density of
$C_c(Y)$ extends positivity to the whole space. Thus no spectrum
lies in $(r,1)$. A $1$-eigenvector is $H$-invariant by the
displacement formula and full support of $\mu$. Mixing of $G_v$
along an unbounded sequence in $i(H)$ rules out such a vector in
$L^2_0(Y,m)$. As $1$ is isolated and $P$ is positive, the desired
norm bound follows. Almost $G_v$-invariance would imply almost
$H$-invariance, proving \eqref{eq:ch5}.
\end{proof}

\subsection{Integral points}\label{sub:ch3}

First take $\mathbf G$ simply connected as in \S\ref{sub:ch2}. Include all archimedean places in $S$. Set $I=\{u\in S:G_u\text{ noncompact}\}$ and $L=\prod_{u\in I}'G_u$. Choose integral compact open groups at the finite places outside $S$ from a faithful embedding, and take the full groups at $S\setminus I$. Their product $C$ is compact open in the complementary restricted product. Put
\[
\Lambda=\mathbf G(F)\cap(L\times C)
\]
and identify it with its injective projection to $L$. This is the standard group of $S$-integral points. Strong approximation away from one place of $I$ gives
\begin{equation}
L/\Lambda\simeq C\backslash Y .
\label{eq:ch7}
\end{equation}
Indeed every adele can be moved into $L\times C$ by right multiplication by a rational point, and two representatives there agree in the double quotient exactly when their $L$-coordinates differ by $\Lambda$ on the right. Compactness of $C$ and discreteness of the rational points give discreteness of $\Lambda$, and the pushed probability gives finite covolume. This works for infinite $S$ as well.

We will call this group $\Lambda$ the standard lattice. The following are the precise arithmeticity inputs used below.
\begin{enumerate}
\item If $S$ is finite, an $S$-arithmetic subgroup in a connected absolutely almost simple group is, up to finite index, the image with finite central kernel of a finite-index subgroup of the standard lattice of its simply connected cover. See \cite[proof of Proposition 7.1]{BBHP}. For infinite $S$ we use the simply connected group itself and commensurability.
\item For a Margulis-irreducible lattice of total rank at least two, the description by arithmeticity gives the same assertion for a suitable global field and a finite set of places. The sum of the ranks is preserved. The local maps from the noncompact places have central kernel and closed normal cocompact image. This is the reduction of \cite[IX.1.11 and Remark IX.1.6(i)]{Mar}, as used in \cite[Theorem 3.4 and proof of Proposition 3.5]{DGGHL}. We keep the integral conditions at omitted places as in \eqref{eq:ch7}.
\end{enumerate}
In the single noncompact place case of rank at least two the standard lattice has Kazhdan's property~(T). With at least two places in $I$, strong approximation away from each $w\in I$ gives dense projection to the complementary product. On $L^2_0(L/\Lambda)$ each $G_v$, $v\in I$, has a gap by \eqref{eq:ch5} and \eqref{eq:ch7}, and acts mixingly by Howe--Moore.

\section{Finite-dimensional twists and finite covers}\label{sec:finite}

We first pass from the scalar gap to all finite covers. This avoids any congruence subgroup hypothesis. For comparison, the qualitative passage to a fixed finite cover is used in \cite[Lemma 3.1]{KM}. Our estimate has a loss independent of the index.
\begin{theorem}\label{thm:fd}
Let $\Gamma$ be a Margulis-irreducible lattice of rank at least two as in Section~\ref{sec:arithmetic}, or an $S$-arithmetic subgroup of a connected absolutely almost simple group of $S$-rank at least two, simply connected if $S$ is infinite. Then $\Gamma$ has property $(T;\mathrm{FD})$. There exist a finite set $Q\subset\Gamma$ and $\kappa>0$ such that every finite-dimensional unitary representation $\pi$ satisfies
\[
\max_{q\in Q}\|\pi(q)\xi-\xi\|\ \ge\ \kappa\,\|\xi-P_{\pi^\Gamma}\xi\|.
\]
In particular all finite transitive permutation representations have a common gap on the mean-zero spaces.
\end{theorem}
This gives the property $\tau$ conclusion for Margulis-irreducible lattices in \cite[Conjecture 107]{Survey}. For the individual-density convention see also Section~\ref{sub:blocksagain}. For products with a property~(T) factor, Lubotzky and
Zimmer~\cite[Corollary~2.6(i)]{LZ} obtain $(T;\mathrm{FD})$ when
the lattice projects densely to the complementary group and that
group has no nontrivial finite-dimensional unitary representations.
See also \cite[\S6]{LSV} for the arithmetic setting. We prove a
bound for induction that retains the scalar norm of each chosen averaging measure.

\subsection{Transfer by a fiber inner product}\label{sub:fd1}

Let $A,B$ be second countable locally compact groups, $\Lambda<A\times B$ a lattice with dense projection to $B$, and $X=(A\times B)/\Lambda$ with invariant probability. Assume $A$ is noncompact with the Howe--Moore property and $B$ has no nontrivial continuous finite-dimensional unitary representations. Let $K_0$ be the Koopman representation on $L^2_0(X)$.

For a nontrivial irreducible unitary $\pi:\Lambda\to U(H)$ of finite dimension $d$ set $V=\operatorname{Ind}_\Lambda^{A\times B}\pi$, with space $\mathcal V$. Use a measurable section $s$ to identify $\mathcal V$ with $L^2(X;H)$. Thus
\[
(V(g)f)(x)=\pi(c(g,x))f(g^{-1}x),\qquad
c(g,x)=s(x)^{-1}g s(g^{-1}x).
\]

\begin{theorem}[Finite-dimensional transfer]\label{thm:finite}
For any probability $\mu$ on $B$, viewed also as a measure on $A\times B$,
\begin{equation}
\boxed{\quad\|V(\mu)\|^2\le\|K_0(\mu)\|.\quad}
\label{eq:fd1}
\end{equation}
More precisely, for every finite complex Borel measure $\nu$ on $B$,
\begin{equation}
\|(V\otimes\overline V)(\nu)\|\le\|K_0(\nu)\|.
\label{eq:fd2}
\end{equation}
In particular the tensor product on the left, restricted to $B$, is weakly contained in $K_0|_B$.
\end{theorem}

\begin{proof} For any finite-dimensional unitary $\rho$ of $\Lambda$, the $A$-invariant subspace of $\operatorname{Ind}\rho$ is exactly the constant sections with values in the fixed space of $\rho$. Indeed BBHP~\cite[Proposition 5.1]{BBHP} identifies it with the subrepresentation of $\rho$ extending continuously through the projection to $B$. Any such extension is trivial by hypothesis. In particular $V$ has no $A$-invariants. In
\[
W=\operatorname{Ind}_\Lambda^{A\times B}(\pi\otimes\bar\pi)
\]
the $A$-invariants form the line of the constant section $I_H/\sqrt d$, using $H\otimes\bar H=\mathrm{HS}(H)$ and Schur's lemma. Here $W$ has a single base variable, while $V\otimes\overline V$ has two.

Use inner products linear in the first entry. For bounded sections $f,h$ put
\[
F_a(f,h)(x)=\sqrt d\,\langle (V(a)f)(x),h(x)\rangle,\qquad a\in A.
\]
Its mean tends to zero as $a\to\infty$ by Howe--Moore on $V$. For a second pair $f',h'$ we have
\begin{equation}
\begin{aligned}
\langle F_a(f,h),F_a(f',h')\rangle
&=d\,\langle W(a)[f\otimes\overline{f'}], [h\otimes\overline{h'}]\rangle\\
&\longrightarrow\langle f,f'\rangle\,\overline{\langle h,h'\rangle}.
\end{aligned}
\label{eq:fd3}
\end{equation}
Brackets denote pointwise tensors, in $L^2$ by boundedness. For the limit, Howe--Moore replaces $W(a)$ weakly by the projection onto the invariant line. The scalar product with the unit section on that line is $\langle f,f'\rangle/\sqrt d$, giving the exact cancellation of $d$.

Let $K$ denote ordinary scalar translation, including constants. Commutation of $A$ and $B$ and cancellation of the two identical fiber unitaries give the exact identity
\begin{equation}
K(b)F_a(f,h)=F_a(V(b)f,V(b)h)\qquad(b\in B).
\label{eq:fd4}
\end{equation}
For a finite tensor sum $z=\sum_i f_i\otimes\overline{h_i}$ with bounded sections let $D_a z$ be the mean-zero part of $\sum_i F_a(f_i,h_i)$. Equations \eqref{eq:fd3}--\eqref{eq:fd4} imply
\[
\|D_a z\|\to\|z\|,\qquad
\langle K_0(b)D_a z,D_a z'\rangle
\to \langle(V\otimes\overline V)(b)z,z'\rangle.
\]
The coefficients are bounded by $\|D_a z\|\,\|D_a z'\|$. Integrate against $\nu$, apply the operator norm bound and use density of the test tensors to get \eqref{eq:fd2}. This argument takes the limit for each fixed $\pi$.

For unit $f,h\in\mathcal V$, Cauchy--Schwarz for $\mu$ and then \eqref{eq:fd2} give
\[
|\langle V(\mu)f,h\rangle|^2
\le\int_B|\langle V(b)f,h\rangle|^2\,d\mu(b)
=\langle (V\otimes\overline V)(\mu)(f\otimes\bar f),h\otimes\bar h\rangle
\le\|K_0(\mu)\|.
\]
This proves \eqref{eq:fd1}. \end{proof}

\subsection{All finite covers and a lattice average}\label{sub:fd2}

Suppose $B_0\le B$ is a closed subgroup with spectral gap on $L^2_0(X)$. Fix one probability $\mu$ on $B_0$ with $r=\|K_0(\mu)\|<1$, for instance a lazy average as in Section~\ref{sec:transfer}. The same measure has norm at most $\sqrt r$ on every $\operatorname{Ind}\pi$ for finite-dimensional $\pi$ without invariants, by orthogonal decomposition.

For every finite-index $\Lambda'<\Lambda$, induction in stages identifies
\[
L^2((A\times B)/\Lambda')\ \simeq\
\operatorname{Ind}_\Lambda^{A\times B}\ell^2(\Lambda/\Lambda').
\]
The constants of the permutation fiber give the base representation. The other summands satisfy \eqref{eq:fd1}. On the full mean-zero space of the cover the bound is therefore $\max(r,\sqrt r)=\sqrt r$. This applies unchanged to finite-dimensional unitary twists on $\Lambda'$ after deleting global invariants, by inducing the twist first to $\Lambda$.

Push $\mu\times dx$ to a probability $\eta$ on $\Lambda$ by $(b,x)\mapsto c(b,x)$. Compression to constant sections $J$ gives
\begin{equation}
\pi(\eta)=J^*V(\mu)J,\qquad
\|\pi(\eta)\|\le\sqrt r
\quad(\pi^\Lambda=0,\ \dim\pi<\infty).
\label{eq:fd5}
\end{equation}
Choose finite $Q$ with $2\eta(\Lambda\setminus Q)<(1-\sqrt r)/2$. For unit $\xi$ in such a $\pi$,
\[
1-\sqrt r\le\|\xi-\pi(\eta)\xi\|
\le\max_{q\in Q}\|\xi-\pi(q)\xi\|+2\eta(\Lambda\setminus Q).
\]
This proves $(T;\mathrm{FD})$ with $\kappa=(1-\sqrt r)/2$. One choice of $\eta$ works for all dimensions.

\subsection{Passage to the given lattice}\label{sub:fd3}

\begin{proof}[Proof of Theorem~\ref{thm:fd}]

Use the simply connected standard model of Section~\ref{sec:arithmetic}. If only one place contributes, its rank is at least two and the lattice has property (T). Otherwise, for \emph{each} noncompact place $v$ choose a different noncompact place $w$. Take
\[
A=G_w,\qquad B=\prod_{u\in I\setminus\{w\}}'G_u,\qquad B_0=G_v.
\]
Strong approximation gives density in $B$. Triviality of continuous finite-dimensional unitary representations follows by taking their normalized traces on each factor and using BBHP~\cite[Proposition 2.2]{BBHP}. The $G_v$-gap on the standard quotient is exactly the scalar input \eqref{eq:ch5} and \eqref{eq:ch7}, including \S\ref{sub:ch2.1}. This proves the uniform gap of \S\ref{sub:fd2} at every contributing place, even for infinite $I$. The bound may depend on the place and the base quotient. Fixing any one of these places gives \eqref{eq:fd5} for the standard lattice.

For completeness, $(T;\mathrm{FD})$ passes to quotients and in both directions across finite index. Use the equivalent formulation excluding sequences of almost invariant unit vectors in finite-dimensional representations without invariants, valid by countability. For passage from $D$ to a finite-index subgroup $H$, induce a putative sequence on $H$ to $D$ and use the normalized constant fields on the finite coset set. Each element uses only finitely many fixed cocycle values and the induced spaces have no invariants. Conversely, almost invariant unit vectors for $D$ must approach their projections onto the $H$-fixed spaces by the gap on $H$. Those projections vary by $o(1)$ under every representative of $D/H$. Averaging their translates over the cosets gives nonzero $D$-invariants for all large indices.

Now apply the arithmeticity maps in Section~\ref{sec:arithmetic}. A finite-index subgroup of the target is a quotient of a finite-index subgroup of the standard model. This proves Theorem~\ref{thm:fd}. \end{proof}

Two extensions are useful.

\begin{itemize}
\item For any countable central extension $E$ of a group with $(T;\mathrm{FD})$, $E$ has $(T;\mathrm{FD})$ exactly when $E_{\rm ab}$ is finite. For an irreducible $\rho$ of dimension $d\ge2$, conjugation on traceless matrices factors through the quotient and has no invariants. A unit vector $\xi$ gives $P_\xi-I/d$ of Hilbert--Schmidt norm $\sqrt{1-1/d}$ with displacement at most $2\|\rho(g)\xi-\xi\|$. This gives a uniform finite test on these irreducibles. There are only finitely many one-dimensional cases if $E_{\rm ab}$ is finite. A sum of squared displacements makes the bounds pass to direct sums. An infinite discrete abelianization has nonisolated trivial character by compact duality. In particular the assertion applies to irreducible real Lie lattices with infinite center by Margulis IX.6.18(B) on finite abelianization, as used in DGGHL~\cite[\S\,8.3]{DGGHL}.
\item For an arbitrary $S$-arithmetic subgroup $\Gamma$ of a connected absolutely almost simple group of higher $S$-rank, including infinite $S$ and a nonsimply connected group, $(T;\mathrm{FD})$ holds exactly when $\Gamma_{\rm ab}$ is finite. The rational preimage in the simply connected cover is $S$-arithmetic. Indeed the covering extends to a finite morphism of models away from finitely many places, where integrality of the image forces integrality of a rational lift by integral closedness. At the remaining places outside $S$ the preimages of integral compact opens are compact open by properness. Changing finitely many compact opens preserves commensurability. Its image contains the commutator subgroup by the connecting homomorphism into the abelian flat cohomology group $H^1(F,\ker p)$ of the central kernel of the cover $p$. Thus finite abelianization suffices by Theorem~\ref{thm:fd} and finite index. Necessity is as above.
\end{itemize}
\section{The spectral gap conjecture}\label{sec:shalom}

\begin{theorem}[Shalom's conjecture]\label{thm:shalom}
Let $G$ be a semisimple group over finitely many local fields,
with no compact factors and total rank at least two. Let $\Gamma<G$
be a center-free lattice satisfying the individual projection hypothesis
of Section~\ref{sec:conventions}, allowing the plus-group relaxation.
This includes the lattices of \cite[Conjecture 105]{Survey}. A unitary representation of $\Gamma$ with almost invariant unit vectors has an extending part. There is a common gap on $\Gamma$ for all representations without extending part.
\end{theorem}

In the one-factor case the group has property~(T), so the fixed
space supplies the extension. For a product with a property~(T)
factor and dense projection to its complement, the result is already
observed in \cite[p.~36, after Conjecture~105]{Survey}. Almost
invariant vectors in the induction give vectors fixed by this
factor, and \cite[Proposition~5.1]{BBHP} yields an extending part.
The pair argument also works when all factors lack property~(T).
The argument proceeds in three steps. We find blocks on which the required scalar gaps hold. We apply Theorem~\ref{thm:pair} on each fiber over a compact abelian quotient. Finally we separate the characters of that quotient by one further commuting average.

For a connected center-free real Lie product with dense complementary
projections the application is short. Take any two distinct factors
as $A,B$ and the rest as $D$. Both scalar gaps follow from Bader--Gelander--Levit~\cite[Theorem~5.10]{BGL}. Every factor acts mixingly by irreducibility and Howe--Moore. The product criterion applies. The same argument applies with dense complementary projections in products of simply connected simple local groups in characteristic zero by \cite[Theorem 4.14]{BS}.

We give details covering arbitrary local fields, the density convention in Bader--Sauer~\cite[footnote 5]{Survey}, and the possible discrepancy between a group of local points and its subgroup generated by unipotent radicals.

Pass to the image of the ambient group in the product of the groups of adjoint local points. The kernel is central, so the center-free lattice maps isomorphically onto its image. An extension for this image pulls back to the given ambient group. In the algebraic case the central isogeny is proper on local points. Write
\[
L=\prod_{i=1}^k L_i\ \lhd\ G\ \le\ \widehat G=\prod_{i=1}^k \widehat G_i ,
\qquad L_i=\widehat G_i^+,
\]
where $\widehat G_i$ are the adjoint almost simple local groups, separating restrictions of scalars into the corresponding local places. The $L_i$ are the images of the simply connected local groups, normal, noncompact and simple. The quotients $\widehat G_i/L_i$ are compact abelian by local Kneser--Tits and the central isogeny description~\cite[I.1.5 and I.2.3]{Mar}. In particular $G$ is closed and cocompact in $\widehat G$, and $\Gamma$ is a lattice there too.

\subsection{The block reduction}\label{sub:block}

We first extract a simple factor from a nondiscrete projection closure.
The point of finite covolume is that a family of conjugations chosen
separately at each scale still gives uniformly positive mass in one
probability space.

\begin{lemma}[A factor in a projection closure]\label{lem:projection}
Let $D=\prod_{i\in J}\widehat G_i$ be an adjoint subproduct and
$R<D$ a closed subgroup of finite covolume. Suppose
$\overline{p_i(R)}\supset L_i$ for each $i\in J$.
If $R$ is nondiscrete then $L_i\le R$ for at least one $i\in J$.
\end{lemma}

\begin{proof}
Take $r_n\in R\setminus\{1\}$ tending to $1$. Pass to a subsequence
and fix $i$ with $r_{n,i}\ne1$ throughout. Write $k$ for the local
field at $i$. Choose a nontrivial split cocharacter and evaluate it
at a parameter of absolute value greater than one to obtain $a$.
View it also as an element of $D$ supported at $i$. In a faithful
closed matrix realization over $k$ the elements $h$ for which
$\{a^jha^{-j}:j\ge0\}$ is bounded form a proper parabolic subgroup.
Indeed in a weight basis boundedness expresses the vanishing of all
blocks of positive weight difference.

Let $U_i$ be a compact identity neighborhood which is the closure of
its interior. For each fixed $n$ consider
\[
 F_{n,j}(x)=a^j x r_{n,i}x^{-1}a^{-j}-I,\qquad x\in U_i .
\]
The sup norms are unbounded in $j$. Otherwise every $U_i$-conjugate of
$r_{n,i}$ would lie in the parabolic. Since $U_i$ is Zariski dense,
the same would hold for all algebraic conjugates. The normal core of a
proper parabolic in an adjoint almost simple group has trivial group
of $k$-points, contradicting $r_{n,i}\ne1$.

Choose the first $j_n\ge0$ with $\|F_{n,j_n}\|_\infty\ge1$. Since
$\|F_{n,0}\|_\infty\to0$, for large $n$ these norms are bounded above
by the operator norm of conjugation by $a$ on matrices. The functions
belong to a fixed finite-dimensional $k$-space of matrix-valued
functions on $U_i$. Their entries lie in the span of $1$ and the
products $x_{uv}(x^{-1})_{st}$. Closed bounded sets in such a space
are compact over a local field. Pass to a uniform limit of norm at
least one. Continuity and full Haar support on $U_i$ give a fixed
positive-measure subset $E_i$ on which
$\|F_{n,j_n}(x)\|\ge1/2$ for all large $n$. Thus the corresponding
conjugates lie in a single compact set $K_i\subset\widehat G_i$
disjoint from $1$. In taking this compact set one may also bound the
inverse matrices, by the adjugate formula and
$\det(r_{n,i})\to1$.

Write $D'=\prod_{l\ne i,\ l\in J}\widehat G_l$ and fix a compact
identity neighborhood $U'\subset D'$. Choose nested compact identity
neighborhoods $K_n'\subset D'$ decreasing to $\{1\}$. On passing to
a further subsequence, the $D'$-coordinates of $xr_nx^{-1}$ lie in
$K_n'$ for every $x\in U_i\times U'$, by compactness of $U'$.
Let $m$ be invariant probability on $D/R$ and $\nu$ the image there
of normalized Haar measure on this product box. The quotient integral
formula gives $\nu\ll m$. Define
\[
 A_n=\{y\in D/R:\operatorname{Stab}_D(y)\cap(K_i\times K_n')
                                  \ne\varnothing\}.
\]
Each $A_n$ is closed. It is the projection of the closed incidence
relation $gy=y$ with the $g$-variable restricted to a compact set.
For $x\in E_i\times U'$ the point $a^{j_n}xR$ lies in $A_n$, as
witnessed by $a^{j_n}xr_nx^{-1}a^{-j_n}$. Consequently
\[
 \nu(a^{-j_n}A_n)\ge |E_i|/|U_i|=:\delta>0 .
\]
To see the uniform lower bound for $m$, write $h=d\nu/dm$ and choose
$M>0$ with $\int_{\{h>M\}} h\,dm<\delta/2$. Then
$\delta\le M m(a^{-j_n}A_n)+\delta/2=M m(A_n)+\delta/2$.
The events decrease, so $m(\bigcap_n A_n)>0$. For any point in
their intersection the corresponding compact sets of stabilizer
elements are nonempty and nested. Their intersection meets
$K_i\times\{1\}$. Conjugating back proves $R\cap\widehat G_i\ne\{1\}$.

This closed intersection is normalized by $p_i(R)$, hence by $L_i$.
It has a nontrivial commutator with $L_i$ because the latter is
Zariski dense and $\widehat G_i$ is adjoint. The subgroup generated
by these commutators lies in $R\cap L_i$ and is normal in $L_i$.
Simplicity proves the assertion.
\end{proof}

\begin{lemma}[Blocks]\label{lem:block}
Suppose there are at least two coordinates, and the individual
projection hypothesis of Theorem~\ref{thm:shalom} holds. The
coordinates partition into blocks of size at least two. The projection
to each block is a lattice, and every nonempty proper subprojection
of that lattice has closure containing the corresponding plus product.
The product of the projected lattices contains $\Gamma$ with finite
index. In particular if no nonempty proper projection is discrete
there is just one block.
\end{lemma}

\begin{proof}
Choose a minimal nonempty set of coordinates $J$ for which
$\Delta=p_J(\Gamma)$ is discrete. Such a set exists by discreteness
of $\Gamma$, and it contains at least two coordinates by the individual
hypothesis. Put $D=\prod_{i\in J}\widehat G_i$. Pushing invariant
probability to $D/\Delta$ proves that $\Delta$ is a lattice.

Fix a nonempty proper subset $S\subset J$. The closure $R_S$ of
$p_S(\Delta)$ has finite covolume by the same pushforward argument.
It is nondiscrete by minimality. Lemma~\ref{lem:projection} gives
$L_i\le R_S$ for some $i\in S$. The projection of $R_S$ off $i$ is
closed, since after dividing out $L_i$ it projects past the compact
group $\widehat G_i/L_i$. Thus it is exactly $R_{S\setminus\{i\}}$.
Induct on $|S|$. For any two elements of the remaining plus product
take lifts to $R_S$. The $i$-coordinate of their commutator lies in
$L_i$ by abelianness of $\widehat G_i/L_i$. Cancel it inside $R_S$.
Perfectness of the remaining plus factors now gives the full product
$\prod_{i\in S}L_i\le R_S$.

Also $\Delta$ has trivial intersection with every proper coordinate
subproduct. Such an intersection is discrete and normalized by its
corresponding plus product, by the density just proved. Conjugation
therefore gives each element an open centralizer in that product.
Every open subgroup of a plus group is Zariski dense, by pullback
to the simply connected group. The adjoint centralizer is trivial.
This verifies the single-block hypothesis for arithmeticity.

If the complementary product $D'$ is nonempty, let
$\Lambda'=\Gamma\cap D'$. It is a lattice in $D'$. Indeed the map
$(D\times D')/\Gamma\to D/\Delta$ has fiber $D'/\Lambda'$ at the
identity coset. Over a small open set in $D$ projecting injectively
to $D/\Delta$ the quotient integral is the product of Haar measure on
that open set and quotient measure on $D'/\Lambda'$. Finite volume
forces the fiber volume to be finite. The normalizer of $\Lambda'$
in $D'$ is discrete. By Borel density the common centralizer is
trivial in every adjoint coordinate, and finitely many elements
already have trivial common centralizer by Noetherianity. A normalizing
element sufficiently close to $1$ fixes these elements by discreteness.
Hence $p_{J^c}(\Gamma)$ is discrete, and it is a lattice by projection
of invariant probability. The product of the two projected lattices
contains $\Gamma$ with finite index by the covolume formula.
Iterate on the complement. Taking the normal core of $\Gamma$ in
the resulting product and intersecting it with each coordinate
block gives a product of finite-index subgroups contained in $\Gamma$.
\end{proof}

\subsection{The scalar gaps on a block}\label{sub:scalarblocks}

Apply Margulis arithmeticity (IX.1.11 with Remark IX.1.6(i)) to each block. We spell out which consequence is used. The block lattice is commensurable with the image of the standard simply connected arithmetic lattice of Section~\ref{sec:arithmetic}, after dropping compact places. The local maps have central kernel and closed normal cocompact image, matching the noncompact local factors up to permutation. See DGGHL~\cite[Theorem~3.4 and proof of Proposition 3.5]{DGGHL} for the reduction, and Bader--Gelander--Levit~\cite[\S\,5]{BGL} for the characteristic-zero plus-group formulation. Compact places omitted from the target impose only compact conditions. The image in each adjoint factor is exactly $L_i$. The source is perfect, the quotient by $L_i$ abelian, and a nontrivial closed normal subgroup inside $L_i$ is $L_i$. The local maps are open onto their images by the open mapping theorem.

For each block intersect the finite-index subgroup supplied by
Lemma~\ref{lem:block} with the image of its standard lattice.
The result has finite index in both and lies in the plus product of
that block. Their product is contained in $\Gamma_0=\Gamma\cap L$
with finite index in $\Gamma$. In particular $\Gamma_0$ is a lattice
in $L$ and $[\Gamma:\Gamma_0]$ is finite. The quotient of each plus block by its chosen lattice is covered by the corresponding finite cover of the standard quotient. At each single place the mean-zero space there has spectral gap by \eqref{eq:ch5} and Section~\ref{sec:finite}. This step uses only Theorem~\ref{thm:finite} and induction in stages. The gap passes to the block quotient. Howe--Moore gives mixing there because there are no fixed vectors on the mean-zero space.

\subsection{The product of the blocks}\label{sub:sh4}

Partition the factors as $L=A\times B$, putting at least one factor of each block on each side. On $L/\Gamma_0$ the hypotheses of Theorem~\ref{thm:pair} hold. Indeed pull back to the product cover. Its mean-zero part is a finite sum of tensor products of constants and mean-zero spaces with at least one mean-zero entry. Choose a factor of the desired side in the block of that entry. It has gap there and acts trivially on the other blocks. For mixing use a sequence escaping in one factor of that side in \emph{each} block simultaneously, and check elementary tensors. Apply Remark~\ref{rem:tensor} to obtain the tensor gap.

If $G=L$, Theorem~\ref{thm:pair} now gives the conclusion. For one
block in this case we may take any two distinct simple factors as
$A,B$ and leave all other factors unused. For several blocks, both
subproducts in the partition must meet every block in this argument. In general set $C=G/(L\Gamma)$, a compact abelian group since $\Gamma_0$ has finite index. The invariant probability on $X$ disintegrates over Haar probability on $C$. Taking a measurable section $z\mapsto g_z$ in a compact subset of $G$, the fibers are
\[
X_z=L g_z\Gamma/\Gamma\simeq L/(g_z\Gamma_0 g_z^{-1})
\]
with their invariant probabilities. This follows also by integrating the indicated probabilities over $C$ and using uniqueness. A bounded section exists by covering the compact quotient by the image of a relatively compact open set and using measurable selection on its compact closure. Here we take the unused factor $D$ trivial. The groups $A,B$ are normal in $G$. Hence the same pair of gap hypotheses hold on all $X_z$ with \emph{common} gaps. Conjugation transports the tests, and the union of their conjugates by the compact set of representatives lies in a compact set of the corresponding factor. More explicitly, if the displacement of every unit vector on the reference fiber is at least $\epsilon$ somewhere on a compact set $Q$, the same assertion on every fiber holds for the union of these conjugates of $Q$. The averaging argument of Section~\ref{sec:transfer} then gives a strict norm bound independent of the fiber. Apply this separately to the mean-zero and tensor tests. Thus one can use the same two averages with uniform constants $r,t<1$ in \eqref{eq:sh2} on the fibers. We may sandwich each average by Haar probability of any fixed compact subgroup of its factor, since this only decreases the norms in \eqref{eq:sh2}.

\subsection{From conditional to constant inner products}\label{sub:sh5}

On $V=\operatorname{Ind}_\Gamma^G\pi$, use the two commuting averages of \S\ref{sub:sh4} in $A,B$. Define $F$ by the two cuts of \S\ref{sub:sh3}, with common thresholds $c,d$. For every fixed $g\in G$ and $u,v\in F$,
\begin{equation}
x\longmapsto \langle (V(g)u)(x),v(x)\rangle
\quad\text{is constant on almost every } X_z \text{ up to null sets}.
\label{eq:sh8}
\end{equation}

To verify \eqref{eq:sh8}, fix $g$ and disintegrate the restriction
of $V$ to $L$ over $C$. In the coordinates $t\mapsto t g_z\Gamma$
the representation on the fiber $X_z$ is induced to $L$ from
$g_z\Gamma_0g_z^{-1}$ with the transported coefficient representation.
The $A,B$ averages and their spectral projections are decomposable.
Let $E_z$ be the $B$-cut of threshold $c$ on the target fiber, so
$v_z\in E_z$. On the source fiber $X_{g^{-1}z}$ apply the inverse
of the $A$-average $n$ times to $u_{g^{-1}z}$ within the joint cut.
Translate this section by $g$ and denote the result on $X_z$ by $h_n$.
By Lemma~\ref{lem:gram} and fiberwise isometry,
\[
  \|h_n\|_{L^4(X_z)}
       \le C(c,r)^{1/2}d^{-n}\|u_{g^{-1}z}\|_{L^2(X_{g^{-1}z})}.
\]
The $n$th power of the target average for $g\mu_Ag^{-1}$ takes
$h_n$ to $(V(g)u)_z$. This measure is supported on $A$, so preserves
$E_z$. Its mean-zero tensor norm is at most $t$ by conjugation
from the source fiber. Equations \eqref{eq:sh4}--\eqref{eq:sh6} give
\[
 \|T_{(V(g)u)_z}\|_{S_4(E_z,L^2_0(X_z))}
 \le C(c,r)(\sqrt t/d)^n \|u_{g^{-1}z}\|_{L^2(X_{g^{-1}z})}.
\]
We may intersect the conull sets for all integers $n$ with $g,u,v$
fixed. Letting $n$ tend to infinity and evaluating at $v_z$ gives
\eqref{eq:sh8}.

We must still exclude variation of this constant with $z$. The
following commutativity statement permits a third spectral cut for
that purpose.

\begin{lemma}[Radial double cosets]\label{lem:radial}
Let $\widehat D_i$ be adjoint local groups of relative rank one and
$D_i=\widehat D_i^+$. Suppose
\[
 D_+=\prod_i D_i\ \le P_*\le\prod_i\widehat D_i
\]
with $P_*$ closed. In each symmetric space choose a point $o_i$,
and in each Bruhat--Tits tree a vertex $o_i$ of either type.
Let $J_i=\operatorname{Stab}_{D_i}(o_i)$ and $J=\prod_i J_i$.
Then $J$ is compact, and for every unitary representation of $P_*$
the compressions of all group elements to the $J$-fixed space
commute with each other and each other's adjoints.
\end{lemma}

\begin{proof}
Write $d_i$ for Riemannian distance at the archimedean places and
edge distance at the other places. The full adjoint group acts by
isometries. In the archimedean case one can realize its action on
the space of maximal compact subgroups of the identity component.
Its stabilizers in $D_i$ are maximal compact, and the rank-one
Cartan decomposition gives transitivity of $J_i$ on each sphere.

In the non-archimedean case the tree is locally finite, vertex
stabilizers are compact open, and the simply connected group acts
type-preservingly and strongly transitively on the Bruhat--Tits
building. The image of this action is the action of $D_i$.
We recall the rank-one consequence of strong transitivity
\cite[\S4]{Ciob}. For two vertices at the same positive distance
from $o_i$, extend the two segments from $o_i$ to apartments. Mark
the first edge on each segment. Strong transitivity carries one
apartment with marked edge to the other. Since the action preserves
types it fixes the common initial vertex and hence matches the
endpoints. This works for either type of $o_i$, including for
biregular trees. Elements of $\widehat D_i$ outside $D_i$ may
interchange types. Even in that case the relevant sphere is a
single $J_i$-orbit, since its radius determines the type relative
to $o_i$.

For $g\in P_*$ put $\ell_i(g)=d_i(o_i,g_i o_i)$. The data
\[
                \big(gD_+,(\ell_i(g))_i\big)
\]
classify $J$-double cosets. They are constant on each double coset.
Conversely, given $g,h$ with the same data, choose $k_i\in J_i$
sending $h_io_i$ to $g_io_i$. Then $g^{-1}kh$ lies in $D_+$ by the
label equality, and it fixes every $o_i$, so it belongs to $J$.
This argument only classifies data that occur. It requires no
independent choice of the labels at different places.

Let $m_J$ be Haar probability. The probability on the double coset
of $g$ is $\beta_g=m_J*\delta_g*m_J$. Under $\beta_g*\beta_h$ the
label is $ghD_+$, and the joint lengths have the law of
\[
             \big(d_i(g_i^{-1}o_i,k_i h_i o_i)\big)_i,
                \qquad k\sim m_J .
\]
Applying a further independent Haar rotation $u\in J$ to both
points replaces them by $u_i g_i^{-1}o_i$ and $u_i k_i h_i o_i$.
Since $u,uk$ are independent with Haar law, these are independent
uniform points on the two spheres of radii $\ell_i(g),\ell_i(h)$,
independently over $i$. Thus the joint law is symmetric in $g,h$.
The labels commute because $P_*/D_+$ is a subgroup of the product
of the compact abelian quotients $\widehat D_i/D_i$.

Finally the label and length map on $J\backslash P_*/J$ is a
continuous injection between standard Borel spaces, hence has a
Borel inverse on its image. A bi-$J$-invariant measure is determined
by its law on double cosets, as one sees by averaging a continuous
compactly supported test on the left and right by $J$.
It follows that $\beta_g*\beta_h=\beta_h*\beta_g$.
In a representation, integrating $\beta_g$ compresses the operator
of $g$ by the $J$-fixed projection on both sides. The adjoint comes
from $g^{-1}$, proving the lemma.
\end{proof}

\paragraph{Applying the lemma.}
If there are no rank-one factors, $G$ has property~(T). Otherwise
let $N$ be the kernel of the projection to all rank-one adjoint
coordinates. It contains the product of all higher-rank $L_i$ as a
normal cocompact subgroup and therefore has property~(T). The image
$P_*$ contains the product of the rank-one plus groups and is closed,
since its image modulo that product is the continuous image of
$G/L$, which is compact. The map $G/N\to P_*$ is a topological
isomorphism by the open mapping theorem.

Take $J$ as in Lemma~\ref{lem:radial}, lifted inside $L$ with identity
in the higher-rank coordinates. Make the choices of the averages in
\S\ref{sub:sh4} with Haar sandwiches by $J\cap A$ and $J\cap B$.
The space $\mathcal V^N$ is $G$-invariant by normality. On it the
representation factors through $P_*$. Put
$\mathcal D=(\mathcal V^N)^J$ and let $P_{\mathcal D}$ be the
orthogonal projection. All operators
$P_{\mathcal D}V(g)|_{\mathcal D}$ lie in a common abelian von
Neumann algebra, by the lemma. This includes the compressions of
averages by finite complex measures, by weak integration. Moreover
$P,Q$ reduce $\mathcal D$. Each average has the relevant Haar
projection on both sides and commutes with the Haar projection
from the other subproduct. This is why the original two spectral
cuts on $\mathcal V$ restrict to spectral cuts of commuting
operators on $\mathcal D$.

Choose a symmetric compactly supported probability $\eta$ on $G$ projecting to Haar on $C$, by symmetrizing a bounded lift, and sandwich it by Haar measure of $J$. On $\mathcal D$ impose in addition the cut $[9/10,1]$ for $V(\eta)$, writing $F_*$ for its intersection with $F\cap\mathcal D$. If $\pi$ has almost invariant vectors then $F_*\ne0$. Indeed $V$ has almost invariant vectors by induction. Their distances to $\mathcal V^N$ tend to zero by property (T) of $N$, and averaging over $J$ likewise changes them by $o(1)$. In more detail, for an almost invariant unit sequence $\xi_n$,
the vectors $w_n=P_{\mathcal D}\xi_n$ satisfy $\|w_n-\xi_n\|\to0$
and are still almost invariant. For a self-adjoint contraction $R$
with threshold $a<1$, the squared distance to its upper spectral
subspace is at most
$\langle(1-R)w_n,w_n\rangle/(1-a)$. For each of the three averages
on $\mathcal D$ this goes to zero. Since their projections commute,
the squared distance to the intersection is bounded by the sum
of the three squared distances.

For a nontrivial character $\chi$ of $C$ let $M_\chi$ be multiplication by its pullback to $X$. We claim
\begin{equation}
\langle V(g)u,M_\chi v\rangle_{\mathcal V}=0\qquad(u,v\in F_*,\ g\in G).
\label{eq:sh9}
\end{equation}
If $\chi$ is nontrivial on $N$, this follows by $N$-invariance of $V(g)u$ and $v$. Otherwise $M_\chi$ preserves $\mathcal D$, and on that space
\[
V(\eta) M_\chi=M_\chi V(\bar\chi\eta).
\]
The self-adjoint twisted average is again in the commuting algebra since $\chi$ is trivial on $J$. Write $D_+$ for the full $[9/10,1]$ space of $V(\eta)$ in $\mathcal D$. For $v\in D_+$,
\[
\|V(\bar\chi\eta)v\|
=\left\|\int\overline{\chi(g)}(V(g)v-v)\,d\eta(g)\right\|
\le\sqrt{2/10}\,\|v\| .
\]
Commutation makes $D_+$ invariant under $V(\bar\chi\eta)$. The displayed intertwining makes $M_\chi D_+$ invariant under the self-adjoint $V(\eta)$. Thus $M_\chi D_+$ reduces $V(\eta)$ with norm at most $\sqrt{2/10}$ and is orthogonal to $D_+$. The compression of $V(g)$ to $\mathcal D$ preserves $D_+$, proving \eqref{eq:sh9}.

For fixed $g,u,v$, the fiber integral of the inner product in
\eqref{eq:sh8} belongs to $L^1(C)$ by Cauchy--Schwarz. Equation
\eqref{eq:sh9} gives its vanishing Fourier coefficients for every
nontrivial character. By \eqref{eq:sh8} and Fourier uniqueness in $L^1(C)$, the pointwise inner product in \eqref{eq:sh8} is constant on $X$ for $u,v\in F_*$. Translating both arguments gives \eqref{eq:sh7} on the closed $G$-span of $F_*$. Evaluation as in \S\ref{sub:sh3} gives the extension to the original $G$. This proves the existence assertion.

The gap is uniform over all representations with no extending part. Otherwise take a direct sum witnessing failure of uniformity. Fix the measures, the section and the thresholds independently of the summands. The common spectral cuts defining $F$ (or $F_*$) commute with this sum and are zero jointly on each summand, whereas almost invariance gives a nonzero joint cut.

This completes the proof of Theorem~\ref{thm:shalom}.\unskip\nobreak\hfill\hbox{$\square$}\par
\section{A single factor can fail}\label{sec:sharp}

There is an important difference between requiring a gap on every pair and requiring one on each factor. In the examples below almost invariance on a factor is visible on an open subset of an infinite cover. This also accounts for the role of a non-Archimedean place.

\begin{theorem}[Failure of strong spectral gap]\label{thm:sharp}
There exist a center-free lattice $\Gamma$ with both projections dense in a product $G=A\times B$ of total rank two and an infinite transitive $\Gamma$-set $\Gamma/H$ for which

\begin{itemize}
\item $\pi=\ell^2(\Gamma/H)$ is irreducible and has no nonzero subrepresentation extending to $G$,
\item $\operatorname{Ind}_\Gamma^G\pi=L^2(G/H)$ has almost invariant unit vectors for $A$, but no $A$-fixed vector,
\item its restriction to $B$ is a multiple of the regular representation.
\end{itemize}
\end{theorem}

We give a nonuniform example in $\mathrm{SL}_2(\mathbb R)\times\mathrm{SL}_2(\mathbb Q_5)$ and a cocompact one in $\mathrm{SL}_2(\mathbb Q_{13})\times\mathrm{SL}_2(\mathbb Q_5)$. This disproves Bader--Sauer~\cite[Conjecture 106]{Survey}, including for irreducible coefficients. Both projections of the lattice are dense. Nonamenability of $B$ gives a gap on the whole product, in agreement with Theorem~\ref{thm:shalom}. The construction uses a compact open subgroup of $B$. We leave open the case of real Lie groups with dense complementary projections.

\begin{remark}[Two real blocks]\label{rem:realblocks}
For the full induced space, individual density alone gives a simpler
obstruction over $\R$. Take cocompact lattices
$\Gamma_i<G^{(i)}=\mathrm{PSL}_2(\R)^2$ with dense projections and set
$\Gamma=\Gamma_1\times\Gamma_2$, $G=G^{(1)}\times G^{(2)}$.
Take a nontrivial irreducible unitary representation $\rho$ of a
finite quotient of $\Gamma_1$, which exists by residual finiteness
of finitely generated linear groups. Then $\rho\boxtimes 1$ is
irreducible with no extending part, since every finite-dimensional
unitary representation of $G$ is trivial. Yet
\[
 \Ind_\Gamma^G(\rho\boxtimes 1)
   \simeq (\Ind_{\Gamma_1}^{G^{(1)}}\rho)
             \boxtimes L^2(G^{(2)}/\Gamma_2).
\]
Constants in the second factor give a nonzero $G^{(2)}$-fixed space.
In Theorem~\ref{thm:sharp} the obstruction persists on the orthogonal
complement of the fixed vectors.
\end{remark}

\subsection{The compact open subgroup}\label{sub:ex1}

Let $A$ be noncompact with the Howe--Moore property, $K<B$ compact open and $\Gamma<A\times B$ a lattice with dense projection to $B$. Put $\Lambda=\Gamma\cap(A\times K)$, and assume projection identifies $\Lambda$ with a lattice in $A$. Write $\lambda=(\lambda_A,\lambda_B)$ for elements of $\Lambda$.

\textbf{Criterion.} Let $H<\Lambda$ be infinite and of infinite index in $\Lambda$. If the transitive action of $\Lambda$ on $\Lambda/H$ has almost invariant unit vectors in $\ell^2(\Lambda/H)$, then $\pi=\ell^2(\Gamma/H)$ has no extending part and $L^2(G/H)|_A$ has almost invariant unit vectors. The other spectral assertions of Theorem~\ref{thm:sharp} hold as well.

\textbf{No extending part.} If there were one, let $P$ be its orthogonal projection and $U$ its $G$-action. The vector $v=P\delta_H$ is nonzero by cyclicity, and $H$ fixes $v$. Take distinct $h_n\in H$ with $h_{n,B}$ converging in $K$. Their $A$-coordinates escape. Then
\[
U(h_{n,A})v=U(h_{n,B})^{-1}v
\]
converges in norm. By Howe--Moore~\cite{Ciob}, the component perpendicular to the $A$-fixed space tends weakly to zero and has constant norm. Thus $v$ is $A$-fixed. Its $\Lambda$-orbit is relatively compact since it lies in $U(K)v$. Yet for distinct $\lambda_nH$ in $\Lambda/H$ the vectors $P\delta_{\lambda_nH}$ tend weakly to zero and have constant nonzero norm. This is a contradiction.

\textbf{Almost invariance.} The open piece $(A\times K)/H$ of $G/H$ is $A$-invariant. On it the functions independent of the $K$ variable give a copy of $L^2(A/H_A)$, with $H_A$ the projection of $H$. Indeed use a fundamental domain for $H_A$ in $A$ times $K$ with Haar mass one on $K$. Induction in stages identifies the copy with
\[
\operatorname{Ind}_{\Lambda_A}^A\ell^2(\Lambda/H).
\]
The given almost invariant vectors induce almost invariant constant fields since $\Lambda_A$ has finite covolume. See \S\ref{sub:sh3}. An $A$-fixed vector on $G/H$ would give an extending part of $\pi$ through $B$ by BBHP~\cite[Proposition 5.1]{BBHP}. Finally, using a fundamental domain for $H_A$ times all of $B$ shows that $B$ acts by a multiple of its regular representation. $\square$

For the spectral counterexample alone one can take $H$ to be the kernel of an epimorphism $\Lambda\to\mathbb Z$ with infinite kernel. We arrange irreducibility next.

\subsection{An irreducible permutation representation}\label{sub:ex2}

Suppose $\Lambda$ is free of finite rank at least two. We construct its action on $\mathbb Z^2$ so that the first coordinate records a homomorphism $\phi$ and the stabilizer of the origin has just one finite orbit. Define
\[
X(i,j)=(i+1,j),\qquad R(i,j)=(i,\tau_{p(i)}j),
\qquad p(i)=\begin{cases}i&i\le 0,\\i-1&i>0,\end{cases}
\]
where $\tau_k$ interchanges $k$ and $k+1$ and fixes all the other integers. Send two free generators $x,y$ to $X,XR$ respectively and all remaining generators to the identity. Write $\phi:\Lambda\to\mathbb Z$ for the translation of the first coordinate. Thus $\phi(x)=\phi(y)=1$. Let $H$ be the stabilizer of $(0,0)$.

For every $i$ the image of $\ker\phi$ on the fiber over $i$ is the full finitary symmetric group. Indeed a word of translation zero is a product of translates of $R$ by powers of $X$, and the restrictions of $X^{-k} R X^k$ run through all adjacent transpositions. This proves transitivity on $\mathbb Z^2$ after adjoining $X$. In particular $H\subset\ker\phi$, and every element of $\ker\phi$ has a positive power in $H$ by its finitary action on the fiber over zero. The subgroup $H$ is infinite, for example it contains the nontrivial word $(x^{-1}y)^2$ of infinite order in the free group.

On the fiber over zero, $H$ acts transitively on the complement of the origin. Let $N$ be the kernel of the action of $\ker\phi$ on this fiber. On each other fiber $i$, the image of $N$ is normal in the finitary symmetric group and is nontrivial. Indeed $R X^{-1}R X$ has a lift in $N$ and restricts to $\tau_{p(i)}\tau_{p(i+1)}$, which is nontrivial exactly when $i\ne0$. Every nontrivial normal subgroup of a doubly transitive permutation group is transitive, since its orbit equivalence relation is invariant. Thus $N\subset H$ is transitive on each of those fibers. It follows that the only finite $H$-orbit on $\Lambda/H$ is the singleton $H$.

Finally the normalized indicators of $[-n,n]^2\cap\mathbb Z^2$ are almost invariant. The shift changes the box by two columns, and $R$ changes at most two points per column. Hence the symmetric differences for $x$ and $y$ have size $O(n)$, while the box has size $(2n+1)^2$.

The subgroup $\Lambda$ is commensurated by $\Gamma$ since $K$ is compact open. For $g\in\Gamma$ put $\Lambda_g=\Lambda\cap g\Lambda g^{-1}$ and $\phi^g(u)=\phi(g^{-1}ug)$ on $\Lambda_g$. It suffices to check that
\begin{equation}
\phi^g\ \text{and}\ \phi|_{\Lambda_g}\ \text{are not proportional for every }g\notin\Lambda .
\label{eq:ex1}
\end{equation}
Indeed if $HgH/H$ were finite, $H\cap gHg^{-1}$ would have finite index in $H$. Every $u\in\Lambda_g\cap\ker\phi$ would have a positive power in $H\cap gHg^{-1}$, hence $\phi^g(u)=0$. Both maps on $\Lambda_g$ have nonzero cyclic image, forcing proportionality. Under \eqref{eq:ex1} every finite $H$-orbit in $\Gamma/H$ therefore lies in $\Lambda/H$. Thus $\ell^2(\Gamma/H)^H=\mathbb C\delta_H$. Every operator commuting with $\Gamma$ acts by a scalar on this cyclic vector, proving irreducibility.

\subsection{An explicit mixed example}\label{sub:ex3}

Let $A=\mathrm{SL}_2(\mathbb R)$, $B=\mathrm{SL}_2(\mathbb Q_5)$, $K=\mathrm{SL}_2(\mathbb Z_5)$ and
\[
\Gamma=\left\{g\in\mathrm{SL}_2(\mathbb Z[1/5]):
g\equiv\begin{pmatrix}1&2a\\2b&1\end{pmatrix}\pmod4,\quad a,b\in\mathbb Z\right\}.
\]
This is a subgroup, since cross terms disappear modulo four. It has dense projections because it contains the upper and lower elementary matrices with entries in $2\mathbb Z[1/5]$, dense in each field. Its center is trivial since $-I$ is excluded. The diagonal embedding is discrete by discreteness of $\mathbb Z[1/5]$ in the product. The subgroup $\Lambda$ consists precisely of the integral matrices satisfying the same congruences. It has finite index in $\mathrm{SL}_2(\mathbb Z)$, so $\Gamma$ is a lattice by $G=(A\times K)\Gamma$ and the fundamental domain construction in \S\ref{sub:ex1}.

In fact $\Lambda$ is free on
\[
x=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
y=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\]
For generation use even row additions on the primitive first column $(a,c)^t$ with $a$ odd and $c$ even. Subtracting a nearest even multiple of the smaller entry from the larger strictly reduces the maximum absolute value, since equality of the new absolute values is excluded by parity. At $c=0$ the diagonal must be $1,1$ by the congruence. Freeness follows by ping-pong on the lines $|u|>|v|$ and $|u|<|v|$ in the real projective line. Every nonzero power of $x$ sends the second region into the first, and $y$ does the reverse.

Let $d_n=\operatorname{diag}(5^n,5^{-n})\in\Gamma$. The Cartan decomposition of $B$ and density of $\Lambda$ in $K$ give
\[
\Gamma=\bigsqcup_{n\ge0}\Lambda d_n\Lambda .
\]
Indeed $K/(K\cap d_n Kd_n^{-1})$ is finite and each coset meets $\Lambda$, which matches the left translate of $d_nK$. For \eqref{eq:ex1} it suffices to take $g=d_n$ with $n>0$, since $\phi$ is invariant under conjugation by $\Lambda$. Put $m=5^{2n}$. On $x^m,y\in\Lambda_{d_n}$ the two maps have values
\[
(\phi(x^m),\phi(y))=(m,1),\qquad
(\phi^{d_n}(x^m),\phi^{d_n}(y))=(1,m).
\]
The determinant is $m^2-1\ne0$. Sections~\ref{sub:ex1} and~\ref{sub:ex2} prove all assertions. $\square$

\subsection{Uniform lattices in two trees}\label{sub:ex4}

Let $A=\mathrm{SL}_2(\mathbb Q_q)$, $B=\mathrm{SL}_2(\mathbb Q_p)$ for primes $p,q$, and $K=\mathrm{SL}_2(\mathbb Z_p)$. Take \emph{any} torsion-free cocompact lattice $\Gamma<A\times B$ with dense projections. Then $\Lambda$ projects injectively to a discrete cocompact subgroup of $A$ by compactness of $K$ and $G=(A\times K)\Gamma$. In the Bruhat--Tits tree $T$ of $A$ it acts freely, without inversions, and with finite quotient. Thus $\Lambda$ is free of rank at least two by the valency $q+1$. We verify \eqref{eq:ex1} for every nonzero $\phi:\Lambda\to\mathbb Z$.

Represent $\phi$ by a harmonic real $1$-cochain $\omega$ on $\Lambda\backslash T$. In detail, an antisymmetric edge function representing its periods exists by taking a spanning tree. Subtract its orthogonal projection onto gradients. The result has sum zero over outgoing edges at every vertex and is unique with these periods, since zero periods imply a gradient. Lift it to $T$ and retain the notation $\omega$. It is bounded, nonzero and $\Lambda$-invariant. If \eqref{eq:ex1} fails, on the common finite cover $\Lambda_g\backslash T$ the two harmonic cochains $\omega$ and $g_A\omega$ have proportional periods and hence are proportional. Here $(g_A\omega)(e)=\omega(g_A^{-1}e)$.

Now $\langle\Lambda,g\rangle$ is dense in $B$ under projection. Its closure contains $K$ and a point outside $K$. By Cartan decomposition it therefore contains some $\operatorname{diag}(p^n,p^{-n})$, $n>0$. Conjugating the integral upper and lower unipotents by its powers gives both full root groups. Since $\Gamma/\Lambda$ identifies with $B/K$, density implies $\langle\Lambda,g\rangle=\Gamma$. Hence the line of $\omega$ is invariant under the dense image of $\Gamma$ in $A$. Every multiplier is $\pm1$ by the supremum norm. The line remains invariant under $A$ by pointwise convergence on edges. Its character is trivial since $A$ is generated by two additive root groups, each divisible by two. But the vertex stabilizers are transitive on outgoing edges, so an invariant harmonic cochain vanishes. This proves \eqref{eq:ex1}.

For existence take the norm-one group of the Hamilton quaternion algebra over $\mathbb Q$. It is anisotropic over $\mathbb Q$ by the positive definite norm, compact at infinity, and split at $5,13$ since $-1$ is a square there. The construction of Section~\ref{sec:arithmetic} for these two finite places and infinity gives a cocompact lattice with dense projections by the arithmetic compactness criterion and strong approximation. See DGGHL~\cite[\S\,3]{DGGHL}. Take a torsion-free subgroup of finite index by Selberg's lemma. The projections stay dense since the local groups have no proper closed finite-index subgroups, by divisibility of the root groups. This lattice is center-free. Sections~\ref{sub:ex1} and~\ref{sub:ex2} apply in either order. $\square$

The same lattice thus has two irreducible examples with opposite exceptional factors. Their direct sum has no extending part and its induction lacks a gap on \emph{both} factors. Indeed a projection onto an extending part would have to kill both distinguished basis vectors by \S\ref{sub:ex1}, and these generate the sum.

\textbf{Sharpness at the ideal level.} For the irreducible example of Theorem~\ref{thm:sharp}, label the exceptional factor $i$. For every choice satisfying \eqref{eq:ce1} the representation is nonzero on $I_i$. It cannot annihilate $\ker\iota\cap I_i$, since then its nondegenerate representation of $I_i$ would descend to $J_i$ by \eqref{eq:ce7}, giving an extension. Thus the kernel on a single ideal really can be nonzero. The two-tree lattice gives nonzero kernels on both individual ideals, with zero product between those kernels.
\clearpage
\part{Traces, coverings and cohomology}
\section{Character rigidity}\label{sec:characters}

A trace on a discrete group is a conjugation-invariant normalized positive definite function. Its GNS algebra is finite, and extremality is equivalent to factoriality. Recall the definition of charfiniteness from \cite[Definition 1.2]{BBHP}. One asks that every nonempty compact convex conjugation-invariant set of normalized positive definite functions contain a trace, and that every extreme trace be supported on the amenable radical or generate an amenable algebra. In addition the radical must be finite, there must be finitely many irreducible unitary representations in each finite dimension, and amenable extreme traces must be finite-dimensional. Here amenability of a trace in the last condition means that the tensor product of its GNS representation with its conjugate has almost invariant vectors.

\begin{theorem}[Character rigidity]\label{thm:char}
Let $G$ be a finite product of groups of local points of connected semisimple algebraic groups over local fields of arbitrary characteristic, without compact factors. Suppose the sum of the local ranks is at least two. Let $\Gamma<G$ be a lattice consisting of one arithmetic block in the sense of Section~\ref{sec:conventions}. Then $\Gamma$ is charfinite. Its extreme normalized traces are precisely

\begin{itemize}
\item the normalized traces of irreducible finite-dimensional unitary representations,
\item the extensions by zero of unitary characters of $Z(\Gamma)$.
\end{itemize}

Every normalized trace is a unique countable convex combination of these. In particular, for a center-free lattice the only infinite-dimensional finite factor representation, up to trace-preserving isomorphism of the generated algebras matching the group unitaries, is the regular one.
\end{theorem}

\begin{theorem}[Arithmetic groups]\label{thm:arithchar}
The conclusions of Theorem~\ref{thm:char} hold for $S$-arithmetic subgroups of a connected absolutely almost simple group over a global field, with sum of local ranks at least two over $S$ (including the archimedean places). Here $S$ can be infinite if the algebraic group is simply connected.
\end{theorem}

In the real case this addresses Houdayer's Problem~4.2 in \cite{Houdayer}. Theorems~1.2 and~1.3 of Dogon, Glasner, Gorfine, Hanany and Levit (DGGHL)~\cite{DGGHL} cover the property (T) factor case and nonuniform lattices in characteristic different from two. We use the charmenability results of Bader, Boutonnet, Houdayer and Peterson (BBHP)~\cite{BBHP} and Bader, Boutonnet and Houdayer (BBH)~\cite{BBH}. The key point here is to exclude a generating homomorphism into an amenable $\mathrm{II}_1$ factor also for cocompact lattices with only rank-one factors.

In the real Lie group setting, Bader and Sauer
\cite[pp.~38--39, after Theorem~113]{Survey} derive charfiniteness
from the spectral gap conjecture using the rigid extensions of
Bader, Sauer and Shalom. We obtain a tracial gap directly from the
pair projections. On the standard product, the scalar gaps and mixing give the hypotheses of Section~\ref{sec:central}. Every continuous normalized trace on the product is trivial by \cite[Proposition 2.2]{BBHP} on each factor and density of the finite-support product. Thus \eqref{eq:ce9} gives a tracial gap. For a generating homomorphism into an amenable $\mathrm{II}_1$ factor, the left representation tensored with its conjugate is tracial and has almost invariant vectors but no fixed vector, as verified below. This proves the required exclusion.

We give a second argument which only needs a gap on one side. It explains the use of return moments even when a dimension-free bound on the operator norms of the almost invariant vectors is unavailable.

\subsection{A one-sided exclusion criterion}\label{sub:ch1}

Let $A,B$ be second countable unimodular locally compact groups, $\Lambda<A\times B$ a lattice with dense projection to $B$, and $X=(A\times B)/\Lambda$ with its invariant probability. Assume

\begin{enumerate}
\item $A$ has the Howe--Moore property and a sequence $a_j$ such that $a_j^{-1}ba_j\to\infty$ for Haar-almost every $b\in A$.
\item Every continuous normalized trace on $B$ is trivial.
\item The Koopman representation of $B$ on $L^2_0(X)$ has spectral gap.
\end{enumerate}

\begin{proposition}\label{prop:trace}
No homomorphism of $\Lambda$ into the unitary group of an amenable $\mathrm{II}_1$ factor generates that factor as a von Neumann algebra.
\end{proposition}

We use the lazy averages of Section~\ref{sec:transfer}.

\subsubsection{Almost invariance with a tracial lower bound}\label{sub:ch1.1}

Suppose $\pi(\Lambda)''=M$ is such a factor, with normalized trace $\tau$. Write
\[
N=M\ \bar\otimes\ \overline M,\quad \sigma=\tau\otimes\bar\tau,\quad
\mathcal H=L^2(N,\sigma),\quad U_\lambda=\pi(\lambda)\otimes\overline{\pi(\lambda)}
\]
with $N$ acting on the left. Then
\[
\psi(\lambda)=\sigma(U_\lambda)=|\tau(\pi(\lambda))|^2.
\]
There are unit vectors $\xi_n\in N\subset\mathcal H$ such that for every $\lambda$
\begin{equation}
\langle U_\lambda\xi_n,\xi_n\rangle\ \ge\ \psi(\lambda),
\qquad \langle U_\lambda\xi_n,\xi_n\rangle\longrightarrow 1 .
\label{eq:ch1}
\end{equation}
The coefficients are real. The lower bound holds for every $U_\alpha\xi_n$ as well, by conjugation invariance of $\psi$.

Indeed $M$ is separably generated, so by Connes' injective factor theorem~\cite{Connes} it is hyperfinite. Choose increasing full matrix subfactors $M_n$ with $L^2$-dense union. At stage $n$ of size $d$, with matrix units $e_{ij}$, take
\[
\xi_n=\sum_{i,j}e_{ij}\otimes\overline{e_{ij}} .
\]
The summands are orthogonal of norm $1/d$. For $u=\pi(\lambda)$,
\[
\langle U_\lambda\xi_n,\xi_n\rangle
=\sum_{i,j,l,m}|\tau(e_{lm}^*u e_{ij})|^2
=d\sum_{i,l}|\tau(e_{il}u)|^2
=\|E_{M_n}u\|_2^2 .
\]
Here the trace kills terms with $j\ne m$. The expectation preserves the scalar projection and converges in $L^2$ to the identity, giving \eqref{eq:ch1}.

There are no $U$-invariants. Such a vector would be a Hilbert--Schmidt operator on $L^2(M)$ commuting with $\pi$. A nonzero one gives a finite-dimensional invariant subspace by taking a positive eigenvalue of its modulus. Compression would give a nonzero normal finite-dimensional representation of $M$.

\subsubsection{Making the vector mean small}\label{sub:ch1.2}

Choose a measurable section $s:X\to A\times B$ with fundamental domain $\Omega=s(X)$ of Haar measure one. Write $V=\operatorname{Ind}_\Lambda^{A\times B} U$ in this trivialization on $L^2(X;\mathcal H)$, and $K$ for ordinary translation on the same space. Thus
\[
c(g,x)=s(x)^{-1}g s(g^{-1}x)\in\Lambda,\qquad
(V(g)f)(x)=U_{c(g,x)} f(g^{-1}x),\qquad
(K(g)f)(x)=f(g^{-1}x).
\]
Let $J:\mathcal H\to L^2(X;\mathcal H)$ embed constant fields. Its adjoint takes the mean.

There are no $A$-fixed vectors of $V$. By BBHP~\cite[Proposition 5.1]{BBHP}, their existence would give a nonzero reducing subspace of $U$ on which $U$ extends continuously through the projection to $B$. The compressed algebra is a normal image of $U(\Lambda)''\subset N$, hence finite with a faithful normal tracial state. It contains the extension by strong closedness and density. Composing with the trace and using hypothesis 2 forces all extended unitaries to be the identity, contrary to \S\ref{sub:ch1.1}.

For each fixed $f$ we have
\begin{equation}
\|J^*V(a_j)f\|\longrightarrow0 .
\label{eq:ch2}
\end{equation}
To see this, let $k$ be a compactly supported probability density on $A$. The squared norm of $V(k)V(a_j)f$ integrates matrix coefficients of $a_j^{-1}d^{-1}b a_j$ against $k(b)k(d)$. By hypothesis 1 and Howe--Moore it tends to zero. Also
\[
\|(V(b)-1)J\|^2\le 4\,|\Omega\setminus b\Omega|\longrightarrow0\qquad(b\to e),
\]
since $c(b,x)=e$ when $s(x)\in\Omega\cap b\Omega$. Thus $\|J^*V(k)-J^*\|$ can be made arbitrarily small by shrinking the support of $k$. This proves \eqref{eq:ch2}, including for an unbounded fundamental domain.

Put $f_n=J\xi_n$. By \eqref{eq:ch1} and dominated convergence $V(g)f_n-f_n\to0$ for every fixed $g$. Using \eqref{eq:ch2} choose $j(n)$ with
\[
u_n=V(a_{j(n)})f_n,\qquad \|J^*u_n\|\le 1/n .
\]
The fields $u_n$ take values in $U(\Lambda)\xi_n$ and remain almost invariant for each $g\in B$, since $A$ and $B$ commute. This use of long translations is inspired by Machado--Yifrach, \S\,2~\cite{MY}.

\subsubsection{Comparing all moments}\label{sub:ch1.3}

Choose a lazy full-support average $\mu$ on $B$ as in Section~\ref{sec:transfer}. Write $T=V(\mu)$, $P=K(\mu)$ and let $r<1$ be the scalar norm on $L^2_0(X)$, also a bound on the vector-valued mean-zero space. For each fixed $g\in B$,
\[
K(g)u_n(x)=U_{c(g,x)}^* u_n(x)+o_{L^2}(1).
\]
Apply \eqref{eq:ch1} on the full orbit, then integrate over $x$. With $\mathbf 1=1_N\in\mathcal H$ this yields
\[
\liminf_n\operatorname{Re}\langle K(g)u_n,u_n\rangle
\ \ge\ \int_X\psi(c(g,x))\,dx
=\langle V(g)J\mathbf 1,J\mathbf 1\rangle .
\]
Integrate against $\mu^{*m}$ for \emph{each fixed} $m\ge1$. Fatou's lemma for bounded functions gives
\begin{equation}
0\le \langle T^m J\mathbf 1,J\mathbf 1\rangle
\le\liminf_n\langle P^m u_n,u_n\rangle
\le r^m ,
\label{eq:ch3}
\end{equation}
since the constant part has norm at most $1/n$.

For $z\in N$ right multiplication by $z$ on the fibers commutes with $T$ and has norm at most $\|z\|_\infty$. Hence for $\|z\|_2=1$, Jensen's inequality and \eqref{eq:ch3} give
\begin{equation}
\langle T Jz,Jz\rangle^m
\le \|T^{m/2}Jz\|^2
\le \|z\|_\infty^2\,r^m .
\label{eq:ch4}
\end{equation}
Take $m$-th roots and let $m\to\infty$ with $z$ fixed. We get $\langle TJz,Jz\rangle\le r$ for every such $z$. Now set $z=\xi_l$ and let $l\to\infty$. Almost invariance and dominated convergence give limit one. This contradiction proves the proposition. $\square$

The order of limits in \eqref{eq:ch3}--\eqref{eq:ch4} allows any decay rate $r<1$ and any growth of $\|\xi_l\|_\infty$. It also removes any requirement on which individual lattice elements have nonzero trace.

\subsection{Application to the standard lattice}\label{sub:apply}

We return to the notation of Section~\ref{sec:arithmetic}.

If $I$ is a singleton, its factor has rank at least two. The lattice is charfinite by Bader--Boutonnet--Houdayer (BBH)~\cite[Theorem~A]{BBH}. Otherwise fix distinct $w,v\in I$, and take
\[
A=G_w,\qquad B=\prod_{u\in I\setminus\{w\}}'G_u .
\]
Strong approximation away from $w$ gives dense projection of $\Lambda$ to $B$ by imposing membership in $C$ at the same time. On $A$ take $a_j$ along a nontrivial split cocharacter with parameter of absolute value tending to infinity. In a faithful weight basis, boundedness of $a_j^{-1} b a_j$ along any subsequence forces the positive-growth blocks of $b$ to vanish. This cuts out a proper parabolic, a Haar null set. The Howe--Moore property holds as in \S\ref{sub:ch2}. Each factor of $B$ has only the trivial continuous normalized trace by BBHP~\cite[Proposition 2.2]{BBHP}. A trace trivial on each factor is trivial on the dense finite-support product by its GNS representation, hence on $B$. Finally, \eqref{eq:ch7} identifies $L^2_0(L/\Lambda)$ with the $C$-fixed subspace of $L^2_0(Y)$, so \eqref{eq:ch5} at $v$ gives hypothesis 3 of \S\ref{sub:ch1}.

In the product case, by BBHP~\cite[Theorem~A]{BBHP}, $\Lambda$ is charmenable. Its amenable radical is its finite center. Indeed strong approximation gives dense projection to $G_w$ by omitting $v$. The closure of the projected radical is amenable and normal, hence central by simplicity modulo the center. Centrality at $w$ implies centrality on rational points.

An extreme trace generates a finite factor since a nontrivial central projection would split it. Charmenability gives an amenable factor whenever the trace is nonzero off the center. Proposition~\ref{prop:trace} forces this factor to be a matrix algebra, so the trace comes from an irreducible finite-dimensional representation. In an extreme trace central elements act by scalars, so a centrally supported one is a central character extended by zero. Its GNS representation embeds in the regular representation by the corresponding central Fourier projection. It is nonamenable in Bekka's sense since the regular representation of a nonamenable group is nonamenable. Together with BBHP~\cite[Proposition 7.1]{BBHP} this proves charfiniteness.

Every noncentral element has infinite conjugacy class, since a finite-index subgroup is Zariski dense and has centralizer equal to the center. For $\omega\in\widehat{Z(\Lambda)}$ the extension by zero is a trace, realized on the central $\omega$-summand of the regular representation. This summand is a factor since every central $L^2$ Fourier series is constant on conjugacy classes, hence supported on the center. This proves the list of extreme traces. Finiteness in each dimension makes the list countable, and the trace simplex gives the asserted unique decomposition.

\subsection{Passing to the given group}\label{sub:ch4}

Here are details of the transfer, including the fixed-point condition in charmenability. They keep \eqref{eq:ch5} confined to the standard arithmetic model. Compare Dogon--Glasner--Gorfine--Hanany--Levit (DGGHL), \S\,4~\cite{DGGHL}.

Call a trace weakly mixing if its GNS representation has no nonzero finite-dimensional subrepresentation. For groups with countably many finite-dimensional irreducibles the dichotomy implies
\begin{equation}
\text{every weakly mixing trace vanishes off the center.}
\label{eq:ch8}
\end{equation}
Indeed positive weight on a finite-dimensional extreme trace would give a finite-dimensional summand by the GNS construction. Conversely \eqref{eq:ch8} gives the dichotomy by the factor compression argument of \S\ref{sub:ch1.1}. The tensor product of a weakly mixing representation with any representation is weakly mixing. An invariant vector would provide a nonzero Hilbert--Schmidt intertwiner into the first factor, and a finite-dimensional summand would provide an invariant vector after tensoring with its dual. Thus $|\phi|^2$ is weakly mixing when $\phi$ is.

\begin{itemize}
\item \textbf{Subgroups of finite index.} From $D$ satisfying \eqref{eq:ch8}, pass to $H<D$ of finite index by inducing $|\phi|^2$ for a weakly mixing trace $\phi$ on $H$. The normalized induced trace is the average over $tH\in D/H$ of $|\phi(t^{-1}g t)|^2$ extended by zero outside $H$. Its GNS representation embeds into a finite sum of copies of the induced representation by taking a vector in each coset fiber. Any finite-dimensional subrepresentation of the induced representation would project nontrivially onto some coset fiber, giving one for the conjugate of the original representation. Nonnegativity and the identity coset now give \eqref{eq:ch8} for $H$.
\item \textbf{Central quotients.} A weakly mixing trace on a quotient pulls back to one on the group. The image of the center is central, so \eqref{eq:ch8} descends.
\item \textbf{Overgroups of finite index.} Suppose every noncentral element of $D$ has infinite conjugacy class and $H$ satisfies \eqref{eq:ch8}. Then $Z(H)\subset Z(D)$. Restriction of a weakly mixing representation to $H$ stays weakly mixing, by taking the span of the finitely many translates of any finite-dimensional $H$-subspace. For $g\notin Z(D)$ choose infinitely many conjugates $g_i$ in the same left coset of $H$, distinct modulo $Z(D)$ (here the center is finite). In the GNS representation of a weakly mixing trace $\phi$ the vectors $\pi(g_i)\xi$ are orthonormal by \eqref{eq:ch8} on $H$. Their scalar products with $\xi$ all equal $\phi(g)$, so $\phi(g)=0$.
\end{itemize}

Finiteness in each dimension passes through these steps by induction, restriction and pullback. In particular every irreducible of dimension $d$ on $H$ occurs in the restriction of a representation of dimension $[D:H]d$ on $D$. Conversely every irreducible on $D$ occurs in the induction of its restriction.

For Theorem~\ref{thm:arithchar}, use the simply connected covering in the finite-$S$ case as in BBHP~\cite[proof of Proposition 7.1]{BBHP}. The preimage of the given arithmetic group on rational points is arithmetic and maps with finite central kernel onto a finite-index subgroup. Intersect this preimage with the standard group before applying \eqref{eq:ch8}. In the simply connected case with arbitrary $S$, use the intersection with the standard group. Every arithmetic subgroup here is Zariski dense, so the centralizer of any finite-index subgroup is its ambient center. Charmenability follows from BBH, Theorem~B~\cite{BBH}.

For Theorem~\ref{thm:char} use Margulis arithmeticity, IX.1.11 and Remark IX.1.6(i), in the form recalled in DGGHL~\cite[Theorem~3.4 and the proof of Proposition 3.5]{DGGHL}. The simply connected absolutely almost simple model has the same sum of local ranks. Retain the noncompact places in $L$, absorbing the compact places as in \eqref{eq:ch7}. The image of the standard arithmetic group under the arithmeticity map is commensurable with the given lattice, with finite central kernel on the arithmetic group. Thus a finite-index subgroup $H$ of the lattice is a quotient of a finite-index arithmetic subgroup by a finite central subgroup. By Borel density in each local factor the centralizer of a finite-index subgroup is the ambient center, so the finite-conjugacy elements are exactly the finite center. See also the adjoint lattice argument in DGGHL~\cite[Corollary 4.5]{DGGHL}. This proves \eqref{eq:ch8} and finiteness in each dimension.

For clarity, condition (1) of BBHP Definition 1.2 passes to $H$ from its arithmetic cover by lifting positive definite functions along the quotient. It also passes from $H$ to $D=\Gamma$. Let $Q$ be a nonempty compact convex invariant set of normalized positive definite functions on $D$. Choose a trace $\phi$ in its restriction to $H$. The fiber over $\phi$ is compact convex and $H$-invariant. For representatives $t$ of $H\backslash D$, the functions $h\mapsto f(ht)$ of $f$ in this fiber are bounded linear functionals of norm at most one on $L^2(H,\phi)$, the tracial GNS space. Indeed for $x\in\mathbb C H$,
\[
|f(xt)|^2\le f(xx^*)=\phi(x^*x).
\]
These coordinates embed the fiber affinely in a finite Hilbert sum of dual spaces, with weakly compact image by density of the group algebra and the uniform bound. Conjugation by $k\in H$ permutes the coordinates and precomposes them with unitaries $x\mapsto k^{-1}xk\,h_{k,t}$ where $k^{-1}tk=h_{k,t}t'$. The point of least norm is therefore $H$-fixed. Average it over $D/H$ to get a trace in $Q$.

In either theorem, the group is nonamenable, so its quotient by the amenable radical is infinite. The regular trace of this quotient pulls back to a weakly mixing trace, and \eqref{eq:ch8} forces the radical to be central. Hence the radical equals the finite center. The dichotomy supplies BBHP condition (2), and nonamenability of the regular central summands gives condition (5). The argument at the end of \S\ref{sub:apply} now proves the full classification. $\square$

\subsection{Central extensions and actions}\label{sub:ch5}

For any countable central extension $E$ of a center-free group $D$ from Theorem~\ref{thm:char} or Theorem~\ref{thm:arithchar}, the same extreme-trace dichotomy holds. Indeed $Z(E)$ is its kernel. For an infinite-dimensional extreme trace $\phi$ of $E$, the center acts by scalars. Thus $|\phi|^2$ descends to a weakly mixing trace of $D$ and \eqref{eq:ch8} applies. This is the argument of DGGHL~\cite[Proposition 4.4]{DGGHL}. Conversely, the zero extension of a unitary character of the central kernel has as its GNS algebra the twisted group von Neumann algebra of $D$, using the multiplier obtained from a section $D\to E$ and the given character. That algebra is a factor since the absolute values of the Fourier coefficients of a central element are constant on conjugacy classes and every nonidentity class of $D$ is infinite. In particular it applies to irreducible lattices in connected semisimple real Lie groups of real rank at least two without compact factors, including infinite center, by passage to the adjoint lattice as in DGGHL~\cite[\S\,8.3]{DGGHL}.

For Theorem~\ref{thm:char} and Theorem~\ref{thm:arithchar} every ergodic probability preserving action on a standard probability space is essentially transitive on a finite set or has almost surely central stabilizer by DGGHL~\cite[Theorem~8.1]{DGGHL}. In the latter case the stabilizer is almost surely a fixed subgroup of the center by ergodicity. For irreducible lattices in connected semisimple real Lie groups
of real rank at least two with finite center and no compact factors,
Machado and Yifrach~\cite[Theorem~1]{MY} proved this stabilizer
conclusion by local spectral gap. Every uniformly recurrent subgroup is a finite conjugacy orbit by BBHP~\cite[Proposition 3.5]{BBHP}. For lattices with one arithmetic block, these are the corresponding assertions of Bader--Sauer~\cite[Conjectures 109--110]{Survey}.

More precisely a finite conjugacy orbit consists of finite-index subgroups or a single central subgroup. Indeed a representative $H$ is normal in its finite-index normalizer $D$. If $[D:H]$ is infinite, apply \eqref{eq:ch8} for $D$ to the regular trace of $D/H$ pulled back to $D$. This gives $H\subset Z(D)\subset Z(\Gamma)$. In particular for finitely generated $\Gamma$ every subgroup whose conjugacy orbit closure avoids all central subgroups has finite index. Its closure contains a minimal subsystem and hence a finite-index subgroup $L$. Since $L$ is finitely generated, a conjugate of the original subgroup contains all its generators simultaneously. The center-free real Lie case is Bader--Gelander--Levit~\cite[Theorem~1.1]{BGL}.

\begin{remark}[The density convention]
Density of the projection to each \emph{individual} factor is sufficient in
Theorem~\ref{thm:shalom}. For the character and stabilizer conclusions one
needs to exclude a decomposition into blocks. For example take a product
$\Gamma_1\times\Gamma_2$ of two center-free irreducible lattices, each
in a product of two simple groups and with dense projections. The
Bernoulli shift of $\Gamma_1$ with a nonatomic base, pulled back to
the product, is ergodic and has stabilizer $\Gamma_2$ almost surely.
Likewise the regular trace of $\Gamma_1$ pulls back to an
infinite-dimensional extreme trace nonzero on $\Gamma_2$.
\end{remark}
\section{Projective characters and hyperfinite approximation}\label{sec:twists}

Let $\Gamma$ be a group in Theorem~\ref{thm:char} or Theorem~\ref{thm:arithchar}, $Z=Z(\Gamma)$, and $\alpha\in Z^2(\Gamma,\mathbb T)$ a normalized scalar cocycle. Write $u_gu_h=\alpha(g,h)u_{gh}$ for the generators of the full twisted group $C^*$-algebra. Define
\[
Z_\alpha=\{z\in Z:\alpha(z,g)=\alpha(g,z)\text{ for all }g\in\Gamma\}.
\]
This is the subgroup whose twisted unitaries are central.

\subsection{All twisted traces}\label{sub:pr1}

\begin{theorem}[Fixed multiplier]\label{thm:twisted}
The tracial states of $C^*(\Gamma,\alpha)$ are the unique countable convex mixtures of the following extreme states.

\begin{enumerate}
\item Normalized traces of irreducible finite-dimensional $\alpha$-representations, finitely many up to equivalence per dimension.
\item For each one-dimensional $\alpha|_{Z_\alpha}$-representation $\omega$, the trace
\[
\tau_\omega(u_g)=
\begin{cases}
\omega(g)&g\in Z_\alpha,\\
0&g\notin Z_\alpha .
\end{cases}
\]
\end{enumerate}
\end{theorem}

In particular for center-free $\Gamma$ and $[\alpha]$ of infinite order in $H^2(\Gamma,\mathbb T)$, the canonical trace is the unique trace on the \emph{full} twisted algebra. Indeed a representation of dimension $d$ would trivialize $\alpha^d$ by its determinant. More generally the uniqueness criterion is $Z_\alpha=\{e\}$ and absence of finite-dimensional $\alpha$-representations.

\begin{proof} Let $\tau$ be extreme with infinite-dimensional GNS factor $M$, and write $\pi_g$ for its generating projective unitaries on $L^2(M)$. The ordinary representation $\pi\otimes\bar\pi$ is weakly mixing. Indeed a nonzero finite-dimensional invariant subspace with orthonormal basis $(T_i)$ of Hilbert--Schmidt operators would give a nonzero compact positive $\sum_i T_iT_i^*$ commuting with all $\pi_g$. Its top eigenspace contradicts factoriality as in \S\ref{sub:ch1.1}. Hence the ordinary trace $g\mapsto|\tau(u_g)|^2$ is weakly mixing and vanishes off $Z$ by \eqref{eq:ch8}. For $z\in Z\setminus Z_\alpha$, conjugation by some $u_g$ multiplies $u_z$ by a nontrivial phase, forcing trace zero. On $Z_\alpha$ the unitaries act by scalars.

In the twisted regular von Neumann algebra $L_\alpha(\Gamma)$, a central element has Fourier coefficients of constant absolute value on each conjugacy class, hence zero off $Z$ by square summability. The same phase test leaves precisely the span of the $u_z$ for $z\in Z_\alpha$. This finite-dimensional commutative algebra has minimal projections
\[
p_\omega=|Z_\alpha|^{-1}\sum_{z\in Z_\alpha}\overline{\omega(z)}u_z .
\]
The corresponding central summands are infinite-dimensional factors, and their normalized traces give exactly $\tau_\omega$. They are nonamenable. Indeed injectivity of a summand acting on $p_\omega\ell^2(\Gamma)$ would give a conditional expectation onto it. Compress diagonal multiplication operators by $p_\omega$, apply that expectation, then take the trace. Conjugation by the twisted left translations would make this an invariant mean on $\ell^\infty(\Gamma)$.

If any finite-dimensional $\alpha$-representation exists, fix one $\beta$. For each irreducible $\rho$ of multiplier $\alpha$ and dimension $d$, the ordinary representation $\rho\otimes\bar\beta$ belongs to a finite list by charfiniteness. Tensoring the list with $\beta$ recovers $\rho$ as a constituent because $\bar\beta\otimes\beta$ contains the trivial representation. This proves the finiteness assertion. The trace simplex now gives the decomposition. \end{proof}

In particular every tracial GNS algebra here is a direct product of matrix algebras and the finitely many regular central factors that occur with positive weight. It is amenable exactly when all its weights are on the matrix algebras.

\subsection{Exact correction in the prescribed dimensions}\label{sub:pr2}

Let $\mathcal D_\alpha\subset\mathbb N_{>0}$ be the set of dimensions of finite-dimensional $\alpha$-representations, including reducible ones. For maps $v_n:\Gamma\to U(d_n)$ assume
\[
\|v_n(g)v_n(h)-\alpha(g,h)v_n(gh)\|_{2,d_n}\longrightarrow0
\quad(g,h\in\Gamma)
\]
in normalized Hilbert--Schmidt norm. Call the sequence hyperfinite if on every fixed finite subset, for each $\epsilon>0$ the matrices eventually lie within $\epsilon$ in this norm of a common unital matrix subalgebra with simple block sizes bounded independently of $n$. The algebra may have arbitrarily many blocks. For finitely generated groups it suffices to test a generating tuple, by taking adjoints and products of the contractive conditional expectations. See Dogon--Vigdorovich, Definition 5.2 and Theorem~5.4~\cite{DV}.

\begin{theorem}[Correction in a prescribed dimension]\label{thm:correct}
If $\mathcal D_\alpha$ is empty there is no such hyperfinite sequence. Otherwise put $a=\gcd\mathcal D_\alpha$. For every hyperfinite sequence as above, genuine $\alpha$-representations $\rho_n$ of dimension $d_n$ exist for all sufficiently large $n$ with
\[
\|v_n(g)-\rho_n(g)\|_{2,d_n}\longrightarrow0\quad(g\in\Gamma)
\]
if and only if $a\mid d_n$ eventually. In particular $\alpha=1$ gives hyperfinite Hilbert--Schmidt stability, unconditionally in the ranges of Theorem~\ref{thm:char} and Theorem~\ref{thm:arithchar}. For finitely generated groups the untwisted case also follows directly from Dogon--Vigdorovich, Theorem~6.2~\cite{DV}.
\end{theorem}

\begin{proof} Any subsequence admits a further subsequence with all normalized traces convergent pointwise. Along it the limits give a trace on $C^*(\Gamma,\alpha)$, since a free tracial ultraproduct of the matrices realizes the projective relations exactly. All joint $*$-moments converge by those relations. On each finite tuple the limiting algebra is hyperfinite by Dogon--Vigdorovich, Theorem 5.4. The full tracial GNS algebra is amenable, being the increasing weak closure of these amenable finite-trace subalgebras (use their trace-preserving expectations). Thus its trace is a countable mixture of matrix traces by \S\ref{sub:pr1}. This proves nonexistence for empty $\mathcal D_\alpha$. Divisibility is necessary by definition.

Suppose divisibility holds. We show on a further subsequence that the matrices admit the claimed correction. For bounded dimensions pass to constant size and take a pointwise convergent subsequence by compactness, obtaining an exact representation. Otherwise pass to $d_n\to\infty$. A finite subset of $\mathcal D_\alpha$ already has gcd $a$. Its additive semigroup contains every sufficiently large multiple of $a$. After dividing by $a$, all residues modulo the first generator occur as nonnegative sums, and one may then add that generator.

Write the limiting trace as a mixture of irreducible traces with weights $t_i$ and dimensions $b_i$. For the first $k$ terms use
\[
\left\lfloor (1-1/k)d_n t_i/b_i\right\rfloor
\]
copies of each. The remaining dimension is divisible by $a$ and at least $d_n/k$, so can be filled exactly for large $n$. Taking $k\to\infty$ sufficiently slowly that $\sum_{i\le k}b_i/d_n\to0$ and $d_n/k\to\infty$ gives genuine representations $w_n$ with the same limiting trace. For a finite list sum over the available terms.

In the tracial matrix ultraproduct the two maps induce trace-preserving embeddings of the same atomic tracial GNS algebra. On any finite collection of its matrix summands, the embeddings are unitarily conjugate. Equal traces give equivalent corresponding minimal projections in the ultraproduct factor, matrix units extend the equivalences, and the complements have equal trace. Those summands can have trace arbitrarily close to one, so on any fixed finite set the images are arbitrarily close up to conjugacy in $2$-norm. Indeed the error on each group unitary is at most twice the square root of the omitted weight. Unitaries lift to unitary sequences by polar decomposition. Thus for each finite test and tolerance there are arbitrarily large indices with the corresponding simultaneous conjugacy estimate. A diagonal subsequence gives the corrections by conjugating $w_n$.

Finally, failure of eventual correction would give a fixed finite test and a positive tolerance on a subsequence for which every exact representation fails that test, contradicting the preceding construction. \end{proof}

The dimension obstruction is attained when $a>1$. Take $n$ copies of any one finite-dimensional $\alpha$-representation and adjoin one scalar block with all entries $1$. The defect is at most $2/\sqrt{d_n}$ and the blocks have bounded size, while $d_n\equiv1\bmod a$.

\section{Character limits and tracial gaps}\label{sec:limits}

Throughout, $\Gamma$ is as in Theorem~\ref{thm:char} or Theorem~\ref{thm:arithchar}, $Z=Z(\Gamma)$, and $\operatorname{tr}_d=\operatorname{Tr}/d$.

\begin{theorem}[Uniformity in the multiplier]\label{thm:limits}
For every $g\notin Z$ and $\epsilon>0$ there exists $D(g,\epsilon)$ such that
\[
|\operatorname{tr}_d \rho(g)|<\epsilon
\]
for every irreducible unitary projective representation $\rho$ of dimension $d\ge D(g,\epsilon)$. The scalar multiplier is arbitrary and may vary with $\rho$.
\end{theorem}

The threshold depends on $g$. For instance for
$\Gamma=\mathrm{SL}_3(\Z)$ take increasingly large finite congruence
quotients. They have irreducible representations of unbounded dimension
in this family, since otherwise finiteness in each dimension for
$\Gamma$ and the sum of squares formula would bound their orders.
For each pullback a noncentral element in the kernel of that quotient
has normalized trace one. Thus one cannot take the supremum over
$g\notin Z$.

Any sequence of pairwise distinct ordinary extreme traces converges pointwise to zero off $Z$. When $Z=1$ the only possible accumulation point is the regular trace. For ordinary traces the vanishing also follows from Levit--Slutsky--Vigdorovich, Theorem~6.2~\cite{LSV} using Theorem~\ref{thm:fd} and the classification. We give a proof allowing variable multipliers.

\subsection{Spectral mass at the trivial representation}\label{sub:cl1}

Take a symmetric lazy probability $\mu$ with finite support in $\Gamma$ such that for every finite-dimensional unitary representation $U$,
\begin{equation}
0\le U(\mu)\le P_{U^\Gamma}+r(1-P_{U^\Gamma}),\qquad r<1.
\label{eq:cl1}
\end{equation}
Such $\mu$ exists by Theorem~\ref{thm:fd}, by averaging the finite test with its inverses and giving the identity half the mass. Thus for every $m\ge1$,
\begin{equation}
\operatorname{tr} U(\mu)^m\le r^m+\frac{\dim U^\Gamma}{\dim U}.
\label{eq:cl2}
\end{equation}

Suppose $d_n\to\infty$ and $\rho_n$ are irreducible of dimensions $d_n$ with arbitrary multipliers. Let $U_n=\rho_n\otimes\bar\rho_n$, an ordinary representation. Pass to a pointwise limit $\psi$ of their normalized traces $|\operatorname{tr}_{d_n}\rho_n|^2$. The representation $U_n\otimes\overline{U_n}$ has invariant fraction at most $d_n^{-2}$. Indeed let $C_n$ be the compact closure of the projective image in $\mathrm{PU}(d_n)$ and set $f_n(c)=|\operatorname{tr}_{d_n}\tilde c|^2$ for any unitary lift. This is the normalized trace of conjugation, with values in $[0,1]$. Haar averaging and Schur's lemma give
\[
\frac{\dim (U_n\otimes\overline{U_n})^\Gamma}{d_n^4}
=\int_{C_n} f_n(c)^2\,dc
\le\int_{C_n} f_n(c)\,dc=\frac{1}{d_n^2}.
\]
Apply \eqref{eq:cl2} to these tensor squares and let $n\to\infty$ for each $m$. We obtain
\[
|\psi|^2(\mu^{*m})\le r^m ,
\]
where the function $g\mapsto|\psi(g)|^2$ is integrated against the convolution power. In the tracial GNS representation $\pi_\psi$ the generated algebra has a faithful normal trace. Its product trace is faithful on the spatial tensor product with the conjugate algebra. Thus the left side is the faithful trace of the $m$-th power of the positive operator $(\pi_\psi\otimes\bar\pi_\psi)(\mu)$. Taking $m$-th roots gives operator norm at most $r<1$, by the spectral theorem. In particular $\psi$ is nonamenable.

By charmenability and BBHP~\cite[Lemma 3.2]{BBHP}, every nonamenable trace is supported on the amenable radical, here $Z$. This proves uniformity by subsequence compactness. This step only uses charmenability and the radical calculation in Section~\ref{sec:characters}. For ordinary pairwise distinct extreme traces the classification ensures that only finitely many terms are regular central summands or have bounded dimension. $\square$

\textbf{A weaker sufficient test.} For ordinary vanishing alone the following is equivalent under Theorem~\ref{thm:char} and Theorem~\ref{thm:arithchar}. Choose a symmetric lazy probability $\nu$ of full support and put $T_\rho=\rho(\nu)$. For finite-dimensional ordinary irreducible $\rho$ require
\begin{equation}
\lim_{\delta\downarrow0}\ \limsup_{\dim\rho\to\infty}
\operatorname{tr}\mathbf 1_{[1-\delta,1]}(T_\rho)=0 .
\label{eq:cl3}
\end{equation}
Here the limit superior is zero for an empty tail. If vanishing holds, any trace limit is supported on $Z$, so its spectral measure at $1$ has no atom, since the regular central summands have no invariants. A diagonal subsequence and weak convergence of spectral measures give \eqref{eq:cl3}.

Conversely, \eqref{eq:cl3} excludes a trivial atom in any trace limit by testing continuous functions supported near $1$. For a fixed finite-dimensional ordinary irreducible $\beta$ of dimension $b$, every constituent $\sigma$ of $\rho\otimes\bar\beta$ has dimension at least $\dim\rho/b$, by $\rho\subset\sigma\otimes\beta$. Thus \eqref{eq:cl3} also holds for these tensor products by convexity. A $\chi_\beta$-atom of weight $t>0$ in the original limit would contribute at least $t/b^2$ to the trivial trace after tensoring since $\beta\otimes\bar\beta$ contains the trivial line. The classification finishes the proof. Theorem~\ref{thm:fd} excludes a whole neighborhood of $1$ in every nontrivial irreducible finite-dimensional spectrum, since $\nu$ gives positive mass to every element of the fixed finite test.

\subsection{Topology of the extreme boundary}\label{sub:cl2}

Fix a multiplier $\alpha$. Use the notation of Theorem~\ref{thm:twisted}. The extreme boundary of $C^*(\Gamma,\alpha)$ splits into finitely many clopen pieces indexed by the possible scalar actions $\omega$ on $Z_\alpha$. Indeed, the center projections $p_\omega$ of the finite central twisted algebra have values zero or one on extreme traces. In each piece the points are
\[
\{\tau_\omega\}\ \cup\
\{\text{normalized irreducible matrix traces of type }\omega\}.
\]
The matrix points are isolated. A neighborhood basis at $\tau_\omega$ consists of the complements of finite sets of matrix points in that piece. In fact any sequence of distinct matrix points there has dimensions tending to infinity and converges to $\tau_\omega$ by Theorem~\ref{thm:limits} and the phase test on $Z\setminus Z_\alpha$. This proves that the tracial state space is a Bauer simplex, including for $\alpha=1$.

If ordinary irreducible dimensions are unbounded, a piece with one matrix point has infinitely many. To see this, first obtain ordinary irreducibles of unbounded dimensions trivial on $Z$. Pass to a sequence with a common central character since $Z$ is finite, then tensor with the dual of one fixed member and use the dimension inequality above. Tensor these center-trivial representations with the given matrix point. Each constituent has the prescribed central type and its dimension tends to infinity by the same duality argument. In particular for an infinite residually finite $\Gamma$ every untwisted piece has infinitely many matrix points. Unbounded finite quotients force unbounded dimensions by finiteness in each dimension, and a finite quotient separating $Z$ realizes each central character in its regular representation.

\subsection{A gap for arbitrary tracial representations}\label{sub:cl3}

\begin{corollary}\label{cor:gap}
There is a symmetric finite set $S\subset\Gamma$ and $\lambda>0$ such that for every homomorphism $u:\Gamma\to\mathcal U(M)$ into a von Neumann algebra with faithful normal tracial state,
\begin{equation}
\operatorname{spec}\left(1-\frac1{|S|}\sum_{s\in S}u_s\right)
\subset\{0\}\cup[\lambda,2].
\label{eq:cl4}
\end{equation}
\end{corollary}

For finitely generated groups this is property $(T;W^*)$ and implies its robust version in the terminology of Dogon--Vigdorovich, \S\,7~\cite{DV}.

Indeed enlarge the finite test of Theorem~\ref{thm:fd} to include one for the regular representation, which exists by nonamenability. Symmetrize and sum squared displacements. This gives \eqref{eq:cl4} on all matrix representations and on every regular central summand. The trace of $u$ is a mixture of those traces. Its Laplacian spectral measure is the corresponding mixture by polynomial approximation. Faithfulness gives \eqref{eq:cl4}.

For maps $u_n:\Gamma\to\mathcal U(M_n)$ into tracial algebras with $\|u_n(gh)-u_n(g)u_n(h)\|_2\to0$ for every $g,h$, put
\[
D_n=1-\frac1{|S|}\sum_{s\in S}\operatorname{Re}u_n(s).
\]
Then for every closed interval $J\subset(0,\lambda)$,
\[
\tau_n(\mathbf{1}_J(D_n))\longrightarrow0.
\]
Otherwise a tracial ultraproduct along a violating subsequence gives a genuine homomorphism. A continuous nonnegative majorant of $\mathbf{1}_J$ supported in $(0,\lambda)$ contradicts \eqref{eq:cl4} by functional calculus. This applies in particular to arbitrary asymptotic matrix representations, with no hyperfiniteness assumption on the tuples.

For the standard model $\Lambda<L$ of Section~\ref{sec:arithmetic} with at least two noncompact places this gives a factorwise assertion as well. For each such $v$, the inductions of \emph{all} tracial unitary representations of $\Lambda$ have uniform $G_v$-gap after deleting global invariants. Indeed the GNS representation of any trace embeds into a sum of matrix representations and copies of $\lambda_\Lambda$ by Theorems~\ref{thm:char} and~\ref{thm:arithchar}. This suffices also for any concrete representation generating a finite von Neumann algebra with faithful normal tracial state. Decompose into cyclic spaces and implement each normal vector state by the square root of its density in the tracial $L^2$ space. For the matrix part use the transfer estimate of Theorem~\ref{thm:finite} and the base gap. Induction of $\lambda_\Lambda$ is $\lambda_L$, which restricts to a multiple of $\lambda_{G_v}$ and has gap by nonamenability. One lazy average with everywhere positive continuous density works for both parts.

\subsection{Arbitrary transitive finite actions}\label{sub:cl4}

For any sequence $H_n<\Gamma$ of finite indices $m_n\to\infty$, each $g\notin Z$ satisfies
\[
\frac{|\operatorname{Fix}_{\Gamma/H_n}(g)|}{m_n}\longrightarrow0.
\]
Indeed this ratio is the normalized permutation trace. Each irreducible of dimension $b$ occurs at most $b$ times by Frobenius reciprocity, so the total weight of the finite list of irreducibles of bounded dimension tends to zero. Apply Theorem~\ref{thm:limits} to the tail. For $z\in Z$ the ratio is exactly $\mathbf{1}_{H_n}(z)$. Thus along any subsequence with $Z\cap H_n=C$ fixed, the stabilizer of a uniform coset converges in distribution to the deterministic subgroup $C$. Theorem~\ref{thm:fd} simultaneously gives expansion for these actions when $\Gamma$ is finitely generated and a finite symmetric generating set is fixed.
\section{Four returns on infinite covers}\label{sec:returns}

\begin{theorem}[A common gap for permutation representations]\label{thm:perm}
For any irreducible lattice $\Gamma$ of Theorem~\ref{thm:char}, there exist a finite set $Q\subset\Gamma$ and a constant $\kappa>0$ such that for \emph{every} $\Gamma$-set $D$,
\begin{equation}
\max_{q\in Q}\|q\xi-\xi\|_2\ge\kappa\|\xi-P_{\ell^2(D)^\Gamma}\xi\|_2 .
\label{eq:fr1}
\end{equation}
The same holds in Theorem~\ref{thm:arithchar} for finite $S$. In particular every coamenable subgroup has finite index, as conjectured in \cite[Conjecture 108]{Survey}. The coamenable subgroup conclusion also holds for the simply connected groups of Theorem~\ref{thm:arithchar} with infinite $S$.
\end{theorem}

The infinite-orbit part of \eqref{eq:fr1} is property FM. See also Theorem~\ref{thm:bottom} for the geometric consequence. For connected semisimple real Lie groups without compact factors and with at least two simple factors this gives both FM and FW for lattices with dense complementary projections in the adjoint group, including the case of infinite center. These are Cornulier's Conjectures 1.10 and 1.9~\cite{Cornulier}. The finite-orbit part was proved in Theorem~\ref{thm:fd}. The individual alternatives in \eqref{eq:fr5} also give an orbit-by-orbit estimate used for actions on acyclic complexes in \cite{Expansion}.

There is another uniformity result for quasi-regular representations
of linear groups. For a countable subgroup of a connected semisimple
algebraic subgroup of $\mathrm{GL}_d$ over a field, Becker and
Breuillard~\cite[Theorem 1.1]{BeBr} allow \emph{any} finite set generating
a Zariski-dense subgroup and give a constant depending only on $d$,
provided the stabilizer is not Zariski dense. Our test depends on the
lattice and applies also to Zariski-dense stabilizers of infinite index.

The main step works on an infinite cover $Y$ of a finite-volume homogeneous space $X$. For a set $U$ projecting injectively to $X$, the event that $y,a^{-1}y,b^{-1}y,a^{-1}b^{-1}y$ all belong to $U$ has two useful descriptions. Projecting a pair to $X$ gives an upper bound by a scalar spectral gap. Averaging the other pair on $Y$ gives a lower bound by positivity.

\subsection{Walks and local returns}\label{sub:fr1}

Let $G=A\times B$ with second countable unimodular locally compact factors. For a discrete $H<G$ put $Y=G/H$, with a fixed quotient Haar measure, and write $V$ for translation on $L^2(Y)$. We need symmetric probabilities $\mu$ on a factor $D$ with everywhere positive Haar density bounded below on compact sets and the following property. For each compact $C\subset D$ there is $c_C\ge1$ such that
\begin{equation}
c_C^{-1}\mu^{*k}\ \le\ \delta_u*\mu^{*k}*\delta_v\ \le\ c_C\mu^{*k}
\quad(u,v\in C,\ k\ge1).
\label{eq:fr2}
\end{equation}
It suffices to have the property for $k=1$, by translating only the first and last steps.

For compactly generated $D$ use normalized density $e^{-s\ell}$ for compact word length $\ell$ and large $s$. More generally exhaust $D$ by increasing compact symmetric neighborhoods $K_i$ with interiors covering $D$. Cover $K_1 K_i$ by $N_i$ left translates of $K_1$. Give $K_i$ integer cost $l_i\ge i$ with $\sum_i N_i e^{-l_i}<1$ and take $\ell$ to be minimum total word cost. Its sublevel sets are compact, it is symmetric, subadditive and locally bounded. The integral of $e^{-\ell}$ is bounded by $|K_1|\sum_{j\ge0}(\sum_i N_i e^{-l_i})^j$ by covering each product successively. This gives \eqref{eq:fr2}. On any representation with no almost invariant vectors the average has norm below one. Indeed its square averages by $\mu^{*2}$, with density bounded below on compact sets, so norm one would give almost invariance by the compact-set argument in Section~\ref{sec:transfer}.

\textbf{Local return lemma.} Write $P=V(\mu)$, with $\mu$ on $D=A$ or $B$. For any nonempty relatively compact open $U\subset Y$ put $f=1_U$. Then
\begin{equation}
\lim_{n\to\infty}\langle P^{2n}f,f\rangle^{1/(2n)}=\|P\|.
\label{eq:fr3}
\end{equation}
Moreover for every relatively compact measurable $U'$ the $2n$-step return integral for $U'$ is bounded by a constant times that for $U$, uniformly in $n\ge1$.

Indeed for $g\in G$ we have $\|P^n V(g)f\|^2\le c_g\|P^n f\|^2$ by conjugating $\mu^{*2n}$ by the $D$-coordinate of $g$ in the return integral, using nonnegativity. Finitely many $G$-translates of $U$ cover any compact set. Positivity preservation and the triangle inequality therefore give $\|P^n h\|\le C_h\|P^n f\|$ for any bounded compactly supported $h$. The spectral theorem for the self-adjoint $P$ gives \eqref{eq:fr3} by density of these $h$, and the same estimate gives the comparison.

We also use the elementary bound, with $\lambda_D$ the regular representation,
\begin{equation}
\mu^{*2n}(C)\le C'\|\lambda_D(\mu)\|^{2n}\qquad(C\subset D\text{ compact}).
\label{eq:fr4}
\end{equation}
For a compact neighborhood $L$ of the identity the coefficient $\langle \lambda_D(g)1_L,1_{CL}\rangle$ equals $|L|$ on $C$ and is nonnegative everywhere.

\subsection{A bound for two commuting walks}\label{sub:fr2}

Let $H<\Lambda<G$ with $\Lambda$ a lattice. Normalize $X=G/\Lambda$ to mass one and give $Y=G/H$ the lifted measure, counting over each fiber of $p:Y\to X$. Let $K$ be scalar translation on $X$ and $K_0$ its restriction to $L^2_0(X)$. Use probabilities $\mu_A,\mu_B$ as in \S\ref{sub:fr1}, and set
\[
P=V(\mu_A),\quad T=V(\mu_B),\quad
q_A=\|\lambda_A(\mu_A)\|,\quad r_B=\|K_0(\mu_B)\|.
\]

\begin{theorem}[Four returns]\label{thm:four}
Suppose $A$ acts mixingly on $L^2(Y)$ in the sense that its matrix coefficients vanish at infinity. Then for any symmetric probabilities on the two factors,
\begin{equation}
\boxed{\quad \|P\|\le q_A\qquad\text{or}\qquad\|T\|^2\le r_B .\quad}
\label{eq:fr5}
\end{equation}
\end{theorem}

\begin{proof} Suppose $\|P\|>q_A$. Choose nonempty relatively compact open sets $U_0,U$ about $eH$, with $p$ injective on $U$. Take them small enough that for any $y,z\in U_0$ there is $g$ in a fixed compact subset of $G$ with $y=gz$ and $gU_0\subset U$. Indeed one may take $U_0=O H/H$ where $O$ is a small identity neighborhood with $OO^{-1}O H/H\subset U$. Write $f=1_U$, $h=1_{U_0}$,
\[
p_a=\langle V(a)f,f\rangle,\qquad
R_n=\int_A p_a\,d\mu_A^{*2n}(a)=\|P^n f\|_2^2 .
\]
Because $p_a\to0$ at infinity and $R_n^{1/(2n)}\to\|P\|>q_A$, \eqref{eq:fr4} gives
\begin{equation}
\int_A p_a^2\,d\mu_A^{*2n}(a)=o(R_n).
\label{eq:fr6}
\end{equation}
Outside a fixed compact set use $p_a^2\le\epsilon p_a$ and on it use $p_a\le |U|$.

For independent $a,b$ with laws $\mu_A^{*2n},\mu_B^{*2m}$ let
\[
S_{n,m}=\mathbb E_{a,b}\int_Y f(y)f(a^{-1}y)f(b^{-1}y)f(a^{-1}b^{-1}y)\,dy .
\]

\textbf{Upper bound.} The function
\[
F_a(x)=\sum_{p(y)=x} f(y) f(a^{-1}y)
\]
is an indicator with integral $p_a$, by injectivity on $U$. The integral in $S_{n,m}$ is at most $\langle K(b)F_a,F_a\rangle$. In the product of fiber sums keep just the pairs $y,b^{-1}y$. Averaging and splitting off constants gives
\begin{equation}
S_{n,m}\le \mathbb E_a\big[p_a^2+r_B^{2m}(p_a-p_a^2)\big]
\le (r_B^{2m}+o_n(1))R_n .
\label{eq:fr7}
\end{equation}

\textbf{Lower bound.} To see the link with Theorem~\ref{thm:transfer}, put $S=P^n M_f$ where $M_f$ denotes multiplication by $f$. Since $P$ commutes with $B$, conjugation averaging gives $S_{\mu_B^{*2m}}=P^n M_{T^{2m}f}$. Apply the last estimate of \eqref{eq:tr1} to $f$. Put $f_b=f\,V(b)f$. By commutation and Jensen's inequality,
\begin{equation}
S_{n,m}=\mathbb E_b\|P^n f_b\|_2^2
\ \ge\ \|P^n(f\,T^{2m}f)\|_2^2 .
\label{eq:fr8}
\end{equation}
Set $t_m=\langle T^{2m}h,h\rangle$. For $y,z\in U_0$ take $g$ as above. If $b^{-1}z\in U_0$ then $(gbg^{-1})^{-1}y\in U$. By \eqref{eq:fr2} for the $B$-coordinate of $g$,
\[
(T^{2m} f)(y)\ \ge\ c^{-1}(T^{2m}h)(z)
\]
with $c$ independent of $y,z,m$. Average in $z\in U_0$. We obtain $f\,T^{2m}f\ge t_m h/(c|U_0|)$. Positivity preservation, \eqref{eq:fr8} and the return comparison in \S\ref{sub:fr1}, with $U_0$ as reference, give
\begin{equation}
S_{n,m}\ge \frac{t_m^2}{c^2|U_0|^2}\|P^nh\|_2^2
\ge c_0 t_m^2 R_n
\label{eq:fr9}
\end{equation}
for a fixed $c_0>0$ independent of both times.

First let $n\to\infty$ for each fixed $m$ in \eqref{eq:fr7}--\eqref{eq:fr9}. This gives $c_0 t_m^2\le r_B^{2m}$. Take $2m$-th roots and use \eqref{eq:fr3} for $B$ as $m\to\infty$. This proves \eqref{eq:fr5}. \par
For general symmetric probabilities replace $\nu$ in either factor by $k_j*\nu*k_j$, where $k_j$ is a symmetric approximate identity with the translation bounds \eqref{eq:fr2}. One can mix the normalized Haar restrictions to shrinking symmetric neighborhoods with weight $1/j$ of the fixed walk above, using weight $1-1/j$ on the restrictions. For each $j$ the resulting density is comparable to that of the fixed walk. The two end factors give the translation bounds on the sandwich, and integration over a compact set of positive $\nu$-measure gives the required lower bounds on compact sets. In every representation the averages converge strongly to the original average with norm at most its norm. The norms therefore converge. The disjunction \eqref{eq:fr5} is closed.
\end{proof}

All local constants may depend on the cover. They disappear before \eqref{eq:fr5}, which uses only the two walks and the base. No lower bound on the rate of mixing of $A$ on $Y$ enters the proof.

\subsection{Infinite-index subgroups in the arithmetic model}\label{sub:fr3}

Take the standard simply connected model $G=\prod'_{i\in I}G_i$, $\Lambda<G$ of Section~\ref{sec:arithmetic}. A single contributing place of rank at least two gives property (T). Otherwise let $A=G_w$ be one factor and $B$ the product of the others. Fix walks from \S\ref{sub:fr1}. Then $q_A<1$ by nonamenability, and $r_B<1$ by the scalar gap \eqref{eq:ch5} at any one other place. Consider $H<\Lambda$ of infinite index. There are no $G$-invariants on $L^2(G/H)$ since the volume is infinite.

\textbf{Unbounded projections to the factors of $B$.} Assume the projection of $H$ to each $G_i$, $i\ne w$, is unbounded. Then $L^2(G/H)$ has no $A$-fixed vector. To see this, write it as the induction of $\pi=\ell^2(\Lambda/H)$. By BBHP~\cite[Proposition 5.1]{BBHP} and dense projection of $\Lambda$ to $B$, an $A$-fixed vector would give a nonzero reducing subspace of $\pi$ on which the action extends continuously to $B$. The projection $\xi$ of $\delta_H$ to that subspace is nonzero by cyclicity and fixed by the image of $H$.

Fix $i\ne w$. Choose $h_j\in H$ with $i$-coordinates escaping to infinity. By the local Cartan decomposition, after passage to a subsequence there are $u_j\to u\ne e$ in $G_i$ with $h_j^{-1}u_j h_j\to e$ and $u$ noncentral. Indeed write the coordinates $k_j a_j l_j$ with $a_j$ in the positive split chamber and compact outer terms, pass to $k_j\to k$, and take $u_j=k_j u_0 k_j^{-1}$ for a nontrivial root group element contracted by $a_j^{-1}$ along a root with unbounded expansion. The conjugation takes place only in coordinate $i$. Since $\xi$ is fixed by $h_j$, it is fixed by $u$. The same $k_j$ and root work for every $u_0$ in that root group, so the stabilizer contains an unbounded subgroup even in positive characteristic. Howe--Moore on the orthogonal complement of $G_i$-invariants forces $\xi$ to be $G_i$-fixed. This holds for every such $i$, hence $\xi$ is $B$-fixed by density of the finite-support product, impossible on an infinite transitive set.

Howe--Moore for $A$ now gives the mixing hypothesis of \eqref{eq:fr5}. For $\nu=\mu_A\times\mu_B$ we obtain
\begin{equation}
\|V(\nu)\|\le\max(q_A,\sqrt{r_B})<1.
\label{eq:fr10}
\end{equation}

\textbf{A bounded projection.} If the image of $H$ in a factor $G_i$ is relatively compact with closure $C_i$, map $G/H$ equivariantly to $G_i/C_i$. For a relatively compact open patch in $G/H$, the elements of $G_i$ bringing it back to intersect itself lie in a compact set, since $C_i$ is compact. By \eqref{eq:fr3}--\eqref{eq:fr4} any walk $\mu_i$ of \S\ref{sub:fr1} on this factor satisfies
\begin{equation}
\|V(\mu_i)\|\le \|\lambda_{G_i}(\mu_i)\|<1.
\label{eq:fr11}
\end{equation}

For finite $I$, averaging $\nu$ and the finitely many $\mu_i$ gives a single probability $\zeta$ on $G$ and $r<1$ with $\|V(\zeta)\|\le r$ for every infinite-index $H$. For infinite $I$ the bound for a given $H$ suffices, using \eqref{eq:fr10} or \eqref{eq:fr11} separately.

\paragraph{Another route for two real factors.}
Let $G=A\times B$ be a product of two connected center-free
noncompact simple Lie groups and $\Lambda<G$ a lattice with dense
projections. Here one can also obtain the uniform gap for the
infinite orbits directly from the pair criterion. The scalar gaps
follow from \cite[Theorem 5.10]{BGL} or from the local-gap argument
for two real factors in \cite{Separation}. Together with mixing
in the complementary factor they give \eqref{eq:ce1}.

For an infinite-index $H<\Lambda$ with both projections unbounded,
an extending summand of $\ell^2(\Lambda/H)$ would contain the
nonzero projection of $\delta_H$, fixed by $H$. Applying the
contracted root group argument above in each of $A,B$ shows that
this vector is fixed by both, a contradiction. Theorem~\ref{thm:pair}
gives a common gap for the inductions. A bounded projection is
handled by \eqref{eq:fr11}. This proves the common gap in this case
also. Theorem~\ref{thm:four} further singles out a good factor for
each pair of walks.

\subsection{Discrete conclusions}\label{sub:fr4}

Compress the chosen walk to constant sections of the induction of $\pi=\ell^2(\Lambda/H)$. As in \eqref{eq:fd5} this gives a probability on $\Lambda$ determined by the walk and the section of $G/\Lambda$, with norm at most $r$ in $\pi$. Truncating its tail gives a finite displacement test. In the finite-$I$ case the test is common to all infinite orbits. Use the finite-dimensional test from Theorem~\ref{thm:fd} for finite orbits. Summing squared displacements over the union of the two tests makes the estimate pass to arbitrary orthogonal sums, proving \eqref{eq:fr1} for the standard lattice.

For a discrete action, an invariant mean yields almost invariant unit vectors in the permutation representation. Indeed approximate the mean weak-star by finitely supported probabilities and use convexity to approximate zero in norm by their tuples of differences in a finite sum of $\ell^1$ spaces. Take square roots. In the other direction squared moduli and weak-star limits give an invariant mean. Thus a gap on each infinite transitive set gives FM$'$ (every coamenable subgroup has finite index), and a uniform test on all such sets gives FM (an action with an invariant mean has a finite orbit). Conversely FM supplies a common test on the infinite orbits, by applying the equivalence to their disjoint union over all infinite-index subgroups.

FM and FM$'$ descend to quotients and pass in both directions across finite index. For passage to a finite-index subgroup, induce the set, averaging a given invariant mean over the finitely many cosets. Induction preserves transitivity and infinitude of all orbits. Conversely restrict the action to the finite-index subgroup. In the transitive case there are finitely many orbits of the subgroup, so a mean gives positive weight to one. These arguments transfer the conclusions by Section~\ref{sec:arithmetic}. Combining FM again with Theorem~\ref{thm:fd} proves \eqref{eq:fr1} in full. $\square$

For an infinite set of places the FM$'$ conclusion also holds for nonsimply connected groups when $\Gamma_{\rm ab}$ is finite. Indeed the simply connected image then has finite index as in \S\ref{sub:fd3}. An infinite abelianization itself gives an infinite amenable transitive action. FM would further require finite generation by Cornulier, \S\,5~\cite{Cornulier}.

\subsection{Products of blocks}\label{sub:blocksagain}

Both uniform gap statements, for finite-dimensional representations and
for permutation representations, remain true under the individual
projection hypothesis of Section~\ref{sec:shalom}. This gives
\cite[Conjectures 107--108]{Survey} also with that convention.
Indeed on a finite direct product take the tests on all the factors.
If $P_i$ projects onto the vectors fixed by factor $i$, these projections
commute, and
\[
 \|\xi-\prod_iP_i\xi\|^2\le\sum_i\|\xi-P_i\xi\|^2 .
\]
The restriction of either class of representations to a factor stays
in the same class. Passage through finite index was proved above
and in Section~\ref{sec:finite}. The block reduction is performed
after passing to the adjoint image. To lift over its finite kernel $Z$,
include $Z$ itself in the test and average over $Z$. The fixed space
in a permutation representation is the permutation representation
on $Z$-orbits, using normalized orbit indicators. In the finite-dimensional
case the fixed space is again finite-dimensional. The quotient test
applies to this space, and the test on $Z$ controls the orthogonal
complement.

\subsection{Real Lie lattices and fixed points}\label{sub:fr5}

Let $\Gamma$ be a lattice in a connected semisimple real Lie group
of real rank at least two without compact factors. Assume its adjoint
image has dense complementary projections. Its adjoint lattice has FM by Theorem~\ref{thm:perm}. This lifts even for infinite center. Indeed in a central extension $E\to D$ with all finite-index subgroups of $E$ having finite abelianization, if $H<E$ has infinite index its image in $D$ has infinite index. Otherwise the preimage of this image is a finite-index subgroup $HZ$ with $Z$ the central kernel, in which $H$ is normal with infinite abelian quotient. Thus any action with only infinite orbits maps to a $D$-set with only infinite orbits by taking $Z$-orbits. An invariant mean would descend. Apply this with $E=\Gamma$ by Margulis IX.6.18(B), also applied to its finite-index lattices, as in DGGHL~\cite[\S\,8.3]{DGGHL}. Theorem~\ref{thm:fd} gives the finite-orbit estimate.

For at least two simple factors, Cornulier, Theorem~1.11~\cite{Cornulier} gives FW. Equivalently every commensurated subset of any $\Gamma$-set differs by finitely many points from an invariant one. In the simple case one can use property (T) on the adjoint quotient and the same central reduction for permutation cocycles below.

In fact $H^1(\Gamma,\ell^2(D))=0$ for every $\Gamma$-set $D$ (property dFH). For the adjoint real lattice, reduced vanishing follows by Cornulier, Example 6.8(4) and Proposition 6.10~\cite{Cornulier} since the connected factors act trivially on discrete sets and have no additive characters, or by property (T) in the simple case. The uniform gap gives closed coboundaries, as in Proposition 6.3~\cite{Cornulier}. For the central lift, split the permutation space into the $Z$-fixed subspace and its orthogonal complement. The first is the permutation space of finite $Z$-orbits, with normalized orbit indicators as basis. A cocycle there maps $Z$ to $\Gamma$-fixed vectors by centrality, and its entire projection to the $\Gamma$-fixed vectors is zero by finite abelianization. It therefore descends to the adjoint quotient. On the second subspace take convex combinations of central unitaries tending strongly to zero by the Hilbert space convex hull argument on finite tuples. For a cocycle $b$ the identity
\[
b(g)-\pi(z)b(g)=(1-\pi(g))b(z)
\]
makes $b$ a limit of coboundaries. Apply \eqref{eq:fr1} to get an actual coboundary. This proves dFH and also FW by applying boundedness to the symmetric-difference cocycle.

For all countable groups satisfying \eqref{eq:fr1}, Bekka--Olivier, Theorem~4~\cite{BO} gives property $T_{\ell^p}$ for $1<p<\infty$, $p\ne2$.
\section{Weak containment and a gap on one factor}\label{sec:one}

Here is a factorwise result on Bader--Sauer~\cite[Conjecture 106]{Survey}. It includes the entire class weakly contained in restrictions of ambient representations. The proof recovers a genuine extending subspace from an identity for compressed multiplication operators. Theorem~\ref{thm:sharp} exhibits irreducible permutation representations outside this factorwise conclusion.

Let $G$ be a second countable locally compact group, $\Gamma<G$ a lattice, $X=G/\Gamma$ with probability measure, $K_0=L^2_0(X)$ with the Koopman action. Say a family of representations has a \emph{common gap} on a closed subgroup $D\le G$ if the direct sum restricted to $D$ has no almost invariant unit vectors. All representations are continuous and unitary. We write $V_\pi=\operatorname{Ind}_\Gamma^G\pi$.

\begin{theorem}[A weak containment criterion]\label{thm:one}
Assume the representations $K_0\otimes\sigma$, as $\sigma$ ranges over representations of $G$, have a common gap on $D$. Let $\mathcal C$ be any family of $\Gamma$-representations whose inductions have a common gap on $D$. Consider all representations
\begin{equation}
\pi\ \prec\ \bigoplus_\sigma \sigma|_\Gamma\ \oplus\ \bigoplus_{\eta\in\mathcal C}\eta ,
\label{eq:one1}
\end{equation}
where one may take all cyclic $\sigma$. Among them, those with no nonzero subrepresentation extending to $G$ have inductions with a common gap on $D$. These $\pi$ themselves have a common gap on $\Gamma$.
\end{theorem}

Consider the standard arithmetic product of Section~\ref{sec:arithmetic}
with $2\le |I|<\infty$. Its lattice has dense complementary projections
by strong approximation. The following choices are valid.

\begin{itemize}
\item Take $D$ to be any single factor. Include in $\mathcal C$ every $\rho\otimes\sigma|_\Gamma$ with $\rho$ finite dimensional without invariants. More generally $\rho$ may be any tracial representation without invariants.
\item For a gap on the whole group one can take $D=G$ and also include every $\operatorname{Ind}_H^\Gamma\beta$ with $[\Gamma:H]=\infty$ and \emph{arbitrary} unitary $\beta$ of $H$.
\end{itemize}

For a connected center-free semisimple real Lie group as in
Theorem~\ref{thm:shalom}, all the indicated families are allowed for
$D=G$ under individual density. The analogous argument at a \emph{single}
factor of a real product uses complementary density. Section~\ref{sub:one3} gives the corresponding ideal estimate for general $\pi$.

\subsection{A low spectral subspace with constant pointwise inner products}\label{sub:one1}

Choose a symmetric probability $\mu$ on $D$ with a positive continuous Haar density component and mass at least $1/2$ at the identity. All the relevant averages are positive contractions. There is $r<1$ bounding the norms on the two families in the hypotheses, by applying the argument of Section~\ref{sec:transfer} to their direct sum. Choose a real continuous function $p$ on $[0,1]$ zero on $[0,r]$ and positive on $(r,1]$. Put $P_\pi=p(V_\pi(\mu))$.

In the section model on $L^2(X;H_\pi)$ let $M_\phi$ denote multiplication by a scalar $\phi\in L^\infty(X)$. We claim that for every $\pi$ in \eqref{eq:one1},
\begin{equation}
P_\pi V_\pi(g)^* M_\phi V_\pi(h) P_\pi=0
\quad\left(g,h\in G,\quad\int_X\phi=0\right).
\label{eq:one2}
\end{equation}

For $\eta\in\mathcal C$ this follows from $P_\eta=0$. For $\pi=\sigma|_\Gamma$ the tensor identity identifies $V_\pi$ with $\sigma\otimes L^2(X)$, preserving scalar multiplication operators. In fact the change of trivialization is pointwise multiplication by $\sigma(s(x))$ for a section $s:X\to G$. In these coordinates $P_\pi$ has range in $H_\sigma\otimes1$, a $G$-invariant subspace on which the compression of $M_\phi$ is zero. Hence \eqref{eq:one2} holds on the direct sum on the right of \eqref{eq:one1}.

We give the passage to weak containment explicitly. Approximate $p$ uniformly by real polynomials. For each polynomial the left side of \eqref{eq:one2} is a finite sum of products of scalar multipliers, translations and averaged translations. Compress between two scalar tests $u,v\in L^2(X)$, using the maps $\xi\mapsto u\otimes\xi$ and $\xi\mapsto v\otimes\xi$. The result is $\pi(a)$ for an $a\in\ell^1(\Gamma)$ independent of $\pi$. Indeed expand the averages and follow the cocycle along each product. Integrate the scalar weight on each level set of the resulting $\Gamma$-valued product. Absolute summability follows from Cauchy--Schwarz for $u,v$ and boundedness of the multipliers, since all translations preserve probability. For example the term $V_\pi(a)M_\phi V_\pi(b)$, compressed by $C_u^*,C_v$ as in \eqref{eq:ce6}, has coefficient at $\gamma$ equal to
\[
 \int_{\{x:c(ab,x)=\gamma\}}
       \overline{u(x)}\,\phi(a^{-1}x)\,v(b^{-1}a^{-1}x)\,dx.
\]
This has $\ell^1$ norm at most $\|u\|_2\|\phi\|_\infty\|v\|_2$, uniformly in $a,b$. Integration in $a,b$ gives the asserted element of the group algebra for each polynomial. Thus \eqref{eq:one1} bounds the norm of each compressed operator by its counterpart on the direct sum. Uniform polynomial approximation and density of elementary tensors give \eqref{eq:one2}.

Let $E$ be the closed $G$-span of $\operatorname{ran} P_\pi$ in $V_\pi$. Equation \eqref{eq:one2} says precisely that every pair $f,h\in E$ satisfies
\begin{equation}
\langle f(x),h(x)\rangle=\langle f,h\rangle_{\mathcal V_\pi}
\qquad\text{for a.e. }x .
\label{eq:one3}
\end{equation}
If $E\ne0$, take a nonzero separable cyclic $G$-subspace $E_0\subset E$ with action $U$. An orthonormal basis and \eqref{eq:one3} give a measurable field of isometries $L_x:E_0\to H_\pi$ representing evaluation on $E_0$, first on finite sums and then by $L^2$ continuity. One may restrict the target to a separable $\Gamma$-invariant subspace containing the essential ranges of the basis functions.

Lift to $G$ by $L(s(x)\gamma)=\pi(\gamma)^{-1}L_x$. For fixed $g\in G$ the induction law gives $L(gt)U(g)=L(t)$ for a.e. $t$. Hence $L(t)U(t)$ is essentially constant by Fubini and left invariance. Denote this isometry by $J$. Right equivariance gives
\[
J=\pi(\gamma)^{-1}J U(\gamma)\qquad(\gamma\in\Gamma).
\]
Thus $J E_0$ is a nonzero extending subrepresentation of $\pi$. If there is none, $P_\pi=0$, so $\|V_\pi(\mu)\|\le r$. Compression to constant fields as in \S\ref{sub:fd2} gives a common finite test on $\Gamma$. $\square$

\subsection{Verification of the gaps}\label{sub:one2}

We record two elementary facts.

\textbf{Tensoring.} If $R\otimes\bar R$ has gap on $D$, then all $R\otimes\sigma$ have a common gap on $D$. Otherwise almost invariant vectors are unit Hilbert--Schmidt operators $T_n$ from conjugate spaces into the space of $R$. The positive operators $T_n T_n^*$ have trace one and are almost invariant in trace norm under conjugation, by the Hilbert--Schmidt product estimate. Their square roots are almost invariant Hilbert--Schmidt unit vectors by the Powers--Størmer inequality, a contradiction. To recall the estimate, for positive Hilbert--Schmidt $X,Y$ and $S=\operatorname{sgn}(X-Y)$ one has
\[
\|X^2-Y^2\|_1\ge\operatorname{Tr}S(X^2-Y^2)
=\operatorname{Tr}|X-Y|(X+Y)\ge\|X-Y\|_2^2 .
\]
For the last inequality use $X+Y\ge\pm(X-Y)$ against the two parts of $X-Y$ separately. A uniform bound for the tensor squares of individual $R$ gives a uniform conclusion, since failure on a sum gives failure on individual summands by taking an average and using its norm.

\textbf{The scalar representation.} Suppose $G=A\times B$, $A$ is noncompact and acts mixingly on $X$, and $D\le B$. Then
\[
(K_0\otimes\overline{K_0})|_B\prec K_0|_B .
\]
For bounded mean-zero functions $f,h$ use $(K(a)f)\bar h$ with its mean removed, where $K$ is full scalar translation. As $a\to\infty$ the mean tends to zero and pairwise inner products tend to tensor inner products by mixing applied to $f\bar f'$ and $h\bar h'$. These maps on finite tensors intertwine $B$ exactly. Integration of the coefficients as in Theorem~\ref{thm:finite} proves the assertion. Thus a gap on $D$ for $K_0$ gives the first hypothesis of Theorem~\ref{thm:one}.

For the standard product take $A$ any factor other than the chosen $D$ and $B$ the remaining product. Mixing follows from density of the projection to $B$ and Howe--Moore. The scalar gap is \eqref{eq:ch5}. For nontrivial irreducible finite-dimensional $\rho$, the transfer lemma gives the common gap for $V_\rho\otimes\overline{V_\rho}$ on $D$. Tensoring gives the same conclusion of uniform separation from the trivial representation for $V_\rho\otimes\sigma=V_{\rho\otimes\sigma|_\Gamma}$. For tracial $\rho$ the decomposition in Section~\ref{sec:limits} adds only subrepresentations of multiples of the regular representation after induction. Tensoring preserves regular multiples.

For the additional family with $D=G$, induction in stages gives $\operatorname{Ind}_H^G\beta$. Taking pointwise norms of sections on $G/H$ decreases displacements, so the common gap follows from the estimate of Section~\ref{sec:returns}.

\paragraph{Real products with dense complementary projections.}
Let $G$ be a connected center-free semisimple real Lie group without
compact factors, of real rank at least two. For a simple group
property~(T) suffices. In a product, assume first that $\Gamma$
projects densely to every $G/G_i$. Each $G_i$ acts ergodically on
$G/\Gamma$ by this density. It acts mixingly by Howe--Moore and has a
gap on $K_0$ by \cite[Theorem 5.10]{BGL}. The proof for the standard
product now applies, using Theorem~\ref{thm:finite} on the given
quotient and the character classification of Section~\ref{sec:characters}.
This proves the assertions for each $D=G_i$ separately.

\paragraph{The whole real group with individual density.}
We verify both hypotheses of Theorem~\ref{thm:one} for $D=G$, allowing
several arithmetic blocks. Since $G$ is connected and adjoint, $G=L$
in Section~\ref{sec:shalom}. Split the factors into two subproducts
$A,B$ as in \S\ref{sub:sh4}, meeting every block on both sides.
The mean-zero representation has a gap and a mixing sequence on
each \emph{subproduct}. By Remark~\ref{rem:tensor} this verifies
\eqref{eq:ce1} for $A,B$. In particular $K_0$ has a gap on $G$.
Every continuous normalized trace of $G$ is trivial, by restriction
to its simple factors and \cite[Proposition 2.2]{BBHP} on their
simply connected algebraic covers. Corollary~\ref{cor:tracial}
gives a common gap on $G$ for all $V_\rho$ with $\rho$ tracial and
$\rho^\Gamma=0$. The spectral gap absorption theorem of
Gorfine~\cite{Gor}, applied to direct sums, gives common gaps for
$K_0\otimes\sigma$ and $V_\rho\otimes\sigma$ with $\sigma$ arbitrary.
For this use pullback to the simply connected algebraic real groups.
The kernel is finite and the map onto $G$ is proper, so gaps are
preserved in both directions.

It remains to check the family induced from arbitrary infinite-index
subgroups. We give the passage to induction explicitly. If $K_0$
has a gap and a family of $\Gamma$-representations $\pi$ has a common
gap, the $V_\pi$ have a common gap on $G$. Otherwise take almost
invariant unit sections $f_n$ for the induction of the direct sum,
denoted by $V$ with fiber representation $\pi$. The functions
$\|f_n(\cdot)\|$ tend to $1$ in $L^2(X)$ by the scalar gap. Lift to
equivariant functions $F_n$ on $G$. On each compact set $C$ the
projection to $X$ has bounded multiplicity, so
\[
 \int_C\!\int_C\|F_n(x)-F_n(y)\|^2\,dx\,dy
 \ \le\ \int_{CC^{-1}}\!\int_C
          \|F_n(gy)-F_n(y)\|^2\,dy\,dg=o(1).
\]
Here Haar measure is normalized as in induction, $G$ is unimodular
and almost invariance is uniform on compact sets. Take a compact
identity neighborhood $U$ and let $\xi_n$ be the average of $F_n$
there. Jensen's inequality with $y\in U$ gives
$F_n-\xi_n\to0$ in $L^2(C)$ on every compact set, enlarging $C$ to
contain $U$. The norm convergence on $U$ gives $\|\xi_n\|\to1$.
Applying the estimate on $U\gamma$ and using
$F_n(x\gamma)=\pi(\gamma)^{-1}F_n(x)$ gives almost invariance of
$\xi_n$ for every $\gamma\in\Gamma$, a contradiction.

For $\pi=\Ind_H^\Gamma\beta$ the pointwise norms lie in
$\ell^2(\Gamma/H)$ and displacements only decrease upon taking norms.
The common lattice gap follows from \eqref{eq:fr1} and
\S\ref{sub:blocksagain}. This proves the remaining assertion for
$D=G$.

\subsection{An ideal estimate}\label{sub:one3}

In the settings of \S\ref{sub:one2} take $D=G$. Let $R$ be the direct sum on the right of \eqref{eq:one1}, using the full family listed there, and put $I=\ker_{C^*(\Gamma)} R$. It suffices to take cyclic representations for each variable so the sum is indexed by a set. For every $\pi$ there is an orthogonal splitting
\[
H_\pi=\{\xi:\pi(I)\xi=0\}\ \oplus\ \overline{\pi(I)H_\pi}.
\]
The first summand satisfies \eqref{eq:one1} by the kernel criterion for weak containment. The second has no nonzero extending subrepresentation, since such a subrepresentation would be annihilated by $I$. For the standard simply connected arithmetic product, apply
Theorem~\ref{thm:pair} to two distinct factors using \eqref{eq:ch5}
and Remark~\ref{rem:tensor}. That criterion allows a nontrivial
center of the lattice. For the center-free real case use
Theorem~\ref{thm:shalom}. In either case there is a common gap on
representations nondegenerate on $I$. For every lazy full-support probability $\eta$ on $\Gamma$ this gives
\[
\sup_{\substack{x\in I\\\|x\|\le1}}\|\eta x\|_{C^*(\Gamma)}<1 .
\]
Indeed left multiplication has the multiplier norm tested in any faithful nondegenerate representation of $I$, and nondegenerate representations of $I$ extend to $C^*(\Gamma)$. In the product criterion take positive averages and let $\eta$ be the cocycle pushforward of $\mu_A*\mu_B$ times the invariant probability of $X$, as in \eqref{eq:fd5}. The multiplier norm for this probability is at most $\max(\sqrt r,\sqrt t)$ by compression. The same proof works for the larger ideal obtained using only the ambient restrictions in $R$.
\section{Products of hyperbolic planes}\label{sec:planes}

Let $G=\mathrm{PSL}_2(\mathbb R)^d$ with $d\ge2$. We first assume
that $\Gamma$ is a single arithmetic block. In this group this means
that the projection to the product of the other $d-1$ factors is
dense for every choice of the omitted coordinate.
Section~\ref{sub:planes-blocks} treats several blocks. For an irreducible unitary representation $\Pi=\boxtimes_i\Pi_i$ use the integrability exponent of Kelmer--Sarnak, \S\S\,1--2~\cite{KS}. Thus $p(\Pi)=\max_i p(\Pi_i)$, with exponent $2$ for tempered factors, $\infty$ for the trivial factor and $1/s$ for the complementary series with parameter $0<s<1/2$ and Laplace eigenvalue $s(1-s)$.

\begin{theorem}[Finite-dimensional coefficients]\label{thm:planes}
Let $\Gamma<G$ be a cocompact lattice with dense complementary
projections (one arithmetic block). For every finite-dimensional unitary
representation $\rho$ of $\Gamma$, each nontrivial constituent of $\operatorname{Ind}_\Gamma^G\rho$ satisfies
\[
p(\Pi)\le \frac{128}{25}=5.12.
\]
In particular every spherical factor of such a constituent has Laplace eigenvalue at least $2575/16384$ in curvature $-1$ normalization. The estimate includes every finite cover, with the same bound for every lattice, twist dimension and factor.
\end{theorem}

\begin{proof} By arithmeticity and the quaternionic description there is a cocompact irreducible congruence lattice $\Delta$ commensurable with $\Gamma$, allowing conjugation. See Kelmer--Sarnak, Remark 0.1~\cite{KS} for the passage to a common cover with coefficients. We use exactly the congruence input $p(\Delta)\le64/25$ recorded in Kelmer, introduction~\cite{Kel}, from Jacquet--Langlands and the Blomer--Brumley bound $7/64$~\cite{BB}. Equivalently every complementary parameter of the mean-zero base is $\ge25/64$.

Put $H=\Delta\cap\Gamma$. Restriction to $H$ gives an isometric $G$-equivariant inclusion of the $\rho$-induced space into the one induced from $\rho|_H$, using probability normalizations. The latter is induced from the finite-dimensional $\Delta$-representation $\operatorname{Ind}_H^\Delta(\rho|_H)$. Thus it suffices to work over $\Delta$ with arbitrary finite-dimensional fibers.

Fix factor $i$. In that factor let $K=\mathrm{PSO}(2)$, $a_t=\operatorname{diag}(e^{t/2},e^{-t/2})$ modulo signs and $\nu_t=m_K*\delta_{a_t}*m_K$, with $m_K$ Haar probability. On each irreducible local representation the average is zero in the absence of a $K$-fixed vector. Otherwise it is the projection onto the spherical line times the spherical function
\[
\varphi_s(t)=\frac{1}{2\pi}\int_0^{2\pi}
(\cosh t+\sinh t\cos\theta)^{-s}\,d\theta .
\]
This is the spherical principal series formula, obtained by averaging the power $s$ of the circle Poisson kernel, with $\Re s=1/2$ for the tempered principal series. For $0\le\Re s\le1/2$ and $t\ge0$ it gives
\[
|\varphi_s(t)|\le C(1+t)e^{-(\Re s)t}.
\]
Indeed the denominator before taking powers is comparable to $e^t(|\theta-\pi|^2+e^{-2t})$. The remaining integral is bounded by a constant times $1+\int_{e^{-t}}^1 u^{-1}du$. For real $0\le s\le1/2$ we also have $\varphi_s(t)\ge e^{-st}$ since the denominator is at most $e^t$.

Hence the norm $r_t$ of $\nu_t$ on $L^2_0(G/\Delta)$ is bounded by $C(1+t)e^{-25t/64}$. Take any other factor for $A$ in the estimate of Theorem~\ref{thm:finite} and take the product of the remaining factors for $B$. The projection of $\Delta$ to $B$ is dense by irreducibility. The groups meet the other hypotheses by Howe--Moore and absence of nontrivial continuous finite-dimensional unitary representations. Every nontrivial irreducible fiber gives norm $\le\sqrt{r_t}$, and the trivial fiber after removal of constants gives $r_t\le\sqrt{r_t}$.

A trivial local factor would give norm one for all $t$, which is excluded. Every complementary factor satisfies
\[
e^{-2st}\le |\varphi_s(t)|^2\le C(1+t)e^{-25t/64}.
\]
Thus $s\ge25/128$. Taking the maximum of the local exponents proves the theorem, and $(25/128)(103/128)=2575/16384$. \end{proof}

The same calculation transfers any congruence bound $p_0\ge2$ to $2p_0$. For comparison Kelmer--Sarnak, Theorem~2~\cite{KS} allow finitely many exceptions to $6+\epsilon$ for a fixed twisted quotient. Kelmer's density theorem and corollary~\cite{KelD} address multiplicities and new spectrum on congruence covers. The estimate here is for the whole nonconstant spectrum.

\subsection{Infinite covers}

\begin{theorem}[Infinite covers]\label{thm:bottom}
Let $\Gamma<\mathrm{PSL}_2(\mathbb R)^d$ be a cocompact lattice with dense complementary projections and $d\ge2$. For every infinite-index subgroup $H<\Gamma$, the nonnegative Laplacian of the product metric satisfies
\[
\inf\operatorname{spec}\Delta_{H\backslash(\mathbb H^2)^d}\ \ge\ \frac14 .
\]
Each plane has curvature $-1$. The statement includes orbifold quotients and the bottom of the continuous spectrum.
\end{theorem}

\begin{proof} As for Theorem~\ref{thm:planes} pass to $H\cap\Delta$ for the congruence lattice $\Delta$. This subgroup still has infinite index in $\Delta$, and pullback along the finite cover embeds the original $L^2$ space after normalization. Relabel it $H$. Write $V$ for translation on $L^2(G/H)$.

For the spherical probability $\nu_t$ in factor $i$ write $V_i(\nu_t)$ for its action on $G/H$, and $\lambda_i$ for the regular representation of that factor. We claim the following alternative.

\begin{enumerate}
\item For some $i$ and every $t>0$, $\|V_i(\nu_t)\|\le\|\lambda_i(\nu_t)\|$.
\item For every $j$ and every $t>0$, $\|V_j(\nu_t)\|^2\le C(1+t)e^{-25t/64}$.
\end{enumerate}

A bounded projection of $H$ gives the first case by \eqref{eq:fr11} and the same approximation by symmetric walks as in Theorem~\ref{thm:four}. Otherwise every factor acts mixingly by \S\ref{sub:fr3}, using the same argument for the adjoint real group. If the first case fails, take any $j$ and choose $i\ne j$. There exists a time at which the first bound fails for $i$. Use that walk on $A=G_i$ and use $\nu_t$ in coordinate $j$ of the complementary product $B$, with identity in the other coordinates. Then \eqref{eq:fr5} and the congruence bound in Theorem~\ref{thm:planes} give the second case.

On the $K^d$-fixed space, with $K=\mathrm{PSO}(2)$, use the spherical direct integral. The commuting factor Laplacians act by the scalars $s_i(1-s_i)$, with parameters $s_i=0$ for trivial factors, $0<s_i<1/2$ for complementary factors and $s_i\in1/2+i\mathbb R$ for principal factors. The averages act by $\varphi_{s_i}(t)$. The norm inequalities hold on almost every fiber simultaneously for positive integer times. By the spherical Plancherel formula the regular norm is at most $C(1+t)e^{-t/2}$, since only principal parameters occur in its spherical part. In the first case the lower bound $\varphi_s(t)\ge e^{-st}$ for real $s$ forces the indicated coordinate to be principal almost everywhere. That coordinate contributes at least $1/4$. In the second case the proof of Theorem~\ref{thm:planes} gives at least $2575/16384$ in \emph{each} coordinate. Their sum is at least $2\cdot2575/16384>1/4$. The sum acts as the product Laplacian, proving the assertion. \end{proof}

\subsection{Arbitrary unitary coefficients}

\begin{proposition}\label{prop:pairplanes}
For the same cocompact lattice $\Gamma$ with dense complementary projections, take any separable unitary $\pi$ with no nonzero extending part. In the irreducible decomposition of $\operatorname{Ind}_\Gamma^G\pi$, almost every constituent has
\[
\#\{i:p(\Pi_i)>128/25\}\le 1.
\]
Thus the sum of the Laplacians on spherical vectors is bounded below by $(d-1)2575/16384$. The threshold is unchanged on passage from the congruence lattice to $\Gamma$. For a factor representation the same exceptional coordinate works almost everywhere by the argument following the proof.
\end{proposition}

\begin{proof} Use the common cover $H=\Gamma\cap\Delta$ from Theorem~\ref{thm:planes}. Take distinct factors $A,B$, use the spherical probability at time $t$ on each, and put $r_i=\|K_{0,\Delta}(\nu_t^{(i)})\|$ for $i=A,B$. We verify the two inputs to Section~\ref{sec:pair} with these congruence norms.

For the $B$-cut at $c>\sqrt{r_B}$, pull any finite list of sections to $G/H$. It is also a list in the same cut induced from $\Delta$ with fiber $\operatorname{Ind}_H^\Delta(\pi|_H)$. In this description its pointwise Gram matrix is the average of the Gram matrices upstairs over the $m=[\Delta:H]$ sheets. For positive matrices $M_a$,
\[
m^{-1}\sum_a\|M_a\|_{\rm HS}^2
\le m\left\|m^{-1}\sum_a M_a\right\|_{\rm HS}^2
\]
by positivity of the cross traces. Thus the Gram bound \eqref{eq:sh3} passes to $G/\Gamma$ with a factor $\sqrt m$. This finite loss in the prefactor disappears in the vanishing argument.

For the $A$-contraction, $K_{0,\Gamma}$ embeds in $K_{0,H}$. The latter splits over $\Delta$ as the base $K_{0,\Delta}$ and finitely many induced representations $R$ from nontrivial irreducible finite-dimensional fibers. Each such $R$ has $\|(R\otimes\bar R)(\nu_t^{(A)})\|\le r_A$ by \eqref{eq:fd2}. The same holds for the base by mixing of $B$. For every pair $R,S$ of these summands the mixed tensor has the same bound. Indeed on Hilbert--Schmidt operators $T:S\to R$ the average is $T\mapsto\int R(a)TS(a)^*\,d\nu(a)$ with $\nu=\nu_t^{(A)}$. Test it against $U$ in the Hilbert--Schmidt inner product and write singular expansions $T=\sum_i b_i x_i y_i^*$, $U=\sum_j c_j z_j w_j^*$. Cauchy--Schwarz over $(a,i,j)$ with weights $b_i c_j$ bounds the squared pairing by
\[
\left(\int\sum_{i,j} b_i c_j|\langle R(a)x_i,z_j\rangle|^2\,d\nu(a)\right)
\left(\int\sum_{i,j} b_i c_j|\langle S(a)y_i,w_j\rangle|^2\,d\nu(a)\right).
\]
Each factor is at most $r_A\|T\|_{\rm HS}\|U\|_{\rm HS}$ by the corresponding diagonal tensor estimate. This proves the required bound on $K_{0,\Gamma}\otimes\overline{K_{0,\Gamma}}$.

Consequently the joint upper cut above $(\sqrt{r_A},\sqrt{r_B})$ vanishes. The congruence bounds and $\varphi_s(t)\ge e^{-st}$ put any pair of local exponents strictly greater than $128/25$ in this rectangle for all sufficiently large integer $t$, on the tensor of the two spherical lines with the unrestricted remaining space. Countability proves the assertion. \end{proof}

\subsection{An exceptional coordinate for a factor representation}\label{sub:fixedfactor}

Let $\Gamma<\mathrm{PSL}_2(\mathbb R)^m$ be a cocompact lattice with dense complementary projections and let $\pi$ be a separable factor representation with no extending part. Then there is a \emph{single} index $i=i(\pi)$ such that almost every constituent $\Pi$ of its induction satisfies
\begin{equation}
p(\Pi_j)\le 128/25\quad\text{for all }j\ne i .
\label{eq:ce10}
\end{equation}
The basic estimate in Proposition~\ref{prop:pairplanes} allowed the exceptional index to vary with $\Pi$.

For a congruence base use all sufficiently large integer spherical times $t$ in each factor, with threshold $\sqrt{r_{j,t}}$ where $r_{j,t}$ is the mean-zero scalar norm. The proof of \eqref{eq:ce2} applies between \emph{any two times on different factors}. For a general base use a commensurable congruence lattice $\Delta$. Use its scalar norms for the thresholds. Both inputs of \eqref{eq:ce4} still hold by the common-cover proof in the pair estimate. The Gram bounds on both cuts acquire fixed finite prefactors, and the tensor norm on the first averaging factor is at most its congruence scalar norm. Hence \eqref{eq:ce2} still holds. The proof in \S\ref{sub:ce2} now applies to the closed spans over all the times for each coordinate. The projections onto the coefficient spaces are central and any two have zero product. In a factor representation at most one can be nonzero. For every other coordinate the countable sequence of upper spectral cuts is zero. On the spherical line of a complementary or trivial local entry with parameter $s<25/128$, the eigenvalue is at least $e^{-st}$ whereas the cutoff is at most $C(1+t)^{1/2}e^{-25t/128}$, a contradiction for large integers $t$. This proves \eqref{eq:ce10}.

\subsection{Several arithmetic blocks}\label{sub:planes-blocks}

Let $\Gamma=\Gamma_1\times\Gamma_2$ where each $\Gamma_b$ is a
cocompact lattice in $G^{(b)}=\mathrm{PSL}_2(\R)^2$ with both
projections dense. Every individual projection of $\Gamma$ is dense.
Yet
\[
 L^2_0(G^{(1)}/\Gamma_1)\otimes\C\mathbf1
       \subset L^2_0(G/\Gamma)
\]
is fixed by both factors in the second block. This rules out
individual factor gaps on the mean-zero quotient under individual
density alone. For the trivial twist any irreducible constituent of
this subspace has $p(\Pi)=\infty$. The following version distinguishes
the trivial coordinates.

\begin{corollary}\label{cor:planes-blocks}
Suppose $\Gamma<\mathrm{PSL}_2(\R)^d$ is a cocompact lattice with
dense individual projections. For every finite-dimensional twist,
each constituent of the induced representation is, on each arithmetic
block, either trivial on the entire block or has
$p(\Pi_i)\le128/25$ at every coordinate of that block.
For every infinite-index $H<\Gamma$ the spectral lower bound $1/4$
of Theorem~\ref{thm:bottom} still holds.
\end{corollary}

\begin{proof}
Since the adjoint real product equals its plus group,
Lemma~\ref{lem:block} allows us to pass to a subgroup of finite index
$\Delta=\prod_b\Delta_b$ with $\Delta_b<G^{(b)}$ a single block
with at least two coordinates. Each block quotient is compact
by compactness of $G/\Delta$. Pulling sections back to the cover
embeds the original induced representation in the induction from
$\Delta$ of the restricted twist. Each finite-dimensional irreducible
of $\Delta$ is a tensor product over its factors, by the isotypic
decomposition for the first factor and induction on the number of
factors. Induction of these tensor products separates over the
blocks. Apply Theorem~\ref{thm:planes} in every block.

For the second assertion we can replace $H$ by $H'=H\cap\Delta$
by finite covering. For some $b$, the subgroup $H'\cap\Delta_b$
has infinite index in $\Delta_b$. Otherwise the product of the
intersections would have finite index in $\Delta$ and lie in $H'$.
Every $\Delta_b$-orbit on $\Delta/H'$ is infinite, since its stabilizer
is conjugate in $\Delta_b$ to $H'\cap\Delta_b$. In
\[
 L^2(G/H')=\Ind_\Delta^G\ell^2(\Delta/H')
\]
restrict to $G^{(b)}$ and use product fundamental domains. The other
variables give a multiplicity space. The orbit decomposition of the
fiber gives a sum of copies of
$L^2(G^{(b)}/(H'\cap\Delta_b))$ as $G^{(b)}$-representations.
Its block Laplacian on spherical vectors is bounded below by $1/4$
by Theorem~\ref{thm:bottom} applied to $\Delta_b$. The full Laplacian
on vectors spherical in all factors is the sum of this block
Laplacian and nonnegative operators, proving the claim.
\end{proof}
\section{Unitary cohomology below the rank}\label{sec:below}

We use ordinary continuous cohomology $H_c^j=Z^j/B^j$,
allowing non-Hausdorff quotients. Reduced cohomology is
$\bar H_c^j=Z^j/\overline{B^j}$. Its vanishing still leaves the
possible quotient $\overline{B^j}/B^j$, so closed range for the
differential out of degree $j-1$ is a separate issue. In this section, as in Bader--Sauer (BS)~\cite{BS}, irreducibility
means density of all complementary projections as in
Section~\ref{sec:conventions}.

\begin{theorem}[Lattice cohomology]\label{thm:below}
Let $G$ be a connected semisimple Lie group with finite center, without compact factors, of real rank $R\ge2$, and let $\Gamma<G$ be a lattice projecting densely to $G/G_i$ for every simple factor $G_i$. For every unitary $\Gamma$-representation $U$ there is a closed subrepresentation $U_0$ extending to $G$, such that the following vanishing holds and both arrows are isomorphisms.
\begin{equation}
\begin{gathered} H^j(\Gamma,U_0^\perp)=0\qquad (j<R),\\
H_c^j(G,U_0)\xrightarrow{\ \mathrm{res}\ } H^j(\Gamma,U_0)
 \xrightarrow{\ \mathrm{incl}\ } H^j(\Gamma,U)
\qquad(j<R).\end{gathered}
\label{eq:bh1}
\end{equation}
\end{theorem}

This proves the existence and comparison assertion in \cite[Conjecture 1.5]{BS}, including for nonuniform lattices. The same vanishing and comparison hold for cocompact lattices with
dense complementary projections in products of noncompact simply
connected almost simple local groups in characteristic zero with $R$
the sum of the local ranks. The extra identification of the extending
space in \cite[Theorem D]{BS} fails under the weaker rank hypothesis,
as the example in \S\ref{sub:bh2} shows.

\begin{theorem}[Rational points]\label{thm:adelic}
Let $k$ be a number field, $\mathbf H$ a connected simply connected almost simple $k$-group, $G=\mathbf H(\mathbb A_k)$ and $\Gamma=\mathbf H(k)$. For every unitary $U$ of $\Gamma$, \eqref{eq:bh1} holds in \emph{all degrees} with a single $U_0$. This gives BS~\cite[Conjecture 1.7]{BS} and the cohomological dual conclusion of Conjecture 7.12~\cite{BS}.
\end{theorem}

In both statements take a maximal orthogonal family of nonzero extending subspaces and let $U_0$ be its Hilbert sum. The sum extends by the direct sum action. Then $U'=U_0^\perp$ has no extending part. We use Theorem~\ref{thm:pair} for $U'$. The key to \eqref{eq:bh1} is a one-degree difference. To rule out nonclosed coboundaries in degree $j$, we can test the support in degree $j-1$.

\subsection{Vanishing with one possible exceptional factor}\label{sub:bh1}

\begin{lemma}\label{lem:van}
Let $D=\prod_{i=1}^m D_i$, with $D_i$ noncompact connected adjoint simple real Lie groups or noncompact simply connected almost simple local groups of characteristic zero. Put $R=\sum_i\operatorname{rank}D_i$. Suppose a unitary $D$-representation $W$ satisfies

\begin{itemize}
\item $W^{D_i}=0$ for all $i$,
\item $W$ has no almost invariant unit vectors on $D_i\times D_l$ for all $i\ne l$.
\end{itemize}

Then $H_c^j(D,W)=0$ for $j<R$.
\end{lemma}

\begin{proof} Reduced vanishing in this range follows from BS~\cite[Theorems 5.2--5.3 and 5.6--5.8]{BS}. More explicitly, in an irreducible decomposition every local entry is nontrivial almost everywhere. The first possible cohomological degree of a nontrivial local entry is at least its rank. Degrees add by the product formula, and reduced cohomology commutes with direct integrals. The same argument gives reduced vanishing \emph{below $R-1$} if a trivial entry is allowed at most at one factor of rank one on each constituent. Real adjoint factors can also be pulled back to the simply connected algebraic real groups with finite central kernel. Compact kernels preserve continuous cohomology with pulled-back coefficients.

For ordinary cohomology there is a short proof by Bader--Glasner--Gorfine--Sauer~\cite[Theorems 3 and 6]{BGGS}. Every irreducible in the Fell support of $W$ has at most one trivial entry, since weak containment restricts to each pair. Any such entry must have rank one by property (T) and the absence of invariant vectors in $W$. Thus no representation in the support has cohomology in degree $j-1<R-1$. Theorem 6 with $q=j-1$ excludes cohomological torsion in degree $j$ for $1\le j<R$. Together with reduced vanishing this proves the claim. \end{proof}

\begin{proof}[Alternative proof of closed range] One can also deduce this step using only the earlier ultrapower method of BS and spectral gap absorption. Choose cocompact lattices $\Lambda_i<D_i$ and put $\Lambda=\prod_i\Lambda_i$. The gaps on pairs pass to the corresponding $\Lambda_i\times\Lambda_l$. Indeed for $M=D_i\times D_l$ and $P=\Lambda_i\times\Lambda_l$ the induction of $W|_P$ is $W|_M\otimes L^2(M/P)$. It has gap by Gorfine's spectral gap absorption theorem~\cite{Gor}, pulling back the adjoint factors to the simply connected algebraic groups as needed. Almost invariant vectors on $P$ would induce almost invariant vectors on $M$. The same argument applies to each single factor of rank at least two, which has property (T).

We show $H^j(\Lambda,W)$ is Hausdorff for $1\le j<R$. Take each $\Lambda_i$ torsion-free by passing to finite index. Use the finite classifying space given by the product of the compact locally symmetric manifolds and building quotients. In the resulting Hilbert cochain complex the differentials are finite matrices of group ring elements. If $\operatorname{im}d^{j-1}$ is not closed, there are unit cochains
\[
v_n\perp\ker d^{j-1},\qquad d^{j-1}v_n\to0 .
\]
In a Hilbert ultrapower $W_\omega$ for the discrete group $\Lambda$ they give a unit cocycle orthogonal to all coboundaries, since $(d^{j-2})^*v_n=0$ (take zero in degree $-1$). Hence $\bar H^{j-1}(\Lambda,W_\omega)\ne0$. One may pass to the separable subrepresentation generated by the finitely many coordinates of this cocycle.

The gaps on pairs and on single higher-rank factors survive the ultrapower by their finite tests. For the resulting separable representation $Y$, let $Z=\operatorname{Ind}_\Lambda^D Y$. It has no vectors fixed by a pair, or by a factor of rank at least two. In fact for any subproduct $D_I$, induction over the product lattice gives
\[
Z^{D_I}\simeq\operatorname{Ind}_{\Lambda_{I^c}}^{D_{I^c}}(Y^{\Lambda_I}),
\]
by taking constant equivariant functions in the $D_I$ variables. Thus in the irreducible decomposition of $Z$ at most one local entry can be trivial, of rank one, almost everywhere. By the reduced bound above and cocompact Shapiro, BS Lemma 3.12~\cite{BS},
\[
\bar H^{j-1}(\Lambda,Y)\simeq\bar H_c^{j-1}(D,Z)=0,
\qquad j-1<R-1 .
\]
This proves closedness. Finally $H_c^j(D,W)$ embeds as a topological summand of $H^j(\Lambda,W)$ by the same Shapiro lemma and the splitting of the constants in $W\otimes L^2(D/\Lambda)$. Hence it is Hausdorff, and reduced vanishing proves the assertion. For nonseparable $W$ one works with separable invariant subspaces containing the ranges of the cochains. \end{proof}

\subsection{Lattices}\label{sub:bh2}

First suppose $G$ is connected adjoint real. Take $W=\operatorname{Ind}_\Gamma^G U'$. If $G$ is simple, $W^G=0$ by the absence of invariant vectors in $U'$. Otherwise each $W^{G_i}=0$ by density modulo $G_i$ and BBHP~\cite[Proposition 5.1]{BBHP}. Indeed a nonzero such space gives a nonzero subrepresentation of $U'$ extending through $G/G_i$. The pair gaps hold by Theorem~\ref{thm:pair} applied to \emph{any two} factors and leaving all others in $D$ of the product criterion. Lemma~\ref{lem:van} gives $H_c^j(G,W)=0$ for $j<R$. The map
\[
H_c^j(G,W)\longrightarrow H^j(\Gamma,U')
\]
is onto in these degrees by BS~\cite[Theorem~6.23 and \S\,7.1]{BS}. The inputs for nonuniform lattices are universal integrability and polynomial filling rank at least $R$, as in their proof of Theorem~D. This proves the vanishing.

For $G$ with finite center $Z$, pass to $G/Z$, the image lattice and $(U')^{\Gamma\cap Z}$. An extending part there would pull back to one in $U'$. Taking invariants for a finite normal subgroup preserves cohomology on passage to the quotient. Finally apply BS~\cite[Theorem~C]{BS} to $U_0$.

For the stated cocompact products over local fields, use the same proof directly. The scalar factor gaps are BS~\cite[Theorem~4.14]{BS}, mixing follows from Howe--Moore, and the comparison maps are cocompact Shapiro and BS~\cite[Theorem~5.9]{BS}. This proves Theorem~\ref{thm:below}. $\square$

\begin{example}[The prescribed summand]\label{ex:continuous}
In \cite[Definition 5.11]{BS} the space of $G$-continuous vectors
is the sum over $i$ of the subspaces of vectors $v$ satisfying
\[
        U(\gamma_n)v\longrightarrow v
        \quad\text{whenever}\quad
        \gamma_nG_i\longrightarrow G_i\quad\text{in }G/G_i.
\]
Let $G=\mathrm{PSL}_2(\R)^2$ and let $\Gamma<G$ be a lattice with
both projections dense. For $s_n\downarrow0$ in $(0,1/2)$ take the
direct sum of $\pi_{s_n}\boxtimes\pi_{s_n}$, where $\pi_s$ is the
complementary series in Section~\ref{sec:planes}, and restrict to
$\Gamma$ to obtain $U$. The spherical formula there gives convergence
of the coefficients of the spherical unit vectors to $1$ uniformly
on compact sets. Thus $U$ has almost invariant unit vectors.

Each summand is mixing on $G$ by Howe--Moore on the two factors.
Approximation by finite sums gives mixing for the direct sum and
hence on the discrete subgroup $\Gamma$. For either quotient choose
distinct $\gamma_n\in\Gamma$ with projections tending to the
identity, possible by density and nondiscreteness of the quotient.
Then $\langle U(\gamma_n)v,v\rangle\to0$, so the displayed
continuity condition forces $v=0$. The prescribed sum is zero.

On the other hand the degree-zero coboundary operator is injective
by mixing and fails to be bounded below on a finite generating set
by almost invariance. Since the cocycles form a closed subspace
of the Hilbert space of generator values (the relator equations
are closed), the bounded inverse theorem shows that $B^1$ is not
closed there. In particular $H^1(\Gamma,U)\ne0$. This disproves
the additional prescription under the rank assumption in
\cite[Conjecture 1.5]{BS}. In \eqref{eq:bh1} we can take $U_0=U$.
\end{example}

\subsection{Rational points}\label{sub:bh3}

Reduce to $\mathbf H$ absolutely almost simple by restriction of scalars as in BS~\cite[\S\,7.2]{BS}. Write $G_s=\mathbf H(k_s)$ and $W=\operatorname{Ind}_\Gamma^G U'$. Each noncompact $G_s$ acts without fixed vectors on $W$ by strong approximation and BBHP, Proposition 5.1. On $L^2_0(G/\Gamma)$ it has spectral gap and acts mixingly by \eqref{eq:ch5}. Each pair of noncompact places splits off as a direct factor of $G$. Hence the product criterion gives a gap on \emph{each such pair} in $W$.

Fix a degree $j$. Exhaust the places by increasing finite sets $S$ containing the archimedean places and the exceptional places for a fixed integral model. Let
\[
M_S=\prod_{s\in S}G_s\times \prod_{s\notin S}\mathbf H(\mathcal O_s),\qquad
\Gamma_S=\Gamma\cap M_S.
\]
Take $S$ large enough to contain a noncompact place, with the sum of ranks greater than $j$ and $|S|>j+2$. Strong approximation gives $M_S\Gamma=G$. Thus $W|_{M_S}=\operatorname{Ind}_{\Gamma_S}^{M_S} U'|_{\Gamma_S}$. Take invariants by all compact factors of $M_S$, including the tail. The hypotheses of \S\ref{sub:bh1} are preserved for the remaining factors. Compact averaging and \S\ref{sub:bh1} give
\[
H_c^q(M_S,W)=0\qquad(0\le q\le j).
\]
If $\mathbf H$ is $k$-anisotropic the quotient is compact and cocompact Shapiro applies. Otherwise use BS~\cite[Theorems 6.11, 6.23 and proof of 7.3]{BS}. The lattice $\Gamma_S$ is universally integrable in $M_S$ and has polynomial filling rank at least $|S|-2$. Thus in either case $H^q(\Gamma_S,U')=0$ for $0\le q\le j$.

Apply the Milnor exact sequence to $\Gamma=\bigcup_S\Gamma_S$. Its outer terms are $\lim^1 H^{j-1}(\Gamma_S,U')$ and $\lim H^j(\Gamma_S,U')$, both zero. Hence $H^j(\Gamma,U')=0$. BS~\cite[Theorem~E]{BS} gives the restriction isomorphism on $U_0$.

For an irreducible unitary $\Gamma$-representation with nonzero cohomology, $U_0$ must be the entire space and its extension is irreducible. Thus restriction is onto the cohomological dual. By BS~\cite[Theorems 5.4 and 7.9]{BS} it is a homeomorphism there and the cohomology is the finite-dimensional graded tensor product of the cohomologies of the finitely many nontrivial local entries and the trivial archimedean entries. This proves Theorem~\ref{thm:adelic}. $\square$
\clearpage
\markboth{References}{References}
\phantomsection\addcontentsline{toc}{section}{References}
\raggedright
\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}